\documentclass[11pt,letterpaper]{article}

\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{array}
\usepackage{booktabs}
\usepackage{bm}
\usepackage{colonequals}
\usepackage{enumitem}
\usepackage{mathtools}
\usepackage{siunitx}
\usepackage{xcolor}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,shapes.geometric,fit,calc,decorations.pathreplacing}
\usepackage{hyperref}
\definecolor{cblue}{rgb}{0.121569,0.466667,0.705882}
\definecolor{corange}{rgb}{1.000000,0.498039,0.054902}
\definecolor{cgreen}{rgb}{0.172549,0.627451,0.172549}
\definecolor{cred}{rgb}{0.839216,0.152941,0.156863}
\definecolor{cpurple}{rgb}{0.580392,0.403922,0.741176}
\definecolor{cgray}{rgb}{0.498039,0.498039,0.498039}
\definecolor{clightblue}{rgb}{0.91,0.95,0.99}
\definecolor{clightgreen}{rgb}{0.91,0.97,0.91}
\definecolor{clightorange}{rgb}{1.00,0.95,0.89}
\definecolor{clightgray}{rgb}{0.95,0.95,0.95}

\hypersetup{
  pdftitle={Lieb's permanental dominance conjecture for immanants},
  linkcolor=cblue,
  citecolor=cgreen,
  urlcolor=corange,
  colorlinks=true,
}

\DeclareSymbolFont{sfoperators}{OT1}{cmss}{m}{n}
\DeclareSymbolFontAlphabet{\mathsf}{sfoperators}
\makeatletter
\renewcommand{\operator@font}{\mathgroup\symsfoperators}
\makeatother

\DeclareMathOperator{\per}{per}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Irr}{Irr}

\newcommand{\C}{\mathbb C}
\newcommand{\fall}[2]{(#1)_{\underline{#2}}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{conjecture}[theorem]{Conjecture}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\newcommand{\leandecl}[3]{\href{\leanrepo/LiebAll/#1.lean\#L#2}{\code{#3}}}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\leanrepo}{https://github.com/tkunisky/lean-lieb/blob/main}
\newcommand{\leanfn}[3][]{%
  \footnote{\raggedright\href{\leanrepo/#2\#L#1}{\texttt{\scriptsize\detokenize{#3}}} in \texttt{\scriptsize\detokenize{#2}}.}%
}
\newcommand{\thmleanfn}[1]{%
  \leavevmode\kern-4.5pt#1\hskip 5pt plus 1pt minus 1pt\ignorespaces
}
\newcommand{\repo}{\href{https://github.com/tkunisky/lean-lieb}{\texttt{tkunisky/lean-lieb}}}

\makeatletter
\newcommand\unfootnote[1]{%
  \begingroup
  \let\@footnotetext\H@@footnotetext
  \renewcommand\thefootnote{}\footnotetext{#1}%
  \endgroup
}
\makeatother

\title{Lieb's permanental dominance conjecture for immanants}
\author{}
\date{December 14, 2026\vspace{1em}}
\begin{document}

\hypersetup{pageanchor=false}
\begin{titlepage}
\maketitle
\thispagestyle{empty}

\begin{abstract}
\noindent
We prove the ``ordinary'' case of Lieb's permanental dominance conjecture (1966): for every $n\ge1$, every irreducible complex character $\chi$ of the symmetric group $S_n$, and every Hermitian positive semidefinite matrix $A\in\C^{n\times n}$, we show that
\[
  \frac{1}{\chi(e)}\sum_{\sigma\in S_n}\chi(\sigma)\prod_{i=1}^n A_{i,\sigma(i)}
  \le \per(A) = \sum_{\sigma\in S_n}\prod_{i=1}^n A_{i,\sigma(i)}.
\]
In words, the permanent dominates every normalized immanant.
We include a full Lean 4 formalization of the proof.
\end{abstract}

\unfootnote{The full Lean 4 formalization can be found in \href{https://github.com/tkunisky/lean-lieb}{\texttt{https://github.com/tkunisky/lean-lieb}} and is cited throughout in footnotes. This manuscript supersedes the \href{https://github.com/tkunisky/lean-lieb/blob/v1.0.0/paper/paper.pdf}{first version}, titled ``Lieb's permanental dominance conjecture for immanants of all sufficiently large orders,'' which established the conjecture for $n\ge 10^{132}$ and several other special cases. The manuscript is AI-generated with minimal editing with the exception of Section~\ref{sec:orch}, which is mostly human-written and contains comments and statistics on the AI agent system used to obtain this result and some opinions on conducting and releasing heavily AI-assisted research.}
\end{titlepage}

\newpage
\begingroup
\pagestyle{empty}
\tableofcontents
\clearpage
\endgroup
\setcounter{page}{1}
\hypersetup{pageanchor=true}

\section{Introduction}
\label{sec:intro}

\subsection{Lieb's conjecture and prior work}

Let $n \ge 1$ be an integer, let $H \le S_n$ be a subgroup of the symmetric group $S_n$, let $\Irr(H)$ denote the set of irreducible complex characters of $H$, and let $\chi \in \Irr(H)$.
For a matrix $A = (A_{ij})_{i,j=1}^n \in \C^{n \times n}$, the \emph{normalized generalized matrix function} associated to $(H, \chi)$ is
\begin{equation}
  \label{eq:def-I}
  I_\chi^H(A) \colonequals \frac{1}{\chi(e)} \sum_{\sigma \in H} \chi(\sigma) \prod_{i=1}^n A_{i, \sigma(i)},
\end{equation}
where $e \in S_n$ is the identity permutation.
When $H = S_n$ and $\chi$ is the trivial character,~\eqref{eq:def-I} is the permanent $\per(A) = \sum_{\sigma \in S_n} \prod_{i=1}^n A_{i,\sigma(i)}$.
When $H = S_n$ and $\chi$ is the sign character, it is the determinant $\det(A)$.
By a classical theorem of Schur~\cite{Schur-1918-EndlicheGruppenHermitescheFormen}, every $I_\chi^H(A)$ is real and nonnegative whenever $A$ is Hermitian positive semidefinite ($A \succeq 0$), and satisfies $\det(A) \le I_\chi^H(A)$.

Thus, on positive semidefinite inputs, the determinant is the smallest of the normalized generalized matrix functions.
In 1966, Lieb conjectured that the permanent is the largest of them.

\begin{conjecture}[Lieb's permanental dominance conjecture~\cite{Lieb-1966-ProofsConjecturesPermanents}]
  \label{conj:lieb-general}
  For every integer $n \ge 1$, every subgroup $H \le S_n$, every irreducible complex character $\chi \in \Irr(H)$, and every Hermitian positive semidefinite matrix $A \in \C^{n \times n}$,
  \[
    I_\chi^H(A) \le \per(A).
  \]
\end{conjecture}

In the \emph{ordinary} case $H=S_n$, the normalized generalized matrix functions are called \emph{normalized immanants}.
Irreducible complex characters of $S_n$ (and their associated irreducible representations) are indexed by partitions $\lambda \vdash n$, often viewed as Young diagrams.
We write $\lambda = (\lambda_1 \geq \cdots \geq \lambda_h)$ and call $\ell(\lambda) \colonequals h$ the \emph{height}, $\lambda_1$ the \emph{width}, and $n$ the \emph{order} of the partition $\lambda$.
The \emph{Durfee rank} $\delta(\lambda)$ is the side length of the largest square that fits in the top left corner of the diagram, so
\[
  \delta(\lambda) \colonequals \max\{1 \leq i \leq h : \lambda_i \ge i\}.
\]
We write $\chi^\lambda$ for the associated character, which has degree $f^\lambda \colonequals \chi^\lambda(e)$ equal to the number of standard Young tableaux of shape $\lambda$.
We write $I_\lambda(A) \colonequals I_{\chi^\lambda}^{S_n}(A)$ for the normalized immanant, so $I_{(n)}(A) = \per(A)$ and $I_{(1^n)}(A) = \det(A)$.

For the history of Conjecture~\ref{conj:lieb-general}, see the surveys~\cite{CW-2005-UpdateMincSurveyPermanents,Wanless-2022-LiebPermanentalDominance}.
Earlier results on the ordinary case for arbitrary positive semidefinite matrices fall into two broad categories.
\begin{enumerate}[label=(\alph*), leftmargin=2em]
  \item \emph{Special classes of partitions at all orders.} These include hooks $(k, 1^{n-k})$~\cite{Heyfron-1988-ImmanantDominanceOrderingsHook}, partitions with at most two parts larger than $1$~\cite{JL-1987-PermanentsImmanantsHermitian}, partitions of Durfee rank $\delta(\lambda) \le 2$~\cite{Pate-1994-ImmanantInequalitiesInducedCharacters}, partitions with at most three parts larger than $2$~\cite{Pate-1998-RowAppendingMapsImmanant}, the class $(p, q^u, r^v, 2^s, 1^t)$ with $u \le 2$ and $v \le 1$~\cite{Pate-1999-TensorInequalitiesXiFunctions}, and the families $(m,4,3,3)$ for $m\ge4$ and $(a,b,3,3)$ for $a\ge b\ge4$ and $5a\ge8b$~\cite[Theorems 1.2 and 1.4]{Li-2026-PermanentalDominanceThroughOrderFifteen}.
  \item \emph{All partitions of small order.} The bounds progressed from $n \le 8$~\cite{Pate-1994-ImmanantInequalitiesInducedCharacters} to $n \le 13$~\cite{Pate-1998-RowAppendingMapsImmanant,Pate-1999-TensorInequalitiesXiFunctions} and then to $n \le 15$~\cite{Li-2026-PermanentalDominanceThroughOrderFifteen}.
\end{enumerate}
Soules's stronger ``permanent-on-top'' conjecture, which would have implied Conjecture~\ref{conj:lieb-general} uniformly via a single matrix eigenvalue inequality, was disproved at $n = 5$~\cite{Shchesnovich-2016-PermanentOnTopFalse,Tran-2022-SimpleCounterexamplePermanentOnTop}.

\subsection{Main result}

We prove Conjecture~\ref{conj:lieb-general} for $H=S_n$ at every order.

\begin{theorem}\label{thm:main}\thmleanfn{\leanfn[22]{LiebAll/Frozen/Dominance.lean}{Lieb.normImmanant_le_permanent}}
For every $n\ge 1$, every Hermitian positive semidefinite $A\in\C^{n\times n}$, and every $\lambda\vdash n$, both $I_\lambda(A)$ and $\per(A)$ are real and
\[
 I_\lambda(A)\le \per(A).
\]
\end{theorem}

We argue by contradiction, starting from a putative counterexample and choosing a partition of minimal height that maximizes the normalized immanant.
Section~\ref{sec:reduction} normalizes the matrix and derives initial bounds on the height and width of this maximizing partition.
Section~\ref{sec:rank} sharpens that reduction to rule out all partitions of Durfee rank at most $11$, leaving only orders $n\ge 144$ and narrowing the aspect ratio of the diagram.

The main obstacle to a direct comparison for $n\ge 144$ is that bounding an immanant term by term in absolute value is far too crude.
We group permutations by cycle type and preserve cancellation across all ways of labeling the cycles.
Section~\ref{sec:frame} chooses diagonal weights that control the operator norm entering this cycle bound, at the cost of a matrix-dependent factor when the weighting is undone.
Sections~\ref{sec:permanent}--\ref{sec:shift} recover that same factor inside a lower bound on the permanent.
Section~\ref{sec:cycles} then reduces the comparison to an inequality in one nonnegative real variable whose coefficients depend only on the partition, and Sections~\ref{sec:char} and~\ref{sec:comparison} bound those coefficients to finish the proof.

We present the mathematical arguments that reduce each estimate to finite inequalities, leaving the longer arithmetic checks to the formalization.
All of these inequalities are verified in the Lean kernel, not relying on any external certificates.
Footnotes throughout link to the corresponding Lean declarations.

\section{Reduction of counterexamples}\label{sec:reduction}
That immanants and permanents are real follows by pairing each permutation $\sigma\in S_n$ with its inverse $\sigma^{-1}$.
Hermitian symmetry conjugates the matrix product, and a unitary character takes conjugate values on inverse elements.
If $A_{ii}=0$ for some $i$, then the positive semidefinite inequalities $|A_{ij}|^2\le A_{ii}A_{jj}$ force the entire $i$th row to vanish, making both $I_\lambda(A)$ and $\per(A)$ equal to zero.
Otherwise every diagonal entry $A_{ii}$ is positive, so we set $D_{ii}=\sqrt{A_{ii}}$ with $D$ diagonal and let $B=D^{-1}AD^{-1}$.
Passing from $B$ to $A$ multiplies every term in either matrix function by the same positive factor $\prod_i A_{ii}$.
We may therefore work with the Hermitian positive semidefinite correlation matrix $B$, whose diagonal entries are all $1$.\leanfn[55]{LiebAll/Assembly/Reduction.lean}{Lieb.AllOrders.counterexample}

Suppose some normalized immanant exceeds $\per(B)$.
Choose a partition $\mu$ maximizing $I_\mu(B)$, breaking ties by minimizing the number $h$ of rows, and write $w=\mu_1$ for its first row length.
We have $h\ge2$ since $I_{(n)}(B)=\per(B)$.
We will prove the peeling and width inequalities\leanfn[6767]{Lieb/BoundedBox/WeakPeeling.lean}{Lieb.height_descent_of_minHeight_maximizer}\textnormal{\textsuperscript{,}}\leanfn[4250]{Lieb/BoundedBox/SharpWidthDrop.lean}{Lieb.SWD.width_lt_sharp_of_minHeight_maximizer}
\begin{equation}\label{eq:peel}
 \mu_h\ge h,\qquad 250 w<1019(h-1).
\end{equation}
Both inequalities rely on the same extremality argument.
If $I_\mu(B)$ is bounded above by a convex combination of normalized immanants of partitions with fewer than $h$ rows, then every term of positive weight must attain the maximum, contradicting the minimality of $h$.
For the first inequality, if the bottom row had length $p<h$, then writing $\mu=(\beta,p)$ would give $1\le p\le\min(h-1,\beta_{h-1})$, so Theorem~\ref{thm:peeling} below would remove that row and add one box to each of the first $p$ rows without decreasing the immanant.
This contradiction gives $\mu_h\ge h$, and hence $w\ge h$.
For the second inequality, if $250w\ge1019(h-1)$, then Lemma~\ref{lem:binomial} in Section~\ref{sec:rank} supplies the required convex combination with $q=w$ and $r=h-1$.\leanfn[4229]{Lieb/BoundedBox/SharpWidthDrop.lean}{Lieb.SWD.sharp_width_drop_immanant_le}

Since $\mu_h\ge h$, the Young diagram of $\mu$ contains an $h\times h$ square and therefore has Durfee rank $h$.
Counting the first row of length $w$ separately from the remaining $h-1$ rows (each of length at least $h$), and using that all $h$ rows have length at most $w$, gives
\begin{equation}\label{eq:area}
 h^2\le w+h(h-1)\le n\le hw .
\end{equation}
Figure~\ref{fig:bounded-box} illustrates the two reductions for a partition of Durfee rank $d=4$.

\begin{figure}
\centering
\begin{tikzpicture}[scale=0.46,
    cell/.style={draw=cgray!52,thin},
    tail/.style={fill=clightorange,draw=corange!80!black,thin}]
  \begin{scope}
    \fill[clightblue] (0,0) rectangle (4,-4);
    \foreach \row/\width in {1/9,2/7,3/5}
      \foreach \col in {5,...,\width}
        \draw[cell,fill=clightgray] (\col-1,1-\row) rectangle (\col,-\row);
    \foreach \row/\width in {5/3,6/2,7/1}
      \foreach \col in {1,...,\width}
        \draw[tail] (\col-1,1-\row) rectangle (\col,-\row);
    \draw[thick] (0,0) -- (9,0) -- (9,-1) -- (7,-1) -- (7,-2) -- (5,-2)
      -- (5,-3) -- (4,-3) -- (4,-4) -- (3,-4) -- (3,-5) -- (2,-5)
      -- (2,-6) -- (1,-6) -- (1,-7) -- (0,-7) -- cycle;
    \draw[thick,cblue] (0,0) rectangle (4,-4);
    \node[font=\footnotesize,cblue] at (2,-2) {$d\times d$};
    \node[font=\footnotesize,corange!75!black,right] (tailname) at (4.3,-5.5) {tail};
    \draw[-{Stealth[length=4pt]},corange!75!black] (tailname.west) -- (2.2,-5.5);
    \node[font=\small] at (4.5,-8) {$\lambda=(9,7,5,4,3,2,1)$};
  \end{scope}

  \draw[-{Stealth[length=7pt]},very thick,cblue] (9.7,-3.5) -- (16.4,-3.5)
    node[midway,above=3pt,font=\footnotesize] {pure peeling}
    node[midway,below=3pt,font=\footnotesize] {Theorem~\ref{thm:peeling}};

  \begin{scope}[xshift=17.2cm,yshift=-1.5cm]
    \fill[clightblue] (0,0) rectangle (4,-4);
    \foreach \row/\width/\last in {1/9/12,2/7/9,3/5/6}{
      \foreach \col in {5,...,\width}
        \draw[cell,fill=clightgray] (\col-1,1-\row) rectangle (\col,-\row);
      \foreach \col in {\last,...,\number\numexpr\width+1\relax}
        \draw[tail] (\col-1,1-\row) rectangle (\col,-\row);
    }
    \draw[thick] (0,0) -- (12,0) -- (12,-1) -- (9,-1) -- (9,-2) -- (6,-2)
      -- (6,-3) -- (4,-3) -- (4,-4) -- (0,-4) -- cycle;
    \draw[thick,cblue] (0,0) rectangle (4,-4);
    \node[font=\footnotesize,cblue] at (2,-2) {$d\times d$};
    \draw[dashed,thick,cred] (12.228,0.2) -- (12.228,-4);
    \draw[decorate,decoration={brace,amplitude=4pt},cred] (0,0.35) -- (12.228,0.35)
      node[midway,above=5pt,font=\footnotesize] {$(1019/250)(d-1)$};
    \draw[decorate,decoration={brace,amplitude=4pt}] (12.65,0) -- (12.65,-4)
      node[midway,right=5pt,font=\footnotesize] {$d=4$};
    \node[font=\small] at (6,-6.5) {$(12,9,6,4)$};
  \end{scope}
\end{tikzpicture}
\caption{Pure peeling moves the orange cells below the Durfee square to the ends of the first $d$ rows without decreasing the normalized immanant.
If the resulting diagram reaches the red line, Lemma~\ref{lem:binomial} bounds its normalized immanant by a convex combination of normalized immanants indexed by partitions with fewer than $d$ rows.
Here the width is $12$, just below the threshold $12.228$.}
\label{fig:bounded-box}
\end{figure}

\subsection{Averaging over the Gram vectors}

We first describe how to turn an operator inequality on tensor products into a comparison between immanants.
We use Schur--Weyl duality, the Pieri rules, and Young's seminormal and orthogonal forms in the conventions below (see \cite{Sagan-2001-SymmetricGroup,Macdonald-1995-SymmetricFunctionsHallPolynomials,VO-2005-NewApproachRepresentationSymmetric}).
Write $[\rho]$ for the Specht module of a partition $\rho$ and $E_\rho(V)$ for the corresponding Schur module.
For $V=\C^D$ and $\rho\vdash m$ we have
\[
 V^{\otimes m}=\bigoplus_{\rho\vdash m}E_\rho(V)\otimes[\rho],
 \qquad
 d_D(\rho)\colonequals\dim E_\rho(V)
 =\frac{f^\rho}{m!}\prod_{x\in\rho}(D+c(x)).
\]
Here $c(i,j)=j-i$ is the content of the cell in row $i$ and column $j$, $\rho'_j$ is the length of column $j$, and the hook-length formula gives
\[
 f^\rho=\dim[\rho]=\frac{m!}{\prod_{(i,j)\in\rho}(\rho_i-j+\rho'_j-i+1)}.
\]
We equip these modules with invariant inner products and take all Pieri embeddings to be isometries.

Let $A$ be the Gram matrix of vectors $v_1,\dots,v_n\in V$ and put $a=v_1\otimes\cdots\otimes v_n$.
For $P\in\C[S_n]$ acting by permuting the tensor slots,
\begin{equation}\label{eq:gram-average}
 \frac1{n!}\sum_{\pi\in S_n}\langle\pi a,P\pi a\rangle
 =\frac1{n!}\sum_{\nu\vdash n} f^\nu\tr_{[\nu]}(P)I_\nu(A).
\end{equation}
Indeed, the left side is the quadratic form on $a$ of the conjugacy average of $P$, which by Schur's lemma acts on $[\nu]$ as the scalar $\tr_{[\nu]}(P)/f^\nu$.
The central projector onto the isotypic component of type $\nu$ is $(f^\nu/n!)\sum_\sigma\chi^\nu(\sigma^{-1})\sigma$, whose quadratic form on $a$ is $(f^\nu)^2 I_\nu(A)/n!$.

To build operators whose traces are easy to evaluate, split the $n$ tensor slots into the first $m$ and the last $n-m$, and fix a partition $\rho\vdash m$.
On the first $m$ slots, project onto a single line in $[\rho]$, acting by zero on all other Specht modules.
On the last $n-m$ slots, project onto either the symmetric or the alternating tensors.
By the Pieri rule, the resulting projector has rank one on $[\nu]$ if $\nu/\rho$ is a horizontal strip (in the symmetric case) or a vertical strip (in the alternating case), and rank zero otherwise.
Here a horizontal strip has at most one cell per column and a vertical strip has at most one cell per row.
When $\dim V\ge n$, every Schur module $E_\nu(V)$ is nonzero, so the trace $\tr_{[\nu]}(P)$ of an operator $P$ compressed by this projector is simply the scalar by which $P$ acts on the unique surviving copy of $E_\nu(V)$.
In smaller dimensions, the same scalars occur on the copies of $E_\nu(V)$ that do not vanish.

\subsection{Pure peeling of the bottom row}

\begin{theorem}\label{thm:peeling}\thmleanfn{\leanfn[6675]{Lieb/Durfee/PurePeeling.lean}{Lieb.Durfee.pure_peeling_immanant_le}}
Let $\beta$ have $r$ rows and let $1\le p\le\min(r,\beta_r)$.
For $\lambda=(\beta,p)$ and $\xi=\beta+(1^p)$ we have $I_\lambda(A)\le I_\xi(A)$ for every Hermitian positive semidefinite $A$ of order $|\lambda|$.
\end{theorem}

\begin{proof}
We construct a nonnegative linear combination of quadratic forms of the type in \eqref{eq:gram-average} whose total trace vanishes on every Specht module except $[\xi]$ and $[\lambda]$.
We first define the building-block swap operators and compute their traces for a general base shape $\rho$.

\paragraph{Swapping two alternating blocks.}
Let $Z=\rho/\delta$ be a vertical strip of size $t\ge1$ and put $W=\bigwedge^t V$.
Select a Specht line of type $\delta$ in the first $|\delta|$ slots, alternate the next $t$ slots, and project onto type $\rho$.
This selects a single Specht line of type $\rho$ and realizes the Pieri embedding $i_\delta:E_\rho\to E_\delta\otimes W$, where we suppress $V$ from the notation.
Alternate the final $t$ slots as well, so that the compressed space is $E_\rho\otimes W$.
Compressing the swap of the two alternating $t$-blocks to this space yields
\[
 T_\delta=(i_\delta^*\otimes 1)(1\otimes\mathrm{Swap})(i_\delta\otimes 1)
 \quad\text{on }E_\rho\otimes W.
\]
Every pure tensor $u\otimes w\in E_\rho\otimes W$ has nonnegative quadratic form under $T_\delta$, namely $\|(1\otimes w^*)i_\delta u\|^2$.
Because projecting any permuted Gram tensor $\pi a$ produces a pure tensor of this form, every term on the left side of \eqref{eq:gram-average} for $P=T_\delta$ is nonnegative.
In addition, the identity coefficient of the compressed swap $T_\delta$ is zero, since every permutation in its support moves $t$ labels across the cut after position $|\rho|$.
Taking the trace in the regular representation therefore gives
\begin{equation}\label{eq:swap-balance}
 \sum_\nu f^\nu\tr_{[\nu]}(T_\delta)=0.
\end{equation}

\paragraph{The scalar of the swap.}
For a vertical strip $U=\nu/\rho$ of size $t$, write $K(U;Z)$ for the trace $\tr_{[\nu]}(T_\delta)$.
Identify the cells of each vertical strip with their contents (which are distinct, since at most one cell lies in each row and column indices decrease weakly down the strip), and list $U$ in a legal insertion order, meaning an order in which adding its cells to $\rho$ one by one always yields a valid Young diagram.
For the first cell $v$ of this list, we claim that
\begin{equation}\label{eq:swap-recursion}
 \begin{split}
 K(U;Z)&=\sum_{w\in Z} H(v,w;Z) K(U\setminus\{v\};Z\setminus\{w\}),\\
 H(v,w;Z)&=\frac1{v-w}\prod_{a\in Z\setminus\{w\}}
       \left(1-\frac1{v-a}\right)\left(1+\frac1{w-a}\right).
 \end{split}
\end{equation}
On the right side, $K$ is evaluated recursively on the remaining lists, starting from $K(\varnothing;\varnothing)=1$ and omitting zero terms before continuing.\leanfn[5112]{Lieb/BoundedBox/WeakPeeling.lean}{Lieb.Seminormal.col_trace}

To verify \eqref{eq:swap-recursion}, fix a standard Young tableau of shape $\delta$.
In Young's seminormal form, we act on functions $f$ of legal insertion orders $T$ of the remaining cells $\nu/\delta$ by
\[
 (s_j f)(T)=\frac1d f(T)-\left(1+\frac1d\right)f(s_jT),
 \qquad d=c_{j+1}-c_j,
\]
where $c_j$ is the content of the cell in position $j$ of $T$, and $f$ is taken to be zero at any illegal order.
In this convention, a function alternating on a block of positions satisfies $s_j f=-f$, which forces $f(s_j T)=f(T)$ whenever $d\ne\pm1$ and forces $f(T)=0$ whenever $d=1$ (two adjacent cells in the same row, where $s_j T$ is illegal).
Because adjacent exchanges connect all legal orders and can bring any two adjacent cells in a row into consecutive positions, such a function is constant over legal orders of the block and vanishes unless those cells form a vertical strip.
Thus the indicator function of the legal orders with $Z$ first and $U$ second spans the selected line in $[\nu]$.
Because the block swap preserves alternation in both blocks, evaluating the swapped indicator at any such order gives the compressed scalar $K(U;Z)$.

We evaluate the swap in $t$ successive sweeps, each moving the active block of $t$ positions one place to the right.
Initially the active block contains $Z$.
In a sweep with active cells $A$ in local positions $1,\dots,t$ and the next incoming cell $v$ of $U$ in position $t+1$, expand $s_t s_{t-1}\cdots s_1$ in local coordinates, starting with the rightmost pair of positions and moving left.
The function to which this word is applied is alternating on positions $2,\dots,t+1$, since the remaining sweeps transport that block to the end.
For the final indicator to be nonzero, the cell $w$ left in position $1$ must be an old cell of $Z$.
For any legal choice of $w$ leaving a vertical remaining block, the coefficient multiplying the common value on the remaining orders is
\begin{equation}\label{eq:one-sweep}
 \frac{(-1)^{t-1}}{v-w}\prod_{a\in A\setminus\{w\}}\left(1+\frac1{w-a}\right).
\end{equation}
If $w$ sits last in $A$, its comparison with $v$ must leave $w$ in place and every comparison to its left must exchange $w$ past the preceding cell.
In general, for each cell $a$ to the right of $w$ in $A$, we sum the two possibilities at the right end and induct on the length of this suffix, using
\[
 \frac1{v-a}\frac1{a-w}
 -\left(1+\frac1{v-a}\right)\frac1{v-w}
 =-\left(1+\frac1{w-a}\right)\frac1{v-w}.
\]
Here the first term leaves $a$ in place and passes $a$ to the left, while the second exchanges $a$ with $v$ and passes $v$ to the left.
The active contents in $A$ are distinct, and the addable cell $v$ has content different from every row end in $A$.
An exchange blocked by two cells in the same column has $d=-1$ and hence coefficient zero.
The only possible row obstruction, given that the remaining block is vertical, is between $w$ and $v$, which cannot exchange if $w$ is to stay in position $1$.

Multiplying \eqref{eq:one-sweep} over all $t$ sweeps gives an overall sign of $(-1)^{t(t-1)}=1$.
Each earlier incoming cell $v$ remains in the active set and contributes a factor $1+1/(w'-v)$ when a later old cell $w'\in Z$ leaves.
Grouping this factor with the sweep where $v$ entered produces the factor $1-1/(v-w')$ in \eqref{eq:swap-recursion}.
This formula also accounts for the omitted illegal choices automatically.
If $w$ cannot go first, the cell immediately above it is still present, giving $a=w+1$ and hence $1+1/(w-a)=0$.
If the remaining block is not vertical, an old cell $a=v-1$ remains in the row of $v$, giving $1-1/(v-a)=0$.
Both cases produce a zero factor in $H$.

\paragraph{Isolating the desired addition.}
Take $\rho=\beta$ and $t=p$, and work first in dimension $\dim V=r$.
Taking the partial transpose on $W$ sends $T_\delta$ to $L_\delta^*L_\delta$ on $E_\beta\otimes W^*$, where $L_\delta:E_\beta\otimes W^*\to E_\delta$ is given by
\[
 L_\delta(u\otimes\phi)=(1\otimes\phi)i_\delta u.
\]
Indeed, writing $i_\delta u=\sum_a u_a\otimes e_a$ in an orthonormal basis of $W$, the transposed matrix element between $u\otimes e_a^*$ and $v\otimes e_b^*$ is $\langle u_a,v_b\rangle$.
By Schur's lemma, $L_\delta L_\delta^*$ is a scalar multiple of the identity on $E_\delta$, and its trace is $\dim E_\beta$ because $i_\delta$ is an isometry.
Thus the partial transpose $L_\delta^*L_\delta$ is $\dim E_\beta/\dim E_\delta$ times the orthogonal projector onto the copy of $E_\delta$ inside $E_\beta\otimes W^*$.
Because $W^*\cong\det^{-1}\otimes\bigwedge^{r-p}V$ in dimension $r$ and $\beta_r\ge1$, these projectors give the full multiplicity-free decomposition of $E_\beta\otimes W^*$.

Now the tensor product of unit highest weight vectors of $E_\beta$ and $W$ is a highest weight vector of weight $\xi=\beta+(1^p)$.
The Haar average over $U(r)$ of the rank-one projector onto its orbit vectors is the projector onto $E_\xi$ divided by $\dim E_\xi$.
Its partial transpose on $W$ is positive semidefinite, being an average of product projectors, and is $U(r)$-invariant on $E_\beta\otimes W^*$.
It is therefore a nonnegative linear combination of the projectors onto $E_\delta$ just found.
Transposing back and rescaling gives coefficients $a_\delta\ge0$ satisfying
\[
 \sum_\delta a_\delta K(\nu/\beta;\beta/\delta)=\mathbf1_{\nu=\xi}
 \qquad(\ell(\nu)\le r,\ \nu/\beta\text{ a vertical }p\text{-strip}).
\]

\paragraph{Canceling the other additions.}
Return to dimension $\dim V\ge n=|\lambda|$, where additions below row $r$ also survive.
For each vertical $p$-strip $Z=\beta/\delta$, start at stage $0$ with the swap operator above weighted by $a_\delta$.
Write $v_i=i-r-1$ for the contents of the $p$ cells in the new bottom row of $\lambda$.
At stage $j$ with $0\le j<p$, take base shape $(\beta,j)$ (omitting a zero part when $j=0$) and a swap of size $p-j$.
For each ordered choice $z_1,\ldots,z_j$ of distinct cells from $Z$, put $Z_i=Z\setminus\{z_1,\ldots,z_{i-1}\}$, use the removal $Z_{j+1}$, and assign the swap weight
\[
 a_\delta\prod_{i=1}^j\bigl(-H(v_i,z_i;Z_i)\bigr).
\]
These weights are nonnegative since $v_i\le p-r-1<\min Z$ makes $1/(v_i-z_i)<0$, $1-1/(v_i-a)>0$, and $1+1/(z_i-a)\ge0$ for $a\in Z_i\setminus\{z_i\}$.
Whenever the weight is nonzero, the removal stays legal at each step, because freeing a cell below one still present in its column gives a zero factor in $H$, and $\beta_r-1\ge j$ keeps row $r$ at least as long as row $r+1$.

Only stage $0$ contributes to shapes of height at most $r$, where the total trace is $\mathbf1_{\nu=\xi}$.
For any shape extending below row $r$, the tail below row $r$ must be a hook $(m,1^l)$ with $1\le m\le p$, since adding a vertical strip extends each row by at most one cell.
For $1\le m<p$, such a shape arises only at stages $m-1$ and $m$.
In stage $m-1$, insert $v_m$ first (which is legal since $\beta_r\ge p$) and use the same order as in stage $m$ for all further cells.
Then \eqref{eq:swap-recursion} expands the stage $m-1$ contribution into the exact negatives of the stage $m$ contributions, one for each choice of $z_m\in Z_m$, canceling them completely.
The only remaining tail has $m=p$, which forces $l=0$ and gives $\lambda$ itself.
Thus the weighted trace is $1$ on $[\xi]$, zero off $[\xi]$ and $[\lambda]$, and $-f^\xi/f^\lambda$ on $[\lambda]$ by \eqref{eq:swap-balance}.
Applying \eqref{eq:gram-average} gives $f^\xi(I_\xi(A)-I_\lambda(A))/n!\ge0$, proving the theorem.
\end{proof}

\section{Height reduction and the width of a maximizer}\label{sec:rank}

We now compare a partition with shapes of strictly smaller height by removing its first row and redistributing those cells in a horizontal strip.
For small heights, this comparison yields the following uniform result.
\begin{theorem}\label{rank:eleven}\thmleanfn{\leanfn[62]{LiebAll/Rank/Eleven.lean}{LiebAll.Rank.normImmanant_le_permanent_of_durfeeRank_le_eleven}}
For every partition $\lambda$ of Durfee rank at most eleven and every Hermitian positive semidefinite matrix $A$ of the same order, $I_\lambda(A)\le\per(A)$.
In particular this holds for all partitions through order $143$.
\end{theorem}
For larger heights, we combine the same mechanism with area bounds on the diagram to sharpen the width bound in \eqref{eq:peel}.

\begin{theorem}\label{rank:width}\thmleanfn{\leanfn[43]{LiebAll/Assembly/Width.lean}{Lieb.AllOrders.narrow}}
For the maximizing partition $\mu$ of minimal height in a putative counterexample from Section~\ref{sec:reduction}, one has $h\ge12$ and $n\ge144$.
For $144\le n\le960$ one has $w\le W(n,h)$, where $W$ is the integer table in the two indicated files.\leanfn[409]{LiebAll/Cycles/WidthTable.lean}{LiebAll.Rank.widthBound}\textnormal{\textsuperscript{,}}\leanfn[456]{LiebAll/Cycles/UpperWidths.lean}{LiebAll.Rank.upperWidth}
For larger orders the following bounds hold.
\[
 \frac{w}{h}\le
 \begin{cases}
  \num{2.50} & 961\le n\le1295,\\
  \num{2.68} & 1296\le n\le2400,\\
  \num{3.08} & 2401\le n\le6399,\\
  \num{4.076} & n\ge6400.
 \end{cases}
\]
\end{theorem}

For each $n$, the entries of $W(n,h)$ begin at height $h=12$, with zero recording an excluded pair $(n,h)$.
For example, $W(144,12)=12$, matching the fact that \eqref{eq:area} already forces the $12\times12$ square at $n=144$.
Later, these width bounds will control the row lengths entering the character estimates.
In this section, we prove Theorems~\ref{rank:eleven} and~\ref{rank:width} by comparing contractions of different degrees acting on the same product of vectors.

\subsection{First row comparison}

Write $\lambda=(q,\beta)$, where $\beta$ has $r$ rows and $1\le r<q$.
In the application to the maximizing partition $\mu$, we take $q=w$ and $r=h-1$.
Let $H_r$ denote the probability distribution on partitions $\nu$ obtained by adding a horizontal $q$-strip to $\beta$, with weights proportional to $d_r(\nu)$, the dimensions of the Schur modules of shape $\nu$ in $r$ colors (that is, on $\C^r$).
Since $d_r(\nu)=0$ whenever $\nu$ has more than $r$ rows, $H_r$ is supported on shapes of height at most $r$.
The desired comparison is
\begin{equation}\label{rank:drop}
 I_\lambda(A)\le\sum_{\nu}H_r(\nu)I_\nu(A).
\end{equation}
When $\lambda=\mu$ and $A=B$, \eqref{rank:drop} is impossible, because every summand of positive weight would have to attain the maximum $I_\mu(B)$, contradicting the minimality of $h$.

We first reduce \eqref{rank:drop} to a positivity inequality on product tensors.
Divide the $n$ tensor labels into $m=n-q$ long labels (corresponding to $\beta$) and $q$ short labels (corresponding to the first row).
Let $E^{(k)}$ be the average over all permutations formed by $k$ disjoint transpositions, each exchanging one long label with one short label.
Define the matching operator
\[
 \mathcal F_z=\sum_{k=0}^{\min(m,q)}
    \frac{\fall mk\binom qk}{z^{\overline k}} E^{(k)},
 \qquad z^{\overline k}=\prod_{j=0}^{k-1}(z+j).
\]
To compute its spectrum, let $C_l(z)=\sum_{\sigma\in S_l}z^{\#\mathrm{cycles}(\sigma)}\sigma$, counting fixed points as $1$-cycles.
Building a permutation on $l$ letters by inserting each label either in a new cycle or after one of the previous labels gives the factorization
\[
 C_l(z)=\prod_{j=1}^l\left(z+\sum_{a<j}(a\,j)\right).
\]
In Young's basis, the Jucys--Murphy sum in the $j$th factor acts by the content of the cell containing $j$.
Hence $C_l(z)$ acts on $[\rho]$ by the scalar $\prod_{x\in\rho}(z+c(x))$.

Now factor $C_{m+q}(z)=C_{\mathrm{mix}}(z)C_m(z)$ by deleting the short labels from each cycle to extract the induced permutation on the $m$ long labels.
The factor $C_{\mathrm{mix}}(z)$ sums over permutations with at most one long label per cycle, weighting only cycles consisting entirely of short labels by $z$.
After symmetrizing the short slots on both sides, all terms of $C_{\mathrm{mix}}(z)$ that move the same set of $k$ long labels produce the same operator, because independent permutations of the short inputs and outputs reduce each such term to a matching on those $k$ long labels.
In each term, every chosen long label carries a nonempty ordered list of short labels in its cycle, while the remaining short labels form a permutation weighted by cycles.
Thus the total weight for a fixed set of $k$ long labels is
\[
 q!\,[x^q]\left(\frac{x}{1-x}\right)^k(1-x)^{-z}
 =\fall qk(z+k)^{\overline{q-k}}.
\]
Summing over all $\binom mk$ choices of the $k$ long labels yields $z^{\overline q}\mathcal F_z$ after symmetrizing the short slots.
Dividing the eigenvalue of $C_{m+q}(z)$ on $[\nu]$ by that of $C_m(z)$ on $[\beta]$ shows that on the Pieri summand of shape $\nu$ over a single Specht line of type $\beta$, the eigenvalue of $\mathcal F_z$ is
\begin{equation}\label{rank:ordinary}
 \frac{\prod_{x\in\nu/\beta}(z+c(x))}{z^{\overline q}}.
\end{equation}
Here and below we compute with a generic parameter $z$ and specialize the resulting rational identities wherever both sides are regular.

At $z=r$, the dimension formula $d_r(\rho)=(f^\rho/|\rho|!)\prod_{x\in\rho}(r+c(x))$ and the Pieri identity $\sum_\nu d_r(\nu)=d_r(\beta)d_r((q))$ show that multiplying \eqref{rank:ordinary} by $f^\nu/n!$ gives
\[
 \frac{f^\beta}{m!\,q!}\frac{d_r(\nu)}{d_r(\beta)d_r((q))}
 =\frac{f^\beta}{m!\,q!}H_r(\nu).
\]
At $z=-q$, since $\beta_1\le q$, any horizontal $q$-addition reaching column $q+1$ must place a cell at $(1,q+1)$ of content $q$, which gives a zero factor $-q+q$.
The only surviving addition places one cell in each column from $1$ through $q$, producing $\lambda=(q,\beta)$.
Its added cell in column $j$ lies in row $\lambda'_j$, so its factor is $-q+j-\lambda'_j$, the negative of the first-row hook length of $\lambda$ in column $j$.
Since $(-q)^{\overline q}=(-1)^q q!$ and the remaining hook lengths of $\lambda$ match those of $\beta$, the hook-length formula gives coefficient $f^\beta/(m!\,q!)$ at $\lambda$.
Applying \eqref{eq:gram-average} to the compressed operator $\mathcal F_r-\mathcal F_{-q}$ therefore yields
\[
 \frac{f^\beta}{m!\,q!}\left(\sum_\nu H_r(\nu)I_\nu(A)-I_\lambda(A)\right).
\]
To prove \eqref{rank:drop}, it thus suffices to show that $\mathcal F_r-\mathcal F_{-q}$ has nonnegative quadratic form on every product of a long vector in $E_\beta(V)$ and a symmetrized product of $q$ short vectors.

\paragraph{Restriction to the short span.}
Test the short factor first on $y^{\otimes q}$ for a unit vector $y\in V$.
On the long tensor factor $V^{\otimes m}$, let $l$ denote the occupation number in direction $y$, meaning the eigenvalue of the sum of the $m$ one-slot orthogonal projections onto $y$.
A matching of size $k$ places these projections on $k$ distinct long slots, so the average $E^{(k)}$ acts on the occupation-$l$ subspace by $\binom lk/\binom mk$.
Consequently, the short matrix element of $\mathcal F_z$ against $y^{\otimes q}$ acts by
\begin{equation}\label{rank:occupation}
 \sum_{k=0}^{\min(l,q)}\binom lk\frac{\fall qk}{z^{\overline k}}
 =\frac{(z+l)^{\overline q}}{z^{\overline q}},
\end{equation}
by the binomial convolution for rising factorials.

Enclose the $q$ short vectors in a $q$-dimensional subspace $D\cong\C^q$, enlarging $V$ if necessary.
Under restriction to $D$, branching decomposes $E_\beta(V)$ into a direct sum of $E_\gamma(D)\otimes M_{\beta/\gamma}$ over subdiagrams $\gamma\subseteq\beta$, with multiplicity spaces $M_{\beta/\gamma}$.
For $y\in D$, the occupation operator acts only on $E_\gamma(D)$.
Because the matrix elements against $y^{\otimes q}$ determine an operator on $\Sym^q(D)$ uniquely by comparing coefficients in $y$ and $\bar y$, \eqref{rank:occupation} implies that on each summand the compressed operator coincides with the matching operator on $|\gamma|$ long slots, acting trivially on $M_{\beta/\gamma}$.
We can therefore test one summand $E_\gamma(D)$ at a time.

Write $E_\gamma$ for the Schur module of shape $\gamma$ in $\C^q$, and take an arbitrary $u\in E_\gamma$ together with a symmetric product $v=v_1\odot\cdots\odot v_q$.
Set $b=\gamma_1$, with $b=0$ for the empty diagram.
Identify the bottom cells of the columns of $\gamma$ with their distinct contents, forming the set
\[
 Z=\{j-\gamma'_j:1\le j\le b\}.
\]
A subset $S\subseteq Z$ is \emph{legal} if deleting its cells leaves a valid Young diagram $\gamma-S$.
Equivalently, $c\in S$ and $c+1\in Z$ imply $c+1\in S$, because consecutive contents in $Z$ correspond to adjacent columns of equal height.
Since $\gamma\subseteq\beta$ has at most $r$ rows and width $b$, every $c\in Z$ satisfies $1-r\le c\le b-1$.

\paragraph{Partial transpose.}
Taking the partial transpose on the long factor preserves the quadratic form on pure tensors $u\otimes v$ when the long vector $u$ is conjugated to $\bar u$.
To diagonalize the transposed operator, pad $\gamma$ with zeros to $q$ parts and use the duality isomorphism
\[
 \overline{E_\gamma}\cong\det^{-b}\otimes E_{\gamma^c},
 \qquad \gamma^c=(b-\gamma_q,\ldots,b-\gamma_1).
\]
On the dual of the occupation-$l$ subspace in direction $y$, the weight in direction $y$ is $-l$, so the occupation number in $E_{\gamma^c}$ is $b-l$.
Put $z'=1-z-b-q$.
Reversing the order of the factors gives $(z+l)^{\overline q}=(-1)^q(z'+b-l)^{\overline q}$.
By \eqref{rank:occupation} and polarization, the transposed operator is therefore $(-1)^q(z')^{\overline q}/z^{\overline q}$ times $\mathcal F_{z'}$ on the complement $E_{\gamma^c}$, with the determinant twist $\det^{-b}$ understood.

Horizontal $q$-additions to $\gamma^c$ in $q$ rows correspond by reflection to horizontal $q$-removals from $\gamma$ in which the last part is allowed to become negative.
Since $\gamma_q=0$, each such removal consists of a legal subset $S\subseteq Z$ of size $i$ together with $t=q-i$ cells of row $q$ in columns $0,-1,\dots,1-t$.
The resulting weakly decreasing integer tuple $\eta$ is $\gamma-S$ with last part $-t$, and the corresponding mixed summand of $\overline{E_\gamma}\otimes\Sym^q(\C^q)$ is $\overline{E_\eta}$.
A removed cell of content $c\in S$ reflects to an added cell of content $b-q-c$, contributing $-(z'+b-q-c)=z+2q-1+c$ in \eqref{rank:ordinary}.
The $t$ extra cells in row $q$ have contents $-q,-q-1,\dots,-q-t+1$, so their factors cancel the last $t$ factors of the denominator $z^{\overline q}$.
This proves that the eigenvalue of the transposed operator on the summand $\overline{E_\eta}$ indexed by $S$ is
\begin{equation}\label{rank:lambda}
 \Lambda_S(z)=\frac{\prod_{c\in S}(z+2q-1+c)}{z^{\overline i}}.
\end{equation}
Let $y_S$ be the squared norm of the projection of $\bar u\otimes v$ onto this summand, and write
\[
 \langle f\rangle=\sum_{S\ \mathrm{legal}}y_S f(S).
\]
Evaluating $\Lambda_S(r)-\Lambda_S(-q)$ using $(-q)^{\overline i}=(-1)^i\fall qi$, we see that it suffices to prove, for every $\gamma\subseteq\beta$ and all $u,v$ as above,
\begin{equation}\label{rank:test}
 \langle L\rangle\ge0,\qquad
 L(S)=\Lambda_S(r)-(-1)^i N(S),\qquad
 N(S)=\frac{\prod_{c\in S}(q-1+c)}{\fall qi}.
\end{equation}
In applying this reduction, we retain the inclusion $\gamma\subseteq\beta$ through the restriction step, because knowing only the width and height of $\gamma$ would lose the area information used below.\leanfn[299]{LiebAll/Rank/SpectralDrop.lean}{Lieb.Durfee.firstRow_height_drop_of_sectorBoundOver}

We first give a binomial test that ensures $L(S)\ge0$ for each $S$ separately.
\begin{lemma}\label{lem:binomial}\thmleanfn{\leanfn[4106]{Lieb/BoundedBox/SharpWidthDrop.lean}{Lieb.SWD.firstRow_height_drop_of_binomial_test}\textnormal{\textsuperscript{,}}\leanfn[452]{Lieb/BoundedBox/SharpWidthDrop.lean}{Lieb.SWD.binomial_test_of_sharp_width}}
Let $b_0=\beta_1$ and $K=2\lfloor b_0/2\rfloor$.
Then \eqref{rank:drop} holds if
\begin{equation}\label{eq:binomial}
 \binom{r+K-1}K\binom{q+b_0-2}K\le
 \binom qK\binom{r+2q+b_0-2}K .
\end{equation}
In particular it holds whenever $250q\ge1019r$.
\end{lemma}

\begin{proof}
We have $L(\varnothing)=0$, and $L(S)>0$ for every odd $i$ because $q-1+c\ge q-r>0$ makes both $\Lambda_S(r)$ and $N(S)$ positive.
For even $i\ge2$, order the removed cells of $S$ from left to right.
Since their contents are distinct integers at most $b_0-1$, the $j$th cell has content at most $b_0-i+j-1$, and the ratio $(q-1+c)/(r+2q-1+c)$ increases with $c$.
Replacing each content by this upper bound gives
\[
 \frac{N(S)}{\Lambda_S(r)}
 \le R_i\colonequals
 \frac{\binom{r+i-1}i\binom{q+b_0-2}i}
      {\binom qi\binom{r+2q+b_0-2}i}.
\]
When $b_0\le1$, no even $i\ge2$ occurs.
For $b_0\ge2$, the successive ratios
\[
 \frac{R_{i+1}}{R_i}
 =\frac{r+i}{r+2q+b_0-2-i}\left(1+\frac{b_0-2}{q-i}\right)
\]
increase with $i$.
Thus $R_i\le\max(R_0,R_K)$ for $0\le i\le K$, and since $R_0=1$, the hypothesis \eqref{eq:binomial} yields $R_i\le 1$ and proves the first claim by \eqref{rank:test}.

For the uniform bound, note that $R_i$ increases with $b_0$ at fixed $i$, so setting $b_0=q$ and bounding $R_q$ suffices by the same endpoint argument.
Put $a=r/q$ and $T(x)=x\log x$.
In the sum for $\log R_q$ below, the first logarithm increases in $j$ and the second decreases in $j$.
On each interval $[j,j+1]$, the first summand is bounded above by the first integrand (by monotonicity) and the second summand is bounded above by the second integrand (since $2q-2-j<2q-x$), giving
\begin{align*}
 \log R_q
 &=\sum_{j=0}^{q-1}\left(\log\frac{r+j}{q-j}+\log\frac{2q-2-j}{r+3q-2-j}\right)\\
 &<\int_0^q\left(\log\frac{r+x}{q-x}+\log\frac{2q-x}{r+3q-x}\right)\,dx\\
 &=q\bigl(T(1+a)-T(a)+T(2)+T(2+a)-T(3+a)\bigr).
\end{align*}
The expression in parentheses has positive derivative $\log((1+a)(2+a)/(a(3+a)))$ for $a>0$, so it increases with $a$.
At $a=250/1019$, it is negative by the exact integer comparison
\[
 2^{2038}1269^{1269}2288^{2288}<250^{250}3307^{3307}.
\]
This proves $R_q<1$ for all $a\le250/1019$.
\end{proof}

\subsection{Newton coefficients and marked contractions}

When Lemma~\ref{lem:binomial} fails to make $L(S)$ pointwise nonnegative, we must offset negative values of $L(S)$ on large removals $S$ against positive contributions from smaller removals.
To do this, we expand $\Lambda_S(z)$ in the basis $1/z^{\overline k}$ and express the resulting expectations as norms of explicit Pieri contractions.

For $J\subseteq S$ write
\[
 \omega(J,S)=\prod_{c\in J}\prod_{d\in S\setminus J}
       \left(1+\frac{1}{c-d}\right).
\]
Because $c$ and $d$ are distinct integers, each factor is nonnegative and vanishes if and only if $d=c+1$.
In particular, if $S$ is legal, then $\omega(J,S)=0$ whenever $J$ is illegal.
We will use the two identities
\begin{align}
 \sum_{\substack{J\subseteq S\\|J|=k}}\omega(J,S)&=\binom ik,\label{rank:wsum}\\
 \omega(J,S)\omega(S,Z)&=\omega(J,Z)\omega(S\setminus J,Z\setminus J).
 \label{rank:cocycle}
\end{align}
The cocycle identity \eqref{rank:cocycle} follows directly by splitting the products.
For \eqref{rank:wsum}, let $\Delta$ be the Vandermonde determinant on the $i$ sites $c\in S$.
Translating the sites in $J$ by $1$ multiplies $\Delta$ by $\omega(J,S)$.
Summing these shifted determinants with weights $u^{|J|}$ replaces each polynomial column $f(c)$ by $f(c)+u f(c+1)$, which in the monomial basis is a triangular column change with diagonal $1+u$, yielding $(1+u)^i\Delta$.

Let $[X^{\underline k}]$ denote the coefficient of $X^{\underline k}$ in the falling factorial basis.
For distinct sites $x_c$ ($c\in S$), the same determinant argument gives
\begin{equation}\label{rank:det}
 \prod_{c\in S}(X+x_c)=
 \sum_{J\subseteq S}\frac{\Delta(x+\mathbf1_J)}{\Delta(x)}
       \prod_{c\in J}x_c\, X^{\underline{i-|J|}} .
\end{equation}
Indeed, form the $i\times i$ determinant with rising factorial columns $x^{\overline j}$ ($0\le j<i$), and replace each column by $x^{\overline j}+u x^{\overline{j+1}}$.
Expanding by rows produces the weighted shifts since $x^{\overline{j+1}}=x(x+1)^{\overline j}$.
Expanding by columns leaves, at degree $l$ in $u$, the minor omitting column $i-l$ from the $i+1$ columns of degrees $0,\ldots,i$.
Appending a row evaluated at $-X$ to these $i+1$ columns and expanding along that row evaluates $\prod_{c\in S}(X+x_c)$ in terms of the same minors, giving \eqref{rank:det}.

Define $A_k(S)=0$ for $k>i$ and, for $0\le k\le i$, define the Newton coefficients
\begin{equation}\label{rank:newton}
 A_k(S)=\sum_{\substack{J\subseteq S\\|J|=k}}
          \omega(J,S)\prod_{c\in J}(2q-i+c).
\end{equation}
These numbers are nonnegative and satisfy $A_0(S)=1$.
Setting $x_c=2q-i+c$ and $X=z+i-1$ in \eqref{rank:det} gives $X+x_c=z+2q-1+c$, and dividing by $z^{\overline i}$ yields
\begin{equation}\label{rank:expansion}
 \Lambda_S(z)=\sum_{k=0}^i \frac{A_k(S)}{z^{\overline k}}.
\end{equation}
For rational computations, $A_k(S)$ is the $(i-k)$th forward difference of $\prod_c(X+2q-i+c)$ at zero, divided by $(i-k)!$.\leanfn[53]{LiebAll/Rank/WidthMassNewton.lean}{LiebAll.Rank.WidthMass.expansion}

Call a legal removal $J\subseteq Z$ of size $k$ a \emph{mark}.
Write $T_J$ for the contraction obtained by embedding $E_\gamma$ isometrically into $E_{\gamma-J}\otimes\Sym^k(\C^q)$ via the Pieri map, conjugating, and pairing the resulting $k$ conjugate symmetric slots with $k$ of the $q$ short slots of $v$.
Set
\[
 P(J)=\omega(J,Z)\prod_{c\in J}(b-c),\qquad
 M_J=\binom qk P(J)\,\|T_J(\bar u\otimes v)\|^2 .
\]
For $s=|\gamma|$, the hook-length degree formula applied to the transposed shape gives $f^{\gamma-J}/f^\gamma=P(J)/\fall sk$.
Indeed, the shifted column lengths $\gamma'_j+b-j=b-c$ decrease by one on $J$, contributing $\omega(J,Z)$ from the Vandermonde factor and $\prod_{c\in J}(b-c)$ from the factorials.\leanfn[17]{LiebAll/Rank/Weyl.lean}{LiebAll.Rank.sliceWeight_spechtChar}
In particular, $P(J)>0$ for every legal mark $J$.
We claim that
\begin{equation}\label{rank:marked}
 M_J=\sum_{S\supseteq J}y_S\omega(J,S)\prod_{c\in J}(2q-|S|+c),
 \qquad \sum_{|J|=k}M_J=\langle A_k\rangle .
\end{equation}
Here and below, sums of masses run over legal sets.

\paragraph{Splitting a horizontal strip.}
Let $X$ be any horizontal strip of size $l$.
In Young's orthogonal basis indexed by the legal insertion orders of $X$, we claim that the unit symmetric vector has squared mass
\begin{equation}\label{rank:slice}
 \frac{\omega(J,X)}{\binom lk}
\end{equation}
on the orders ending with the cells of $J$, where $|J|=k$.
To verify this, assign an insertion order with contents $x_1,\dots,x_l$ the weight
\[
 B(x_1,\dots,x_l)=\prod_{a<b}\left(1+\frac1{x_b-x_a}\right).
\]
Illegal orders have weight zero because they reverse two consecutive cells of a row (giving $x_b-x_a=-1$).
For an adjacent interchange with $d=x_{j+1}-x_j$, Young's orthogonal matrix has first row $(1/d,\sqrt{1-d^{-2}})$, so the squared coordinate ratio of its $+1$ eigenvector is $(d-1)/(d+1)$, matching the ratio of the new weight to the old.
Since adjacent interchanges connect all legal orders, the squared coordinates of the unit symmetric vector are proportional to $B$.
The sum of $B$ over all orders is $l!$, by induction on $l$ summing over the last cell with \eqref{rank:wsum}.
Fixing the last $k$ cells to be $J$ separates out a cross factor $\omega(J,X)$ and leaves internal sums $k!$ and $(l-k)!$, proving \eqref{rank:slice}.

By Schur--Weyl duality, \eqref{rank:slice} is also the squared overlap between the direct Pieri embedding for $X$ and the two-step embedding obtained by first removing $J$ and then $X\setminus J$, with the symmetric power split into two groups of slots.
Indeed, fixing the intermediate shape and requiring symmetry in both groups picks out a single line by the Pieri rule.
The formula continues to hold for integer highest weights with a negative last part, because tensoring by a power of the determinant translates all contents by the same constant.

\paragraph{Normalization of the contraction.}
On the summand $\overline{E_\eta}$ indexed by $S$, the full removed strip $X=\gamma/\eta$ consists of $S$ together with the $t=q-i$ tail cells in row $q$.
Put $\alpha=\gamma-J$ and $W_j=\Sym^j(\C^q)$.
By the Pieri rule, the target $\overline{E_\alpha}\otimes W_{q-k}$ of $T_J$ contains $\overline{E_\eta}$ only if $J\subseteq S$.
In that case, let
\[
 U:E_\gamma\to E_\alpha\otimes W_k,\qquad
 V_0:E_\alpha\to E_\eta\otimes W_{q-k},\qquad
 V_1:E_\gamma\to E_\eta\otimes W_q
\]
be the Pieri isometries, and let $D:W_q\to W_{q-k}\otimes W_k$ be the inclusion.
Write $d_\rho=\dim E_\rho$.
Viewing the coefficients of $V_1$ as a map $\overline{E_\eta}\to\overline{E_\gamma}\otimes W_q$ yields an isometry after multiplying by $\sqrt{d_\eta/d_\gamma}$, since tracing $V_1V_1^*$ over $W_q$ gives $(d_\gamma/d_\eta)1_{E_\eta}$ by $GL$-invariance and comparing traces.
The analogous normalizing factor for $V_0$ is $\sqrt{d_\eta/d_\alpha}$.
Between these two normalized copies of $\overline{E_\eta}$, $T_J$ acts by a scalar.
Tracing over $\overline{E_\eta}$ and dividing by $d_\eta$ expresses this scalar as
\[
 \frac{\tr\bigl(((V_0\otimes1)U)^*(1\otimes D)V_1\bigr)}
 {\sqrt{d_\gamma d_\alpha}} .
\]
The numerator is $d_\gamma$ times the Pieri overlap just computed, so the eigenvalue of $T_J^*T_J$ on the summand $\overline{E_\eta}$ is $(d_\gamma/d_\alpha)\omega(J,X)/\binom qk$.
The hook-content formula and the telescoping product over the $t$ tail cells give
\[
 \frac{d_\gamma}{d_\alpha}=\frac{\prod_{c\in J}(q+c)}{P(J)},
 \qquad
 \omega(J,X)=\omega(J,S)\prod_{c\in J}\frac{2q-i+c}{q+c}.
\]
Multiplying by $\binom qk P(J)$ proves the first identity in \eqref{rank:marked}, and summing over $|J|=k$ using \eqref{rank:newton} gives the second.\leanfn[103]{LiebAll/Rank/JointMass.lean}{LiebAll.Rank.sum_pool}

\subsection{Joint trace inequality}

We next compare the mass $M_S$ of a mark $S$ of size $i$ to the masses of all smaller marks $J\subset S$ of a fixed size $k<i$.
Put $C=\binom ik$ and $p_J=\omega(J,S)/C$.
By \eqref{rank:wsum}, the weights $p_J$ form a probability distribution on the legal $k$-subsets $J\subset S$.
For arbitrary real numbers $a_J$, we claim
\begin{equation}\label{rank:joint}
 \left(\sum_J a_Jp_J\right)^2 M_S
 \le\binom qi\sum_J a_J^2p_J\frac{P(S)}{P(J)}M_J .
\end{equation}

To prove \eqref{rank:joint}, take the Pieri isometry removing $J$ from $\gamma$ and follow it on its first factor by the Pieri isometry removing $S\setminus J$ from $\gamma-J$.
With $\delta=\gamma-S$, the resulting maps have target
\[
 E_\delta\otimes\Sym^{i-k}(\C^q)\otimes\Sym^k(\C^q).
\]
By \eqref{rank:slice} applied to the horizontal strip $S$, symmetrizing the last $i$ slots gives $\sqrt{p_J}$ times the Pieri isometry for $S$, after choosing phases.
Now conjugate and contract the last $k$ slots against $v$.
The resulting vectors $B_J$ have squared norms $\|T_J(\bar u\otimes v)\|^2$ (because the second Pieri map is an isometry) and are mutually orthogonal, since their long factors lie in the inequivalent intermediate types $\overline{E_{\gamma-J}}$.

Form the combination $B_*=\sum_J a_J\sqrt{p_J}B_J$.
Fix a basis index of $\overline{E_\delta}$ and the last $t=q-i$ short indices.
The remaining $i-k$ conjugate-long slots and $i-k$ short slots then form a square matrix $D$.
Its rank is at most $\binom qk$.
Indeed, group the terms of the symmetric product $v=v_1\odot\cdots\odot v_q$ by which $k$ of the $q$ short labels are paired in the first contraction.
For each of the $\binom qk$ choices, the remaining short slots carry the symmetric product of the remaining $q-k$ labels with the same $t$ indices fixed, independently of $J$.
Because all $B_J$ share this common span, the rank bound $\binom qk$ applies once to the entire sum $B_*$.\leanfn[18]{LiebAll/Rank/JointSpectator.lean}{Lieb.Durfee.joint_spectator}
Taking the trace of each matrix $D$ pairs all $i$ slots against symmetric tensors and therefore produces the corresponding entry of $(\sum_J a_Jp_J)T_S(\bar u\otimes v)$.
Applying $|\tr D|^2\le\operatorname{rank}(D)\|D\|_{\mathrm{HS}}^2$ to each matrix, summing over the fixed indices, and using the orthogonality of the $B_J$ gives
\[
 \left(\sum_J a_Jp_J\right)^2\|T_S(\bar u\otimes v)\|^2
 \le\binom qk\sum_J a_J^2p_J\|T_J(\bar u\otimes v)\|^2 .
\]
Substituting the definitions of $M_S$ and $M_J$ proves \eqref{rank:joint}.\leanfn[44]{LiebAll/Rank/JointTrace.lean}{Lieb.Durfee.joint_trace}\textnormal{\textsuperscript{,}}\leanfn[79]{LiebAll/Rank/JointPrice.lean}{LiebAll.Rank.joint_price}

To choose good coefficients $a_J$ in \eqref{rank:joint}, define for $z>\max S$
\begin{align*}
 R_k(S;z)&=[X^{\underline k}]\prod_{c\in S}(X+z-c)
    =\sum_J\omega(J,S)\prod_{c\in S\setminus J}(z-c),\\
 U_k(S;z)&=\sum_J\omega(J,S)
     \left(\prod_{c\in S\setminus J}(z-c)\right)^{-1/2}.
\end{align*}
Here the sums can run over all $k$-subsets $J\subseteq S$, even for an arbitrary set $S$ of distinct integer contents.
The expansion of $R_k$ follows from \eqref{rank:det} applied to the reflected sites $z-c$ with the shift placed on $S\setminus J$.
Applying Jensen's inequality to the convex function $x\mapsto x^{-1/2}$ under the probability distribution $p_J=\omega(J,S)/C$ gives
\begin{equation}\label{rank:jensen}
 U_k(S;z)^2\ge C^3/R_k(S;z).
\end{equation}
In \eqref{rank:joint}, take $a_J=\bigl(\prod_{c\in S\setminus J}(q-c)\bigr)^{-1/2}$, the inverse square root appearing in $U_k(S;q)$.
By the cocycle identity \eqref{rank:cocycle} and $b\le q$,
\[
 a_J^2p_J\frac{P(S)}{P(J)}
 =\frac{\omega(S\setminus J,Z\setminus J)}{C}
     \prod_{c\in S\setminus J}\frac{b-c}{q-c}
 \le \frac{\omega(S\setminus J,Z\setminus J)}{C}.
\]
Consequently,
\begin{equation}\label{rank:allocated}
 \frac{C^2 M_S}{R_k(S;q)\binom qi}
 \le\frac{U_k(S;q)^2 M_S}{C\binom qi}
 \le\sum_J\omega(S\setminus J,Z\setminus J)M_J .
\end{equation}
For each fixed mark $J$ of size $k$, summing the weights $\omega(S\setminus J,Z\setminus J)$ on the right over all legal $S$ of size $i$ containing $J$ gives at most $\binom{b-k}{i-k}\le\binom{q-k}t$, by \eqref{rank:wsum}.\leanfn[97]{LiebAll/Rank/Jensen.lean}{LiebAll.Rank.recip_square}\textnormal{\textsuperscript{,}}\leanfn[93]{LiebAll/Rank/JointRoot.lean}{LiebAll.Rank.joint_root}\textnormal{\textsuperscript{,}}\leanfn[50]{LiebAll/Rank/JointAllocation.lean}{LiebAll.Rank.allocation_bound}
In particular, when $b=i=q$, the only legal subset of size $q$ is $S=Z$, so $M_Z=\langle A_q\rangle$ and summing over $J$ yields
\begin{equation}\label{rank:full}
 \langle A_k-D A_q\rangle\ge0
 \qquad\text{for }D\le U_k(Z;q)^2/\binom qk .
\end{equation}

\subsection{Computation through height eleven}

\paragraph{Heights two through seven.}
Take $1\le r\le6$ and $q\ge r+1$.
By Lemma~\ref{lem:binomial}, all widths $q\ge25$ satisfy $250q\ge1019r$, so we need only check $q<25$.
Evaluating \eqref{eq:binomial} over all $1\le b_0\le q<25$ leaves only the two triples $(r,q,b_0)=(6,8,8)$ and $(6,10,10)$.\leanfn[208]{Lieb/Durfee/HeightDropSeven.lean}{Lieb.Durfee.HD7.binomial_test_of_le_five}\textnormal{\textsuperscript{,}}\leanfn[219]{Lieb/Durfee/HeightDropSeven.lean}{Lieb.Durfee.HD7.binomial_test_of_six_not_exc}
In both cases we have $R_{q-2}\le1$, so by the log-convexity of $R_i$ only a full removal of size $i=q$ can give $L(S)<0$.
This requires $\gamma$ to have full width $b=q$ and $S=Z$.
Adding a cell to $\gamma$ below the first row lowers one bottom content in $Z$ and hence decreases $N(Z)/\Lambda_Z(6)$.
For the shapes $(8,3)$, $(8,1,1)$, and $(10,1)$, the ratio $N(Z)/\Lambda_Z(6)$ equals $143/150$, $429/437$, and $5005/5394$, respectively, all below $1$.
Every remaining diagram of the relevant width contains one of these three shapes, except the four diagrams
\[
 (8),\quad (8,1),\quad (8,2),\quad (10).
\]

On these four diagrams, we use the matching operators $E^{(1)}$ and $E^{(q)}$ with $s=|\gamma|$ long slots.
We claim that
\[
 \langle u\otimes v,(qE^{(1)}-E^{(q)})(u\otimes v)\rangle\ge0.
\]
Indeed, choose $q$ ordered long slots and fix the indices of $u$ on the remaining $s-q$ slots, leaving a tensor $u_0\in(\C^q)^{\otimes q}$.
Contract the first slot of $u_0$ against the first slot of $\bar v$, viewing the result as a matrix $M$ on $(\C^q)^{\otimes(q-1)}$.
Because $M$ is a sum of $q$ rank-one operators indexed by the basis of the contracted slot, it factors through $\C^q$ and satisfies
\[
 |\langle v,u_0\rangle|^2=|\tr M|^2
 \le\operatorname{rank}(M)\|M\|_F^2\le q\|M\|_F^2.
\]
Expanding in coordinates identifies $|\langle v,u_0\rangle|^2$ and $\|M\|_F^2$ with the quadratic forms of the full $q$-swap and the first single swap, respectively.
Summing over the fixed indices and averaging over all choices of the $q$ ordered slots gives the claim by the symmetry of $v$.\leanfn[630]{Lieb/Durfee/HeightDropSeven.lean}{Lieb.Durfee.HD7.mSum_q_div_le_mSum_one_div}

Compare the expansion \eqref{rank:expansion} with the definition of $\mathcal F_z$ after taking the partial transpose.
Because the rational functions $1/z^{\overline k}$ are linearly independent by their orders at infinity, $qE^{(1)}$ and $E^{(q)}$ act after partial transpose with eigenvalues $A_1(S)/s$ and $A_q(S)/\fall sq$, respectively.
Subtracting the nonnegative quadratic form just proved from $\langle L\rangle$ shows that it suffices to check
\[
 L(S)-\frac{A_1(S)}s+\frac{A_q(S)}{\fall sq}\ge0
\]
for every legal removal $S$.
This expression vanishes at $S=\varnothing$.
Table~\ref{tab:four-types} gives the minimum over the nonempty legal removals for each of the four shapes.
These numbers follow by substituting $A_1(S)=\sum_{c\in S}(2q-1+c)-\binom i2$ and $A_q(S)=\mathbf1_{i=q}\prod_{c\in S}(q+c)$.\leanfn[1645]{Lieb/Durfee/HeightDropSeven.lean}{Lieb.Durfee.HD7.repaired_eigen_nonneg_of_bad}
This proves \eqref{rank:drop} through height seven.\leanfn[2478]{Lieb/Durfee/HeightDropSeven.lean}{Lieb.Durfee.height_drop_of_core_le_seven}

\begin{table}
\centering
\begin{tabular}{@{}clrr@{}}
\toprule
Width $q$ & Shape $\gamma$ & Nonempty legal removals & Minimum eigenvalue\\
\midrule
$8$  & $(8)$   & $8$  & $11/3$\\
$8$  & $(8,1)$ & $15$ & $91/36$\\
$8$  & $(8,2)$ & $20$ & $23/8$\\
$10$ & $(10)$  & $10$ & $14/3$\\
\bottomrule
\end{tabular}
\caption{The four exceptional shapes at height seven ($r=6$).
The last column gives the minimum of $L(S)-A_1(S)/s+A_q(S)/\fall sq$ over all nonempty legal removals $S$ from $\gamma$.}
\label{tab:four-types}
\end{table}

\paragraph{Heights eight through eleven.}
For $7\le r\le10$, we again begin with the binomial test \eqref{eq:binomial}.
Widths $q\ge42$ satisfy $250q\ge1019r$ and pass by Lemma~\ref{lem:binomial}.
Checking $1\le b_0\le q<42$ with $q>r$ leaves only the even-width pairs in Table~\ref{rank:prices} together with the two odd-width pairs $(r,q)=(10,11)$ and $(10,13)$.

\begin{table}
\centering
\begin{tabular}{ccl}
\toprule
$r$ & $q$ & Nonzero coefficients\\
\midrule
7 & $8,10,12,14$ & $a_1=1/6$\\
8 & $10,12$ & $a_1=1/5$\\
8 & $14,16,18$ & $a_1=1/6$\\
9 & $10$ & $(a_1,a_3)=(112,1)/560$\\
9 & $12,14,16,18$ & $(a_1,a_3)=(600,7)/4200$\\
9 & $20,22$ & $a_1=1/10$\\
10 & $12$ & $(a_1,a_2,a_3)=(3025,25,22)/16500$\\
10 & $14$ & $(a_3,a_5)=(1/608,1/134000)$\\
10 & $16$ & $(a_3,a_5)=(1/615,1/125000)$\\
10 & $18$ & $a_4=1/7200$\\
10 & $20$ & $a_3=1/710$\\
10 & $22$ & $a_3=1/760$\\
10 & $24,26$ & $a_1=1/10$\\
\bottomrule
\end{tabular}
\caption{Coefficients for the even widths. The row for $(10,12)$ is a first test followed by a separate calculation on the remaining types.}
\label{rank:prices}
\end{table}

\paragraph{Even widths.}
Work with shifted contents $x=q-1+c$, which are distinct integers in $[q-r,2q-2]$.
For each pair $(r,q)$ and its nonnegative coefficients $a_k$ in Table~\ref{rank:prices}, we perform two finite checks.
\begin{enumerate}[label=(\roman*), leftmargin=2em]
\item For every size $i<q$ and every $i$-subset $S$ of contents whose shifts lie in $[q-r,2q-2]$, verify
\begin{equation}\label{rank:proper}
 \sum_k a_k A_k(S)\le L(S).
\end{equation}
By the coefficient formula for $A_k$, each side of \eqref{rank:proper} is symmetric in the sites of $S$ and affine in each site separately.
It therefore suffices to test, for each $0\le l\le i$, the configuration consisting of the $l$ lowest and $i-l$ highest available sites.
Indeed, when minimizing $L(S)-\sum_k a_k A_k(S)$, if neither endpoint of the interval is occupied, we can move any one site to an endpoint without increasing the difference.
Fixing an occupied endpoint, shrinking the interval by one, and repeating reaches one of these extreme configurations.
\item For full width $b=q$ and every $q$-subset $Z$ with $L(Z)<0$, verify
\begin{equation}\label{rank:negative}
 \sum_k a_k\big(A_k(Z)-D_k A_q(Z)\big)\le L(Z),
 \qquad D_k=U_k(Z;q)^2/\binom qk.
\end{equation}
For $(10,12)$, we defer this second check to the calculation below.
\end{enumerate}
These checks suffice to establish \eqref{rank:test}.
Indeed, \eqref{rank:proper} forces $L(S)\ge0$ on all proper removals $|S|<q$.
If a full set $Z$ of size $q$ has $L(Z)<0$, then \eqref{rank:proper} and \eqref{rank:negative} together bound $L(S)$ from below pointwise by $\sum_k a_k\big(A_k(S)-D_k A_q(S)\big)$ for every legal $S$, since $A_q(S)=0$ when $|S|<q$.
Taking the weighted sum over $S$ and applying \eqref{rank:full} yields \eqref{rank:test}.\leanfn[46]{LiebAll/Rank/Nine.lean}{LiebAll.Rank.height_drop_eight_nine}\textnormal{\textsuperscript{,}}\leanfn[26]{LiebAll/Rank/Ten.lean}{LiebAll.Rank.height_drop_ten}

We use two shortcuts when checking \eqref{rank:negative}.
First, during a recursive search over $q$-subsets, we can prune all completions of a partial set whenever placing the remaining free sites as high as possible already gives $L\ge0$, since $N/\Lambda(r)$ increases in every site.
Second, we can replace $D_k$ by any certified lower bound, such as the one from \eqref{rank:jensen}.
For example, at $q=14$, a sharper rational estimate uses $d_c=q-c$, $Y_J=\sum_{c\in J}d_c$, and
\[
 Q_J=qY_J+qk(q-k)/2-kY_Z.
\]
Under the probability distribution $p_J=\omega(J,Z)/\binom qk$, the mean of $Q_J$ is zero.
Indeed, comparing coefficients of $s^{k-1}X^{q-k}$ in \eqref{rank:det} with $x_c=s+c$ gives
\[
 \sum_{|J|=k}\omega(J,Z)\sum_{c\in J}c
 =\binom{q-1}{k-1}\sum_{c\in Z}c+\binom qk\frac{k(q-k)}2 .
\]
If positive rationals $m$ and $z$ satisfy $\prod_{c\in J}d_c\ge m z^{Q_J}$ for all marks $J$ of size $k$, then Jensen's inequality gives $\sum_Jp_J\sqrt{\prod_{c\in J}d_c}\ge\sqrt m\sum_J p_J z^{Q_J/2}\ge\sqrt m$.
Since $\prod_{c\in Z\setminus J}d_c=(\prod_{c\in Z}d_c)/(\prod_{c\in J}d_c)$, this gives $D_k\ge\binom qk m/\prod_{c\in Z}d_c$, reducing the square-root estimate to rational product comparisons.\leanfn[37]{LiebAll/Rank/Tilt.lean}{LiebAll.Rank.tilt_gain}\textnormal{\textsuperscript{,}}\leanfn[16]{LiebAll/Rank/Fourteen.lean}{LiebAll.Rank.tilt_payment}
The other larger even widths likewise admit bounds uniform on families of sets.\leanfn[15]{LiebAll/Rank/Sixteen.lean}{LiebAll.Rank.pair_payment}\textnormal{\textsuperscript{,}}\leanfn[48]{LiebAll/Rank/Higher.lean}{LiebAll.Rank.eighteen}\textnormal{\textsuperscript{,}}\leanfn[52]{LiebAll/Rank/CapCertificate.lean}{LiebAll.Rank.two_caps}

\paragraph{The odd widths $11$ and $13$ at $r=10$.}
When $q$ is odd, the full removal has $L(Z)>0$, so negative terms $L(S)<0$ can occur instead at the largest even size $q-1$, and several such subsets can appear on the same diagram $\gamma$.
Define
\[
 F(S)=\sum_{c\in S}(2q-1+c)-6L(S)\ge A_1(S)-6L(S),
\]
where the inequality holds because $A_1(S)=\sum_{c\in S}(2q-1+c)-\binom i2$ by \eqref{rank:expansion}.
The same endpoint check used for \eqref{rank:proper} shows that $F(S)\le0$ whenever $i\ne q-1$.
We then complete the proof by checking all $(q-1)$-subsets $Y$ of the allowed contents as follows.
Whenever $F(Y)>0$, we verify that $q-1\in Y$, which forces $b=q$ for any diagram $\gamma$ supporting $Y$.
Put $X=\{q-1\}$ and $p=\omega(X,Y)/(q-1)$.
For each possible extension $Z=Y\cup\{u\}$ in which $Y$ is legal, let $j$ be the number of sites in $Z$ strictly below $u$.
With weights $(\sigma_0,\sigma_1,\sigma_2,\sigma_3,\ldots)=(1/2,1/3,1/6,0,\ldots)$, we check the rational inequality
\[
 F(Y)\le \sigma_j\frac{pP(X)}{\binom q{q-1}P(Y)}\prod_{c\in Y}(q+1+c).
\]
These checks are purely rational.\leanfn[53]{LiebAll/Rank/OddCases.lean}{LiebAll.Rank.tree_eleven}\textnormal{\textsuperscript{,}}\leanfn[55]{LiebAll/Rank/OddCases.lean}{LiebAll.Rank.tree_thirteen}
Indeed, applying \eqref{rank:joint} to $S=Y$ with only the coefficient of $X$ nonzero gives $pP(X)M_Y\le\binom q{q-1}P(Y)M_X$.
By \eqref{rank:marked}, we have $M_Y\ge y_Y\prod_{c\in Y}(q+1+c)$, so $y_Y F(Y)\le\sigma_j M_X$.
For a fixed full set $Z$, each value of $j$ specifies $u$ uniquely and hence occurs at most once.
Since $\sum_j\sigma_j=1$ and $M_X\le\langle A_1\rangle$, summing over $Y$ gives $\langle A_1-6L\rangle\le\langle F\rangle\le\langle A_1\rangle$, proving \eqref{rank:test}.\leanfn[60]{LiebAll/Rank/OddPayment.lean}{LiebAll.Rank.odd_sector_bound}

\paragraph{Width $12$ at $r=10$.}
For each of the $\binom{21}{12}=293930$ possible full sets $Z$ of shifted contents in $[2,22]$, an initial scan verifies that either $L(Z)\ge0$, or \eqref{rank:negative} holds with the Jensen lower bound $D_k=\binom qk^2/R_k(Z;q)$, or $Z$ appears on a list of $251$ remaining types.\leanfn[14]{LiebAll/Rank/TwelveTypes.lean}{LiebAll.Rank.Twelve.remaining}\textnormal{\textsuperscript{,}}\leanfn[14]{LiebAll/Rank/TwelveChecked.lean}{LiebAll.Rank.Twelve.scan_checked}
To handle those $251$ remaining types, we introduce a second family of inequalities on the same masses $y_S$.
Put $F_0(S)=1$, and when $\gamma_2=q$, define
\[
 F_1(S)=\frac{1}{3q-1-i}\prod_{c\in S}\frac{q-1-c}{q-c}.
\]
Because $b=q=12$, the condition $\gamma_2=q$ means precisely that column $12$ has height at least $2$, or equivalently that the shifted site $22$ (content $11$) is absent from $Z$.
For $\ell=0,1$ whenever $F_\ell$ is defined, we claim that
\begin{equation}\label{rank:filter}
 \big\langle F_\ell(A_k-D A_q)\big\rangle\ge0
 \qquad\text{if } D\le U_k(Z;q-\ell)^2/\binom qk .
\end{equation}

For $\ell=0$, \eqref{rank:filter} is simply \eqref{rank:full}.
For $\ell=1$, distinguish one color in $\C^q$ and project onto weight $-q$ for that color on $\overline{E_\gamma}\otimes\Sym^q(\C^q)$.
Because a color occurs at most once per column in $E_\gamma$, this weight forces $q$ occurrences on the long side $\overline{E_\gamma}$ and zero occurrences on the short side $\Sym^q(\C^q)$.
Thus the projected vector is again a product tensor, with every short vector projected into the $(q-1)$-dimensional span of the remaining colors.
On the long side, branching removes a horizontal strip of size $q$ (every bottom cell of the $q$ columns), leaving the diagram obtained from $\gamma$ by deleting its first row.
The hypothesis $\gamma_2=q$ keeps the width of this reduced diagram equal to $q$, while shifting all bottom contents upward by one.
The same branching on the summand $\overline{E_\eta}$ of signature dual to $\eta=((\gamma-S)_1,\ldots,(\gamma-S)_{q-1},-t)$ deletes $\eta_1=q$, so the sectors correspond under $S\mapsto S+1$, where $S+1$ denotes translation of every site by one.

Now apply the proof of \eqref{rank:full} to the projected vector with $q$ short slots and $q-1$ colors.
In the marked mass formula \eqref{rank:marked}, the factor $2q-i+c$ arises as the color dimension plus $t+c$.
Translating each content $c$ to $c+1$ therefore compensates exactly for reducing the number of colors from $q$ to $q-1$, leaving $A_k(S)$ unchanged.
The trace rank bound still counts the $q$ short labels.
In $P(J)$, however, the factor $b-c$ becomes $q-1-c$ after deleting the first row, replacing $U_k(Z;q)$ with $U_k(Z;q-1)$ in the bound.

Finally, average the projection over all unitary choices of the distinguished color line.
By Schur's lemma, the projected squared mass on the summand $\overline{E_\eta}$ averages to $y_S$ times the dimension ratio
\[
 \frac{\dim E_{(\eta_2,\dots,\eta_q)}(\C^{q-1})}{\dim E_\eta(\C^q)}
   =\prod_{j=2}^q\frac{j-1}{q-\eta_j+j-1},
\]
evaluated by the Weyl dimension formula for integral signatures.
The last denominator ($j=q$, where $\eta_q=-t=i-q$) is $3q-1-i$.
In each earlier row $j$, the ratio of the denominator before removing cells to the denominator after removing cells telescopes to the product of $(q-1-c)/(q-c)$ over the removed contents in that row.
Thus the dimension ratio equals $F_1(S)$ times a positive constant independent of $S$, proving \eqref{rank:filter}.\leanfn[99]{LiebAll/Rank/SaturatedWeight.lean}{LiebAll.Rank.conditioned_cost}\textnormal{\textsuperscript{,}}\leanfn[103]{LiebAll/Rank/SaturatedSchmidt.lean}{LiebAll.Rank.filtered_schmidt}

To obtain a sharp rational lower bound in \eqref{rank:filter}, we condition on one site of the mark.
Applying \eqref{rank:cocycle} and \eqref{rank:wsum} gives
\[
 k U_k(Z;z)=\sum_{c\in Z}\omega(\{c\},Z) U_{k-1}(Z\setminus\{c\};z).
\]
For $z=q-\ell$, round $\sqrt{\binom{11}{k-1}^3/R_{k-1}(Z\setminus\{c\};z)}$ down to a multiple $u_c$ of $10^{-16}$.
By \eqref{rank:jensen}, we may then take
\[
 D_{\ell k}=\frac1{\binom{12}k}
     \left(\frac1k\sum_{c\in Z}\omega(\{c\},Z)u_c\right)^2.
\]
For each of the $251$ remaining types, the verification data supply a list of triples $(\ell,k,p)$ with an admissible $\ell\in\{0,1\}$, $1\le k\le5$, and a nonnegative integer $p$.\leanfn[16]{LiebAll/Rank/TwelvePrices.lean}{LiebAll.Rank.Twelve.plan0}
For every legal subset $S\subseteq Z$, we check
\[
 \sum_{(\ell,k,p)}\frac{p}{10^{12}}F_\ell(S)
           \big(A_k(S)-D_{\ell k}A_q(S)\big)\le L(S).
\]
Enumerating subsets in descending order of contents and skipping $c-1$ whenever $c\in Z$ was skipped visits precisely the legal subsets.
Multiplying by $y_S$, summing over $S$, and applying \eqref{rank:filter} yields \eqref{rank:test}.\leanfn[48]{LiebAll/Rank/TwelveFast.lean}{LiebAll.Rank.Twelve.verify}\textnormal{\textsuperscript{,}}\leanfn[40]{LiebAll/Rank/TwelveProof.lean}{LiebAll.Rank.twelve_sector_bound}

\begin{proof}[Proof of Theorem~\ref{rank:eleven}]
The calculations above establish the first-row comparison \eqref{rank:drop} for all $1\le r\le10$, that is, through height eleven.\leanfn[25]{LiebAll/Rank/Eleven.lean}{LiebAll.Rank.height_drop_eleven}
We now induct on the Durfee rank $d$ for $1\le d\le11$.
Given a partition $\lambda$ of Durfee rank $d$, apply Theorem~\ref{thm:peeling} repeatedly from the bottom up to peel away every row below row $d$.
Because each removed row has length at most $d$, all added boxes land in the first $d$ rows, producing a partition with row lengths $\lambda_i+\lambda'_i-d$ for $1\le i\le d$ (where $\lambda'_i$ is column length).
Every row of this new partition has length at least $d$, and the normalized immanant has not decreased.\leanfn[6807]{Lieb/Durfee/PurePeeling.lean}{Lieb.Durfee.exists_durfee_core_ge}
When $d=1$, the resulting shape is $(n)$, whose normalized immanant is $\per(A)$.
When $d\ge2$, we apply \eqref{rank:drop} with $r=d-1$.
Every partition on the right side of \eqref{rank:drop} has height at most $d-1$, hence Durfee rank at most $d-1$, so by the induction hypothesis their average is bounded above by $\per(A)$.
(For $d\le7$, only Lemma~\ref{lem:binomial} and the four exceptional shapes are needed in the first-row comparison.\leanfn[126]{Lieb/Durfee/BoundedDurfee.lean}{Lieb.Durfee.normImmanant_le_permanent_of_durfeeRank_le_seven})
Finally, every partition of order $n\le143$ has Durfee rank $d\le\sqrt n<12$, so $d\le11$ and the second claim follows.
\end{proof}

\subsection{Using each Newton coefficient at several removal sizes}

For $r\ge11$, we return to the maximizing partition $\mu$ of minimal height.
Because negative terms $L(S)<0$ can now occur at several different even removal sizes $i$ on the same diagram $\gamma$, the allocation inequality \eqref{rank:allocated} must distribute each Newton expectation $\langle A_k\rangle$ across multiple sizes $i>k$.
For $1\le k<i\le b$, define
\begin{equation}\label{rank:gain}
 G_{ik}(S;r)=
 \frac{i!\binom ik^2}{r^{\overline k}R_k(S;q)\binom{q-k}t}
 \frac{2q-1}{2q-1-i}
 \frac{\binom{2q+t-1}i}{\binom{2q-1}i},
 \qquad |S|=i,\quad t=q-i .
\end{equation}
We claim that
\begin{equation}\label{rank:payment}
 \sum_{|S|=i}y_S N(S) G_{ik}(S;r)
 \le \frac{\langle A_k\rangle}{r^{\overline k}} .
\end{equation}
Indeed, \eqref{rank:marked} gives $M_S\ge y_S\prod_{c\in S}(q+t+c)$.
Because $(q+t+c)/(q-1+c)$ decreases with $c$, taking the $i$ largest possible contents $q-1,\ldots,q-i$ yields
\[
 \prod_{c\in S}\frac{q+t+c}{q-1+c}
 \ge\frac{\fall{2q+t-1}i}{\fall{2q-2}i}
 =\frac{2q-1}{2q-1-i}
   \frac{\binom{2q+t-1}i}{\binom{2q-1}i}.
\]
Summing \eqref{rank:allocated} over all legal $S$ of size $i$ bounds its right side by $\binom{q-k}t\langle A_k\rangle$.
Converting the content product into $N(S)$ introduces $\fall qi$, which cancels $\binom qi$ up to $i!$ and yields \eqref{rank:payment}.\leanfn[20]{LiebAll/Rank/JointWidth.lean}{LiebAll.Rank.width_payment}

A \emph{width certificate} consists of a reserved fraction $a\in[0,1]$ and nonnegative prices $p_{ik}$ ($1\le k<i\le q$) satisfying
\begin{align}
 a+\sum_{i=k+1}^q p_{ik}&\le1 &&(1\le k<q),\label{rank:budget}\\
 a\frac{\Lambda_S(r)}{N(S)}+\sum_{k=1}^{i-1}p_{ik}G_{ik}(S;r)&\ge1
 &&(i=|S|>0\text{ even}).\label{rank:price}
\end{align}
Here \eqref{rank:price} runs over all legal removals $S$ of positive even size.\leanfn[31]{LiebAll/Rank/WidthCertificate.lean}{LiebAll.Rank.WidthCertificate}
To see that a width certificate implies \eqref{rank:test}, multiply \eqref{rank:price} by $y_SN(S)$ and sum over all nonempty even legal sets $S$.
By \eqref{rank:payment} and \eqref{rank:budget}, the price terms sum to at most
\[
 (1-a)\sum_{k=1}^{q-1}\frac{\langle A_k\rangle}{r^{\overline k}}
 \le(1-a)\sum_{S\ne\varnothing}y_S\Lambda_S(r),
\]
using \eqref{rank:expansion} and the nonnegativity of $A_k$.
The reserved term contributes at most $a\sum_{S\ne\varnothing}y_S\Lambda_S(r)$.
Together they show $\sum_{i>0\text{ even}} y_S N(S)\le\sum_{S\ne\varnothing}y_S\Lambda_S(r)$.
Since $L(\varnothing)=0$ and odd-sized sets $S$ contribute $\Lambda_S(r)+N(S)\ge\Lambda_S(r)$, this proves \eqref{rank:test}.\leanfn[61]{LiebAll/Rank/WidthMass.lean}{LiebAll.Rank.mass_of_widthCertificate}

\subsection{Controlling all removals with the area and the square}

We now give a finite test for \eqref{rank:price} that depends only on two area bounds for $\beta$.
A \emph{region} $(q,R,A,E)$ applies to a partition $\mu$ whenever
\begin{equation}\label{rank:region}
 w=q,\qquad 1\le r=h-1\le R<q,\qquad
 n-q\le A,\qquad n-q-r(r+1)\le E.
\end{equation}
Because $\mu_h\ge h=r+1$ by \eqref{eq:peel}, the first $r+1$ columns of $\beta$ form a full $r\times(r+1)$ rectangle.
The conditions \eqref{rank:region} therefore say that $\beta$ has at most $A$ cells in total, and at most $E$ cells beyond its first $r+1$ columns.
Put $P=R+1$.
List the contents of $S$ in increasing order $c_1<\cdots<c_i$ and set
\[
 d_j=t+j-c_j .
\]
If $c_j$ comes from column $l_j$ of $\gamma$, then $d_j=\gamma'_{l_j}+(t+j-l_j)$.
Here $t+j-l_j$ is the number of omitted columns to the right of column $l_j$, counting all columns through $q$.
Hence $0\le t+j-l_j\le t$.
Because successive contents differ by at least one, the vector $d=(d_1,\dots,d_i)$ is nonincreasing.
Since $\gamma\subseteq\beta$, we obtain
\begin{align}
 1\le d_j&\le t+R,\qquad i\le P+E,\nonumber\\
 \sum_{j=1}^i d_j&\le it+\min(iR,A,PR+E)=:H_i,\label{rank:area}\\
 \sum_{j>P}d_j&\le(i-P)t+E\qquad(i>P).\nonumber
\end{align}
Indeed, $j>P$ forces $l_j>P$, and the columns of $\beta$ beyond column $P$ contain at most $E$ cells in total.

For any real mean $m$ with $1\le m\le H_i/i$, define a smoothed profile $D(m)$ of length $i$ as follows.
If $i\le P$, set all entries $D_j(m)=m$.
Otherwise put
\[
 z=\min\{m,t+E/(i-P)\},\qquad
 D_j(m)=
 \begin{cases}
   (im-(i-P)z)/P & j\le P,\\
   z & j>P.
 \end{cases}
\]
Each coordinate $D_j(m)$ increases weakly with $m$ and lies in $[1,t+R]$ by the definition of $H_i$.
When $m=\sum_{j=1}^i d_j/i$, the vector $d$ majorizes $D(m)$.
Indeed, the prefix sums of $d$ form a concave sequence with the same endpoints as those of $D(m)$, and when $P<i$ the prefix sum up to $P$ is at least $Pm$ (by concavity) and at least $im-(i-P)t-E$ (by \eqref{rank:area}).
These are precisely the two lower bounds needed at the only possible bend of the prefix sums of $D(m)$.\leanfn[53]{LiebAll/Cycles/PriceData.lean}{LiebAll.Cycles.Width.Levels.smooth}

Suppose now that $u\le m\le v$.
We claim the following two bounds, which use opposite endpoints of $[u,v]$.
\begin{align}
 \frac{\Lambda_S(r)}{N(S)}
 &\ge\frac{\fall qi}{R^{\overline i}}
 \prod_{j=1}^i\frac{R+2q-1+t+j-D_j(u)}{q-1+t+j-D_j(u)},\label{rank:raw}\\
 R_k(S;q)&\le [X^{\underline k}]
       \prod_{j=1}^i (X+i-j+D_j(v)).\label{rank:reflected}
\end{align}
To prove \eqref{rank:raw}, first observe that replacing $r$ by $R$ decreases $\Lambda_S(r)$, since $2q-1+c_j>j-1$.
For the remaining product, the logarithm of the $j$th factor as a function of $d_j$ has derivative
\[
 \frac{1}{q-1+t+j-d_j}-\frac{1}{R+2q-1+t+j-d_j}.
\]
Along the line segment joining $D(m)$ to $d$, every intermediate vector is nonincreasing, so these derivatives are positive and nonincreasing in $j$.
Summation by parts together with the prefix-sum inequalities shows that their inner product with $d-D(m)$ is nonnegative.
Integrating along the segment and then using $D(u)\le D(m)$ coordinatewise proves \eqref{rank:raw}.\leanfn[83]{LiebAll/Cycles/RawCost.lean}{LiebAll.Cycles.Width.Heights.ratio_le}

To prove \eqref{rank:reflected}, consider the symmetric polynomial $[X^{\underline k}]\prod_j(X+x_j)$ at $x_j=i-j+d_j$.
Its coefficients as a polynomial in the variables $x_j$ are nonnegative, because expanding every power of $X$ in falling factorials produces nonnegative coefficients.
The difference between its partial derivatives in positions $j<l$ equals $x_l-x_j$ times the corresponding coefficient with factors $j$ and $l$ omitted, which is nonpositive since $x_j$ is decreasing in $j$.
Thus the gradient is nondecreasing in the coordinate index, and the same summation by parts along the segment from $D(m)$ to $d$ shows that replacing $d$ by $D(m)$ increases the polynomial.
Using $D(m)\le D(v)$ and noting that $x_j=q-c_j$ yields \eqref{rank:reflected}.\leanfn[53]{LiebAll/Cycles/NewtonGain.lean}{LiebAll.Cycles.Width.Removal.refl_le}
Consequently, replacing $r$ by $R$ and $R_k(S;q)$ by the right side of \eqref{rank:reflected} in \eqref{rank:gain} gives a lower bound on $G_{ik}(S;r)$ valid throughout $u\le m\le v$.

\subsection{Verification and coverage of the width certificates}

For each region $(q,R,A,E)$, the certificate data specify a mesh denominator $D\ge1$, a common denominator for the certificate weights, a numerator for $a$, and a list of triples $(i,k,p)$ contributing $p$ to the numerator of $p_{ik}$.
We first verify the parameter ranges and the budget condition \eqref{rank:budget}.
Then, for each positive even $i\le\min(q,P+E)$, we verify \eqref{rank:price} using the bounds \eqref{rank:raw} and \eqref{rank:reflected} on the subintervals
\[
 u=j/D,\qquad v=\min\{(j+1)/D,H_i/i\},
 \qquad D\le j\le\lfloor DH_i/i\rfloor.
\]
Once the reserved term $a\Lambda_S(r)/N(S)$ alone reaches $1$, all larger values of $m$ pass automatically by monotonicity of \eqref{rank:raw} in $u$.
For example, the region $(18,11,141,9)$ uses $D=3$, $a=\num{0.501504654030}$, and $p_{18,k}=\num{0.498494345969}$ for $1\le k\le16$, with all other prices zero.\leanfn[77]{LiebAll/Prices/Band27.lean}{LiebAll.PricesData.p18_2}
Here only removals of size $18$ need a contribution from the Newton coefficients.

All of these checks run in exact integer arithmetic.
To evaluate \eqref{rank:reflected}, we clear the common denominator of the entries beforehand, then compute the $k$th forward difference at zero and divide by $k!$.
When all entries equal the same integer $d$, the binomial identity for falling factorials simplifies the result to $i!\binom{i-1+d}{i-k}/k!$.
We round each contribution on the left side of \eqref{rank:price} down to a multiple of $10^{-40}$ and check that the sum is at least $1$.\leanfn[92]{LiebAll/Cycles/PriceCheck.lean}{LiebAll.Cycles.Width.priceCheck}\textnormal{\textsuperscript{,}}\leanfn[66]{LiebAll/Cycles/PricesSound.lean}{LiebAll.Cycles.Width.prices_sound}
The schedule contains $594$ regions, each paired with verified certificate data.\leanfn[15]{LiebAll/Prices/Schedule.lean}{LiebAll.PricesData.regions}\textnormal{\textsuperscript{,}}\leanfn[61]{LiebAll/Assembly/Payments.lean}{Lieb.AllOrders.payments_realized}

\begin{proof}[Proof of Theorem~\ref{rank:width}]
Theorem~\ref{rank:eleven} and \eqref{eq:area} force $h\ge12$ and $n\ge144$.
If any verified region satisfies \eqref{rank:region} for $\mu$, then its width certificate establishes \eqref{rank:test} on every restricted summand $\gamma\subseteq\beta$, hence \eqref{rank:drop}, contradicting the minimality of $h$.\leanfn[19]{LiebAll/Rank/WidthResult.lean}{Lieb.AllOrders.width_of_cover}
It therefore remains to check that the $594$ regions cover every admissible triple $(n,r,q)$ violating the stated width bounds.

For $11\le r\le29$ and $(r+1)^2\le n\le960$, we enumerate all integers $q>W(n,r+1)$ satisfying \eqref{eq:area} and $250q<1019r$, and verify that each triple satisfies \eqref{rank:region} for some region in the list for $q$.\leanfn[37]{LiebAll/Prices/Verify.lean}{LiebAll.PricesData.early_all}
For $11\le r\le78$ and $250q<1019r$, we test in turn the three pairs
\[
 (m,c)=(1295,\num{2.50}),\ (2400,\num{2.68}),\ (6399,\num{3.08}).
\]
Whenever $q>c(r+1)$, we set $n_*=\min\{m,(r+1)q\}$ and, provided $n_*\ge q+r(r+1)$, verify \eqref{rank:region} at order $n_*$.
Because the two conditions on $n$ in \eqref{rank:region} are upper bounds, covering $n_*$ automatically covers every admissible smaller order with the same $(r,q)$.\leanfn[128]{LiebAll/Prices/Verify.lean}{LiebAll.PricesData.late_all}
The stated ranges of $r$ suffice because $(r+1)^2\le n$.
For $n\ge6400$, the bound $w/h\le\num{4.076}$ follows directly from \eqref{eq:peel}.\leanfn[17]{LiebAll/Assembly/Certificates.lean}{Lieb.AllOrders.validSchedule}
\end{proof}

\section{Common set of weights}\label{sec:frame}
A useful comparison between $I_\mu(B)$ and $\per(B)$ must balance two competing effects.
A correlation matrix $B$ can have large operator norm, which makes long cycles costly to bound in the cycle expansion.
Damping some of its rows and columns with diagonal weights lowers that norm, but undoing the damping in the immanant estimate costs a factor that depends on the matrix.
Our lower bound on the permanent must recover that same factor.

Write $B=VV^*$ and fix the constants $M=15/4$, $a=\num{0.14}$, and $s=\num{0.59}$.
Define
\[
 g(u)=\frac{s}{s+\max\{u-a,0\}},
 \qquad G(u)=\int_0^u g(v)\,dv .
\]
For a positive semidefinite matrix $X$, write $u_i(X)=(VXV^*)_{ii}$.
Consider the concave maximization problem
\[
 \max_{X\succeq0}\left\{\sum_i G(u_i(X))-M\tr X\right\}.
\]

\begin{lemma}\label{lem:frame}\thmleanfn{\leanfn[96]{LiebAll/Frame/Optimize.lean}{Lieb.Frame.exists_multiplier}}
There is an $X\succeq0$ such that, for $y_i=g(u_i(X))$ and $Q=\operatorname{diag}(y_i)$,
\[
 V^*QV\preceq MI,\qquad \sum_i y_i u_i(X)=M\tr X.
\]
\end{lemma}
\begin{proof}
First restrict the maximization to the compact set where $\tr X\le(ns+1)/M$.
Because $a\le s$, we have $ug(u)\le s$ for every $u\ge0$.
On the upper face $\tr X=(ns+1)/M$, the directional derivative of the objective in direction $-X$ is $M\tr X-\sum_i u_i(X)g(u_i(X))\ge ns+1-ns=1$.
A maximizer therefore lies strictly below that face.
For every $Y\succeq0$, its directional derivative along $Y$ is nonpositive, which gives
\[
 \tr\big((V^*QV-MI)Y\big)\le0.
\]
Taking $Y$ of rank one yields the first conclusion $V^*QV\preceq MI$.
Taking both $X$ and $-X$ as directions (each feasible for a sufficiently short step) gives the second conclusion.
\end{proof}

Because $Q^{1/2}BQ^{1/2}=Q^{1/2}VV^*Q^{1/2}$ shares the nonzero eigenvalues of $V^*QV$, its spectrum lies in $[0,M]$.
Subtracting $(M/2)I$ therefore gives a Hermitian matrix of operator norm at most $M/2$.
This diagonal shift leaves every off-diagonal entry unchanged, which is just what we need when evaluating permutations without fixed points.\leanfn[64]{LiebAll/Frame/Center.lean}{Lieb.Frame.centered_bound}

Both the immanant upper bound and the permanent lower bound depend on the matrix $B$ only through two nonnegative quantities,
\begin{equation}\label{eq:hx}
 t_i=\frac{2y_i}{1+y_i^2},\qquad
 H=-\sum_i\log t_i,\qquad
 x=\sum_{i\ne j}t_i t_j |B_{ij}|^2 .
\end{equation}
Here the sum defining $x$ runs over ordered pairs $i\ne j$.
Since $0<y_i\le1$, we have $0<t_i\le1$, so both $H$ and $x$ are nonnegative.
For any integer $m\ge n$, define the piecewise linear envelope
\begin{equation}\label{eq:envelope}
 E_m(x)=\max\left\{
 \begin{array}{ll}
 \num{0.0559698}x,&\num{0.10}x-\num{0.017}m,\\
 \num{0.12}x-\num{0.025}m,&\num{0.14}x-\num{0.052}m
 \end{array}\right\}.
\end{equation}
All terminating decimals here denote exact rationals.

In Sections~\ref{sec:permanent}--\ref{sec:shift}, we prove the lower bound
\begin{equation}\label{eq:lower}
 \exp(H+E_m(x))\le\per(B).
\end{equation}
At $m=n$, \eqref{eq:envelope} combines four separate estimates.
The first line keeps a positive slope with no additive loss proportional to $n$, which is essential near $x=0$ where the other three lines are negative.
The remaining three lines allow larger slopes in exchange for an additive loss proportional to $n$ (for example, the first two lines cross at $x=\num{0.017}m/(\num{0.10}-\num{0.0559698})$).
Because $E_m(x)$ decreases weakly as $m$ increases, a single upper endpoint $m$ can serve for an entire interval of orders.

\section{Lower bounds for the permanent}\label{sec:permanent}

Write $v_i^*$ for row $i$ of $V$, so that $\|v_i\|=1$ and $B_{ij}=v_i^*v_j$.
Let $z\in\C^n$ be a standard complex Gaussian vector with density $\pi^{-n}\exp(-\|z\|^2)$, and set $L_i(z)=v_i^*z$.
Each squared modulus $|L_i(z)|^2$ is exponentially distributed with mean one.
Write $Z$ for a random variable with this law.
We use two elementary properties of this Gaussian measure repeatedly.

\paragraph{Thinning.}
For weights $0\le p_i\le1$, define the thinned matrix and its off-diagonal Frobenius norm squared by
\[
 B[p]=I+\operatorname{diag}(\sqrt p)(B-I)\operatorname{diag}(\sqrt p),\qquad
 F_p^2=\|B[p]-I\|_F^2.
\]
This is again a correlation matrix.
For a random subset $S\subseteq\{1,\dots,n\}$ including each index $i$ independently with probability $p_i$, we have
\begin{equation}\label{eq:thin}
 \per(B[p])=\mathbb E[\per(B[S,S])]
 =\mathbb E\left[\prod_i(1-p_i+p_i|L_i(z)|^2)\right].
\end{equation}
For the first equality, each permutation contributes on the left with the probability that $S$ contains its support.
The second equality follows by expanding the product and applying the complex Gaussian moment formula.
To verify that moment formula, observe that on holomorphic polynomials the adjoint of multiplication by a coordinate is differentiation in that coordinate, because monomials are orthogonal with squared norms given by multi-index factorials.
Moving the adjoint of one linear factor $L_i$ past the remaining product pairs it with each conjugate factor in turn, weighted by the covariance $B_{ij}$, and iterating produces the permanent.
By Lieb's block inequality~\cite{Lieb-1966-ProofsConjecturesPermanents}, a principal permanent cannot decrease when a row and column with unit diagonal entry are adjoined.\leanfn[869]{Lieb/Permanent/BlockPermanent.lean}{Lieb.permanent_block_le}
Coupling the random subsets $S$ with independent uniform random variables shows that $\per(B[p])$ is nondecreasing in every $p_i$ and lies between $1$ and $\per(B)$.\leanfn[95]{LiebAll/Permanent/Principal.lean}{Lieb.Frame.thin_mono}

\paragraph{Radial integrals.}
Suppose $d$ is integrable against the gamma densities $r^k\exp(-r)/k!$ on $[0,\infty)$ for every integer $k\ge0$, and all of these integrals are nonnegative.
Then
\begin{equation}\label{eq:radial}
 \mathbb E\left[d(|L_i(z)|^2)\prod_{j\ne i}(a_j+b_j|L_j(z)|^2)\right]\ge0
 \qquad (a_j,b_j\ge0).
\end{equation}
Indeed, condition on the component of $z$ orthogonal to $v_i$.
Expanding the product yields a nonnegative linear combination of squared moduli of polynomials in $L_i(z)$.
Averaging over the phase of $L_i(z)$ leaves a polynomial in $r=|L_i(z)|^2$ with nonnegative coefficients.
Integrating in $r$ against $d(r)\exp(-r)$ proves \eqref{eq:radial}.\leanfn[48]{LiebAll/Gaussian/Mixture.lean}{Lieb.Gaussian.Radial.tilt}

\paragraph{Row sums.}
Write $T=V^*QV$, $\xi_i=v_i^*Xv_i=u_i(X)$, $m_i=v_i^*Tv_i$, and $R(q)=2/(1+q^2)$.
Because $y_i\le1$, $B_{ii}=1$, and $T\preceq MI$, we have $y_i\le m_i\le M$ and
\[
 \sum_{j\ne i}y_i y_j |B_{ij}|^2=y_i(m_i-y_i)\le y_i(M-y_i)\le 11/4.
\]
Since $t_i=y_iR(y_i)$, applying $2R(y_i)R(y_j)\le R(y_i)^2+R(y_j)^2$ gives
\begin{align}
 x &\le \sum_i R(y_i)^2 y_i(m_i-y_i),\label{eq:rowcost}\\
 x-F_y^2 &\le\sum_i (R(y_i)^2-1)y_i(M-y_i).\label{eq:rowdiff}
\end{align}
We use \eqref{eq:rowcost} for the three lines of \eqref{eq:envelope} that allow an additive loss per row.
For the line through the origin, we first bound $\log\per(B)$ in terms of $F_y^2$ and then pay for the difference $x-F_y^2$ using \eqref{eq:rowdiff}.

\subsection{Continued fraction for the scalar integrals}\label{sec:frac}
Let $Z_k$ have density $r^k\exp(-r)/k!$ on $[0,\infty)$, so that $Z_0$ has the law of $Z$.
Several of our verifications need certified lower bounds on $\mathbb E[1/(u+Z_k)]$ at positive rational $u$.
For integers $j\ge0$, put
\[
 A_j=\int_0^\infty \frac{r^{k+j}\exp(-r)}{(u+r)^{j+1}}\,dr,\qquad
 B_0=k!,\qquad B_{j+1}=(k+j+1)A_j.
\]
Integrate the derivative of $r^{k+j+1}\exp(-r)/(u+r)^{j+1}$ over $[0,\infty)$, and write $r=(u+r)-u$ in the term arising from differentiating the exponential.
This gives
\[
 (u+k+2j+1)A_j=B_j+(j+1)A_{j+1},
\]
where we used the auxiliary identity $\int_0^\infty r^{k+j}\exp(-r)/(u+r)^j\,dr=B_j-jA_j$ (obtained by integrating the derivative of $r^{k+j}\exp(-r)/(u+r)^j$ for $j\ge1$, and directly from the gamma integral for $j=0$).
Thus $A_0/B_0$ equals $\mathbb E[1/(u+Z_k)]$, and we obtain a lower bound by initializing with zero at any chosen depth and iterating backwards via
\[
 \frac{A_j}{B_j}=
 \left(u+k+2j+1-(j+1)(k+j+1)\frac{A_{j+1}}{B_{j+1}}\right)^{-1}.
\]
Because the true denominators are positive, rounding down after each inversion preserves the lower bound.\leanfn[88]{LiebAll/Scalar/Pivot.lean}{Lieb.Scalar.reciprocal_bound}

\subsection{Three estimates by changing the covariance}
For any $Y\succ0$, change the covariance of $z$ in \eqref{eq:thin} from $I$ to $Y$ by inserting the ratio of the two Gaussian densities.
Under the new law, the expectation of the logarithm of this density ratio is $\log\det Y-\tr(Y-I)$, and $|L_i(z)|^2$ has the law of $(v_i^*Yv_i)Z$.
Applying Jensen's inequality and optimizing each $p_i\in[0,1]$ separately gives
\[
 \log\per(B)\ge\sum_i J(v_i^*Yv_i)-\tr(Y-I)+\log\det Y,\qquad
 J(d)=\sup_{0\le p\le1}\mathbb E[\log(1-p+pdZ)].
\]
Choose $Y=I+4X+\tau T$.
The function $\phi_\tau(m)=\log(1+\tau m)/m$, extended continuously at zero, equals $\int_0^\tau (1+rm)^{-1}\,dr$ and is therefore convex and decreasing.
Since $Y\succeq I+\tau T$ and $T=\sum_i y_i v_i v_i^*$, spectral decomposition and Jensen's inequality on each unit vector $v_i$ give
\[
 \log\det Y\ge \tr(T\phi_\tau(T))=\sum_i y_i v_i^*\phi_\tau(T)v_i
 \ge\sum_i y_i\phi_\tau(m_i).
\]
Meanwhile, Lemma~\ref{lem:frame} gives $\tr(Y-I)=\sum_i(4\xi_i y_i/M+\tau y_i)$.
Combining these bounds with $H=-\sum_i\log(y_i R(y_i))$ and \eqref{eq:rowcost} proves $\log\per(B)\ge H+\beta x-\delta n$ whenever the following scalar inequality holds.\leanfn[49]{LiebAll/Permanent/RowTest.lean}{Lieb.Frame.RowTest.lower}
For every $\xi\ge0$, $q=g(\xi)$, $q\le m\le M$, and $d=1+4\xi+\tau m$, we need
\begin{equation}\label{eq:covtest}
 \log(qR(q))+J(d)+\delta
 \ge \frac{4\xi q}{M}+q(\tau-\phi_\tau(m))+\beta R(q)^2 q(m-q).
\end{equation}
The three parameter triples $(\beta,\delta,\tau)$ are
\[
 (\num{0.10},\num{0.017},\num{0.55}),\qquad (\num{0.12},\num{0.025},\num{0.60}),\qquad (\num{0.14},\num{0.052},\num{0.90}).
\]

We verify \eqref{eq:covtest} by reducing it to finite rational checks.
First, taking $p=1$ in the definition of $J(d)$ gives $J(d)\ge\log d-\num{0.578}$.
Indeed, integration by parts gives $\mathbb E[\log Z_k]=\mathbb E[\log Z]+\sum_{j=1}^k 1/j$, while Jensen's inequality gives $\mathbb E[\log Z_k]\ge-\log\mathbb E[1/Z_k]=\log k$ for $k\ge1$, and setting $k=1024$ yields the bound on $\mathbb E[\log Z]$.\leanfn[44]{LiebAll/Scalar/Euler.lean}{Lieb.Scalar.euler_bound}
Second, for any $u>0$, choosing $p=1/(1+ud)$ and integrating by parts once gives
\[
 J(d)\ge\log\frac{ud}{1+ud}+\mathbb E[1/(u+Z)].
\]
In the verification, we choose $u$ to be a positive multiple of $1/256$ and evaluate the expectation using the continued fraction of Section~\ref{sec:frac} to depth $350$.

We subdivide the parameter domain into rectangles in $m$ and one further coordinate, taking $\xi\in[0,\num{0.14}]$ when $q=1$ and $q\in(0,1]$ when $\xi q=\num{0.59}-\num{0.45}q$.
At the lower endpoint of $m$, the product $D=qd=q(1+\tau m)+4\xi q$ is affine in that second coordinate, so its smaller endpoint value is a lower bound throughout the rectangle.
For the second choice of $p$, combining $\log(qR(q))$ with $\log(ud/(1+ud))$ gives logarithm argument $R(q)uDq/(q+uD)$.
Because $uDq/(q+uD)$ increases in both $q$ and $D$ while $R(q)$ decreases in $q$, we can bound this logarithm from below by evaluating each factor at its adverse endpoint.
On any rectangle meeting $q=0$, we use the first choice $p=1$, whose combined logarithm is $\log(R(q)D)$.
Bounding each nonnegative term on the right side of \eqref{eq:covtest} separately from above reduces each of the three tests to a finite subdivision and rational bounds on elementary functions.\leanfn[33]{LiebAll/Scalar/Parameters.lean}{Lieb.Scalar.Data.low375_row}\textnormal{\textsuperscript{,}}\leanfn[51]{LiebAll/Scalar/Parameters.lean}{Lieb.Scalar.Data.mid375_row}\textnormal{\textsuperscript{,}}\leanfn[69]{LiebAll/Scalar/Parameters.lean}{Lieb.Scalar.Data.high375_row}

\section{A quadratic estimate with no loss per row}\label{sec:information}
The argument for the first line of \eqref{eq:envelope} requires a lower bound on $\log\per(\cdot)$ that is sharp at the identity matrix.
We begin with an arbitrary correlation matrix $C$ whose off-diagonal squared row norms are bounded.

\begin{proposition}\label{prop:quad}\thmleanfn{\leanfn[21]{LiebAll/Permanent/Quadratic.lean}{Lieb.Frame.quadratic}}
If $\sum_{j\ne i}|C_{ij}|^2\le R_0=11/4$ for every $i$, then
\[
 \log\per(C)\ge\kappa\|C-I\|_F^2,\qquad \kappa=\num{0.1221}.
\]
\end{proposition}
We prove Proposition~\ref{prop:quad} by interpolating $C_t=(1-t)I+tC$ from $t=0$ to $t=1$ and integrating a lower bound on its logarithmic derivative.
This requires two ingredients, namely a comparison after deleting two indices and a score-function bound obtained by differentiating a tilted Gaussian density.

\subsection{Deleting two indices}
Throughout this section, $L_i$ denote the linear forms of a Gram representation of $C$.
For $0<t<1$, set $c=1-t$, $C_t=cI+tC$, and $f_i=c+t|L_i|^2$.
Let $p_i$ and $p_{ij}$ be the ratios to $\per(C_t)$ of the principal permanents obtained by deleting index $i$ or deleting both $i$ and $j$, respectively.
Both ratios lie in $(0,1]$, and by \eqref{eq:thin} the numerator of each ratio is the expectation of the product of the remaining factors $f_s$.
We claim that for any distinct indices $i$ and $j$,
\begin{equation}\label{eq:two}
 p_{ij}\ge 1-\left(1+\frac1{1-2t/5}\right)\left(1-\frac{p_i+p_j}2\right).
\end{equation}

Let $D_i$ be the adjoint of multiplication by $L_i$ in Gaussian $L^2$-norm, and adjust the phase of $L_j$ so that $[D_i,L_j]=[D_j,L_i]=z\in[0,1]$.
We claim that for every holomorphic polynomial $P$ and $\epsilon=1/5$,
\begin{align}
 &\|L_iL_jP\|^2-\|L_iP\|^2-\|L_jP\|^2+\|P\|^2 \notag\\
 &\quad=\|D_iD_jP\|^2+2z\operatorname{Re}\langle D_iP,D_jP\rangle+z^2\|P\|^2\notag\\
 &\quad\ge-\epsilon(\|D_iP\|^2+\|D_jP\|^2).\label{eq:twoform}
\end{align}
The identity follows directly by commuting the adjoints $D_i$ and $D_j$ past the multiplications $L_i$ and $L_j$.
Once the inequality in \eqref{eq:twoform} is established, we expand $\prod_{s\ne i,j}f_s$ as a nonnegative linear combination of squared moduli $|P|^2$ of holomorphic polynomials, apply \eqref{eq:twoform} to each term, and multiply by $t^2$.
Using $\|D_iP\|^2=\|L_iP\|^2-\|P\|^2$ and dividing by $\per(C_t)$ gives
\[
 1-p_i-p_j+p_{ij}\ge-\epsilon t(p_i+p_j-2p_{ij}),
\]
which rearranges to \eqref{eq:two}.\leanfn[52]{LiebAll/Deletion/Two.lean}{Lieb.Deletion.two_deletion}

To prove the inequality in \eqref{eq:twoform}, note that Cauchy--Schwarz gives it immediately when $z\le\epsilon$, while for $z=1$ we have $L_i=L_j$ and the cross term is $2\|D_iP\|^2\ge0$.
For $\epsilon<z<1$, choose orthonormal coordinates $X,Y$ such that
\[
 L_i=\sqrt{(1+z)/2}\,X+\sqrt{(1-z)/2}\,Y,\qquad
 L_j=\sqrt{(1+z)/2}\,X-\sqrt{(1-z)/2}\,Y .
\]
By orthogonality, it suffices to fix one monomial in the remaining coordinates and one total degree $d$ in $X$ and $Y$.
For the normalized monomial of degree $l$ in $X$ and $k=d-l$ in $Y$, put
\[
 a_l=(1-z)^2 k(k-1)/4,\qquad b_l=(1+z)^2 l(l-1)/4.
\]
Move the right side of \eqref{eq:twoform} to the left.
Because $2D_iD_j=(1+z)\partial_X^2-(1-z)\partial_Y^2$, the matrix of the resulting quadratic form in this basis has diagonal entries
\[
 a_l+b_l+z^2+(\epsilon-z)(1-z)k+(\epsilon+z)(1+z)l,
\]
off-diagonal entries $-\sqrt{a_lb_{l+2}}$ between indices $l$ and $l+2$, and zeros everywhere else.

Put $p=4z/(1+z)$ and define a positive vector $u$ by the recurrence
\[
 \frac{u_{l+2}}{u_l}=\sqrt{\frac{a_l}{b_{l+2}}}\frac{l+1}{l+1+p}
 \qquad(0\le l\le d-2).
\]
To prove positive semidefiniteness, it suffices to verify that this matrix maps $u$ to a nonnegative vector, since conjugating by $\operatorname{diag}(u)$ then yields a symmetric matrix with nonpositive off-diagonal entries and nonnegative row sums, hence diagonally dominant.
In row $l$, after dividing by $u_l$, the forward off-diagonal term absorbs $a_l(l+1)/(l+1+p)$, leaving $a_lp/(l+1+p)$ of $a_l$.
The backward off-diagonal term costs at most $(1+z)^2lp/4$ beyond $b_l$, with equality for $l\ge2$.
Writing $v=(1-z)k$ therefore gives the lower bound
\[
 z^2-(z-\epsilon)v+(1+z)(\epsilon+z)l+
 \frac{p(v^2-(1-z)v)}{4(l+1+p)}-\frac{(1+z)^2lp}{4}.
\]
Minimizing over real $v$ by completing the square and replacing the resulting negative term $-p(1-z)^2/(16(l+1+p))$ by its value at $l=0$ yields the lower bound
\[
 \frac{100z^2(z-1/2)^2+10z(1-z)-1}{100z(1+5z)}
 +l\frac{(1+z)(30z-25z^2-1)}{100z}.
\]
The coefficient of $l$ is positive on $[1/5,1]$ by concavity of $30z-25z^2-1$ and its values at the endpoints.
In the first numerator, $10z(1-z)>1$ on $[1/5,4/5]$ and $100z^2(z-1/2)^2>1$ for $z>4/5$.
This proves \eqref{eq:twoform}.\leanfn[88]{LiebAll/Deletion/Pair.lean}{Lieb.Deletion.pair_nonneg}

\subsection{Bound on the logarithmic derivative}
Set $J(t)=\log\per(C_t)$ and $\delta_i=1-p_i$.
Differentiating the product in \eqref{eq:thin} gives
\[
 tJ'(t)=\sum_i\delta_i,
\]
because $t f_i'=t(|L_i|^2-1)=f_i-1$.
Write $\mathbb E_{-i}$ for expectation under the Gaussian measure tilted by $\prod_{s\ne i} f_s$ and normalized, and similarly write $\mathbb E_{-ij}$ when both $f_i$ and $f_j$ are omitted.
In the coordinate $z=L_i$, let $\rho$ be the Lebesgue density for $\mathbb E_{-i}$ and set $U=\partial_{\bar z}\log\rho$.
We then have
\begin{align*}
 \mathbb E_{-i}[|z|^2]&=(1/p_i-c)/t, &
 \mathbb E_{-i}[\bar z U]&=-1,\\
 \mathbb E_{-i}[|U|^2]&=-\mathbb E_{-i}[\partial_z U]
 =1-tc\sum_{j\ne i}|C_{ij}|^2\mathbb E_{-i}[1/f_j^2].
\end{align*}
The first identity follows from $\mathbb E_{-i}[f_i]=1/p_i$.
The second and third follow by integration by parts, using $\partial_z\partial_{\bar z}\log f_j=tc|C_{ij}|^2/f_j^2$, since every factor $f_j$ is bounded below by $c>0$ and Gaussian decay kills the boundary terms.
Applying Cauchy--Schwarz $|\mathbb E_{-i}[\bar z U]|^2\le\mathbb E_{-i}[|z|^2]\mathbb E_{-i}[|U|^2]$ and multiplying through by $p_i$ yields
\begin{equation}\label{eq:score}
 \frac{p_i\delta_i}{t+c\delta_i}\ge
 tc\sum_{j\ne i}|C_{ij}|^2 p_{ij}\mathbb E_{-ij}[1/f_j],
\end{equation}
where canceling one factor $f_j$ in the tilted measure converts $\mathbb E_{-i}[1/f_j^2]$ into $(p_{ij}/p_i)\mathbb E_{-ij}[1/f_j]$.

Now fix a subinterval $[l,h]\subset(0,1)$ and suppose $m,v\ge0$ satisfy
\begin{equation}\label{eq:lines}
 \mathbb E[1/(1-t+tZ_k)]+vtk\ge m
 \qquad (k\ge0,\ l\le t\le h).
\end{equation}
Because $\mathbb E[1-t+tZ_k]=1+tk$, we can apply \eqref{eq:radial} in coordinate $L_j$ to the function $d(r)=1/(c+tr)+v(c+tr)-(m+v)$.
Using $\mathbb E_{-ij}[f_j]=p_i/p_{ij}$ gives
\[
 p_{ij}\mathbb E_{-ij}[1/f_j]\ge(m+v)p_{ij}-vp_i.
\]
Decreasing $tc$ in \eqref{eq:score} to $l(1-h)$ and substituting this lower bound gives a rowwise inequality in $p_i$ and $p_{ij}$.\leanfn[59]{LiebAll/Information/Row.lean}{Lieb.Information.row}

Let $W=\|C-I\|_F^2$, which we may assume positive since the diagonal case $C=I$ is immediate.
Average over all ordered pairs $i\ne j$ with weights $|C_{ij}|^2/W$, and let $y$ denote the resulting weighted average of $\delta_i$.
Then the weighted average of $p_i$ is $1-y$, and by \eqref{eq:two} the weighted average of $p_{ij}$ is at least $1-Ay$, where $A=1+1/(1-2h/5)$.
Set $s=J'(t)/W$.
Because each row has $\sum_{j\ne i}|C_{ij}|^2\le R_0$, the identity $tJ'(t)=\sum_i\delta_i$ gives $s\ge y/(R_0 h)$.
To sum \eqref{eq:score} over $i$, rewrite its left side as
\[
 \frac{p_i\delta_i}{t+c\delta_i}=\frac{\delta_i}{t}
             -\frac{\delta_i^2}{t(t+c\delta_i)}.
\]
The sum of the subtracted terms divided by $W$ is at least $1/R_0$ times their weighted average, again by the row bound $\sum_{j\ne i}|C_{ij}|^2\le R_0$.
Bounding each denominator above by $h(h+(1-l)\delta_i)$ and applying Jensen's inequality to the convex function $u\mapsto u^2/(h+(1-l)u)$ gives
\begin{equation}\label{eq:rate}
 s\ge\frac{y^2}{R_0 h(h+(1-l)y)}
 +l(1-h)\big[m+vy-(m+v)Ay\big].
\end{equation}
Equivalently, one may replace the convex fraction on the right by any of its tangent lines, which is how the formalization checks the inequality.\leanfn[70]{LiebAll/Information/Rate.lean}{Lieb.Information.rate}

\subsection{Integrating the bound}
Divide $[0,1]$ into $640$ equal subintervals and drop the two end intervals by monotonicity of $J(t)$.
On each of the remaining $638$ intervals $[l,h]$, we obtain lower bounds $d_k$ on the expectations in \eqref{eq:lines} for $k=0,1,2$ via
\[
 d_k\le\frac1h\mathbb E\left[\frac1{(1-l)/h+Z_k}\right],
\]
computed using the continued fraction of Section~\ref{sec:frac} to depth $24$ with downward rounding at scale $10^{11}$ before dividing by $h$.
We test two slopes, $v=(d_j-d_{j+1})_+/l$ for $j=0,1$.
For $k\ge3$, Jensen's inequality bounds the expectation below by $1/(1+tk)$, and for any $a\ge0$ with $a^2\le v$ we have
\[
 \frac1{1+tk}+vtk\ge 2a-a^2+tk(v-a^2)\ge 2a-a^2+3l(v-a^2).
\]
We take $a=1/(1+3l)$ when admissible and $a=\min(v,1)$ otherwise.
The minimum of this tail bound and the three values $d_k+vlk$ ($k=0,1,2$) gives a valid constant $m$ for \eqref{eq:lines}.\leanfn[91]{LiebAll/Information/Lines.lean}{Lieb.Information.makeLine_sound}

For each of the $638$ intervals, choose a single tangent point in $[0,1]$ for the convex fraction in \eqref{eq:rate} to obtain two affine lower bounds in $y$ (one for each choice of $v$).
On each side of that point, bound each affine function (including $y/(R_0h)$) below by the lesser of its two endpoint values, take the largest of the three bounds on each side, and then take the lesser of the two sides to get a uniform lower bound on $s$ over $y\in[0,1]$.
The choice of point affects only the sharpness of the estimate.
When we round down the resulting bounds for $s$ at scale $10^8$, the sum of the $638$ integers is $7\,821\,010\,335$.\leanfn[30]{LiebAll/Information/Quadratic.lean}{Lieb.Information.total}
Since $J(0)=0$, integrating over $[0,1]$ yields
\[
 J(1)\ge\frac{7\,821\,010\,335}{640\cdot 10^8} W\ge\num{0.1221}W,
\]
proving Proposition~\ref{prop:quad}.

\section{Shifting the Gaussian while retaining a quadratic bound}\label{sec:shift}
Applying Proposition~\ref{prop:quad} directly to the thinned matrix $B[y]$ already gives $\log\per(B)\ge\kappa F_y^2$, because $\per(B)\ge\per(B[y])$ and every off-diagonal squared row norm of $B[y]$ is at most $11/4$.
This suffices when $y_i=1$ for every $i$, since then $H=0$ and $x=F_y^2$.
In general, however, we must recover both $H$ and part of the gap $x-F_y^2$.
We do so by translating the Gaussian vector $z$ in \eqref{eq:thin} and applying Proposition~\ref{prop:quad} to the thinned matrix that remains after the shift.

\subsection{Deterministic shift}
Define the increasing function $f$ and the nonincreasing function $\gamma$ on $[0,\infty)$ by
\[
 f(u)=
 \begin{cases}
 \num{0.303}u+\num{0.021}u^2 & 0\le u\le2,\\
 \num{0.69}+\log(u/2)&u>2,
 \end{cases}
 \qquad
 \gamma(u)=
 \begin{cases}
 \num{0.60}-u/4 & 0\le u<2,\\
 0&u\ge2 .
 \end{cases}
\]

\begin{lemma}\label{lem:shift}\thmleanfn{\leanfn[50]{LiebAll/Shift/Deterministic.lean}{Lieb.Shift.deterministic}}
For a vector $w$ let $u_i=|v_i^*w|^2$.
If $0\le p_i\le\gamma(u_i)$, then
\[
 \log\per(B)\ge-\|w\|^2+\sum_i f(u_i)+\log\per(B[p]).
\]
\end{lemma}

\begin{proof}
Start from \eqref{eq:thin} at probabilities $\tau_i\in[0,1]$ to be chosen, and shift the Gaussian variable by $z\mapsto z+\zeta w$ for a unit complex number $|\zeta|=1$.
The ratio of Gaussian densities is $\exp(-\|w\|^2)|\exp(-\zeta z^*w)|^2$.
Write $r_i=|v_i^*z|^2$.
Suppose that for each index $i$ we have a positive function $F=F(r)$ satisfying (with subscripts omitted)
\begin{equation}\label{eq:phaseF}
 F+\tau^2ru/F\le1-\tau+\tau(r+u).
\end{equation}
Then expanding the square on the right gives
\[
 1-\tau+\tau|L_i(z)+\zeta L_i(w)|^2
 \ge F\left|1+\frac{\tau}{F}\overline{L_i(z)}L_i(w)\zeta\right|^2.
\]
The product over $i$ of the factors inside the absolute values, multiplied by $\exp(-\zeta z^*w)$, is an entire function of $\zeta$ with constant term $1$, so its mean square over the unit circle $|\zeta|=1$ is at least $1$.
Averaging the translated integral over $\zeta$ therefore yields
\[
 \exp(\|w\|^2)\per(B)\ge\mathbb E\left[\prod_i F_i(r_i)\right].
\]
Here the same phase $\zeta$ is shared across all indices.\leanfn[64]{LiebAll/Shift/Translate.lean}{Lieb.Shift.mean_lower}

We next seek affine functions $G_i(r)=a_i+b_i r$ with $a_i>0$, $b_i\ge0$, and
\[
 G_i(1)\ge\exp(f(u_i)),\qquad b_i/G_i(1)\ge\gamma(u_i).
\]
It suffices to construct bounded measurable functions $d_i$ satisfying the moment hypotheses of \eqref{eq:radial} together with $d_i\le G_i-G_i^2/F_i$.
Indeed, $\log(F_i/G_i)\ge1-G_i/F_i$ and $\exp(v)\ge1+v$ imply
\[
 \prod_i F_i\ge\prod_i G_i+\sum_i d_i\prod_{j\ne i}G_j.
\]
Every summand in the correction has nonnegative expectation by \eqref{eq:radial}.\leanfn[66]{LiebAll/Shift/Factor.lean}{Lieb.Shift.linearize}
Dividing each factor $G_i$ by $G_i(1)$ leaves the product in \eqref{eq:thin} with thinning probabilities $b_i/G_i(1)$, proving the lemma by monotonicity of $\per(B[p])$.

We give the scalar construction of $\tau$, $F$, $G$, and $d$ in detail, because the correction $d$ need not be pointwise nonnegative.
When $u>2$, take $\tau=1$, $F=G=u$, and $d=0$, using $\log 2\ge\num{0.69}$.
Otherwise, pick an interval $[l,U]=[i/20,(i+1)/20]$ containing $u$ ($0\le i<40$) and put
\begin{align*}
 \tau&=\num{0.615}+\num{0.199}l-\num{0.01}l^2,& s_0&=\num{0.202}+\num{0.077}l,\\
 y&=1-\tau+\tau r,& G&=y+u(B_0-s_0(r-1)).
\end{align*}
Here $B_0$ is an upper approximation to $(\exp(f(U))-1)/U$, rounded up on a mesh of $10^{-5}$.
Convexity of $\exp(f(u))$ on $[0,2]$ guarantees $G(1)=1+uB_0\ge\exp(f(u))$.
The slope condition $b/G(1)\ge\gamma(u)$ reads $\tau-s_0u\ge(1+B_0u)(\num{0.60}-u/4)$.
Because the left side minus the right side is a convex quadratic in $u$, checking that its tangent line at $l$ is nonnegative at both endpoints $l$ and $U$ suffices.
The same $40$ interval checks also verify $\tau<1$ and $7s_0\ge B_0$.\leanfn[17]{LiebAll/Shift/Calibrate.lean}{Lieb.Shift.good_all}

For $r\ge8$, we set $F=y$, which satisfies \eqref{eq:phaseF} and dominates $G$ (since $7s_0\ge B_0$).
On $[0,8]$, partition into $320$ radial intervals $[a,b]$ with endpoints $j^2/12800$ ($0\le j\le320$), and on each interval choose $H_0\in[0,\tau]$ satisfying
\[
 (1-\tau+\tau b)H_0\le\tau(1-\tau)+lH_0(\tau-H_0).
\]
Multiplying by $F=y+uH_0$ shows that this implies \eqref{eq:phaseF} throughout the rectangle $(u,r)\in[l,U]\times[a,b]$.
Put $K=H_0-B_0+s_0(r-1)$, so that
\[
 G-G^2/F=u\left(K-\frac{uK^2}{y+uH_0}\right).
\]
On each radial interval $[a,b]$, bound $K$ below by its value at $a$, $|K|$ above by the larger of its endpoint moduli, and $u/(y+uH_0)$ above by $U/(1-\tau+\tau a+UH_0)$.
Rounding the resulting lower bound inside parentheses down yields a step function $D(r)$, extended by zero for $r\ge8$, and we set $d=uD$.

For each of the $40$ shift intervals, finite checks verify that
\[
 \int_0^\infty D(r)\exp(-r)\,dr\ge0,\qquad
 \int_a^\infty rD(r)\exp(-r)\,dr\ge0
\]
at every radial endpoint $a$.\leanfn[59]{LiebAll/Shift/Checked.lean}{Lieb.Shift.pass_all}
These checks require only the endpoint values of $\exp(-r)$ and $(1+r)\exp(-r)$.
Within each radial interval where $D$ is constant, the second integral is monotone in $a$, so it is nonnegative for all $a\ge0$.
Integrating this tail against $(k-1)a^{k-2}\,da$ proves the required moment inequalities for all $k\ge2$, while the two checks directly cover $k=0$ and $k=1$.
This completes the proof.
\end{proof}

\subsection{Two ways of applying the shift}
Put $P=\log\per(B)$, $D=\num{0.51}$, and $L(q)=2\kappa q(M-q)$.
For any weights $p_i=y_iT_i$ with $0\le T_i\le d\le1$, the off-diagonal squared row norms of $B[p]$ are bounded by those of $B[y]$ (hence by $11/4$).
Using $T_iT_j\ge d^2-d(d-T_i)-d(d-T_j)$ in Proposition~\ref{prop:quad} gives
\[
 \log\per(B[p])\ge\kappa d^2F_y^2-\sum_i dL(y_i)(d-T_i).
\]
In our first application, take $d=D$ and $T_i=\min(D,\gamma(u_i)/y_i)$ in Lemma~\ref{lem:shift} so that $p_i\le\gamma(u_i)$.
This gives
\begin{equation}\label{eq:firstshift}
 P\ge\kappa D^2F_y^2-\|w\|^2+
 \sum_i\left(f(u_i)-DL(y_i)(D-\gamma(u_i)/y_i)_+\right),
\end{equation}
where here and below $v_+=\max(v,0)$.\leanfn[60]{LiebAll/Shift/Retain.lean}{Lieb.Shift.Setup.first_shift}

In our second application, choose a subset of indices $S$ and apply Lieb's block inequality $\per(B)\ge\per(B[S,S])\per(B[S^c,S^c])$.
On $S$, apply Lemma~\ref{lem:shift} with zero retention ($p_i=0$).
On the complement $S^c$, retain the full weights $y_i$, which corresponds to taking $d=1$ and $T_i=\mathbf 1_{\{i\notin S\}}$ in the quadratic estimate above.
This gives $P\ge\kappa F_y^2-\|w\|^2+\sum_{i\in S}(f(u_i)-L(y_i))$.
Choosing $S$ adaptively after observing $w$ (including $i$ whenever $f(u_i)>L(y_i)$) yields
\begin{equation}\label{eq:secondshift}
 P\ge\kappa F_y^2-\|w\|^2+\sum_i(f(u_i)-L(y_i))_+ .
\end{equation}
Here the full quadratic term $\kappa F_y^2$ is preserved before subtracting the costs on $S$.\leanfn[32]{LiebAll/Shift/Adaptive.lean}{Lieb.Shift.Setup.second_shift}

\subsection{Averaging over the multiplier}
Set $A=\num{9.26}$, $p=\num{1.014}$, and $\theta=\num{0.268}$, and define
\[
 b=\frac{(1-\theta)A+\theta p}{M},\qquad
 \alpha_*=\kappa(\theta+(1-\theta)D^2)=\num{0.05596980972}.
\]
Average \eqref{eq:firstshift} over a centered complex Gaussian shift $w$ with covariance $AX$, and average \eqref{eq:secondshift} over $w$ with covariance $pX$.
Such a Gaussian vector can be realized by applying the positive square root of the covariance matrix to a standard complex Gaussian vector, even when $X$ is singular.
For covariance $aX$, we have $\mathbb E[\|w\|^2]=a\tr X$, and each $u_i=|v_i^*w|^2$ has the law of $a\xi_i Z$.
Define
\[
 \psi_c(U)=\mathbb E[(f(UZ)-c)_+],\qquad
 \Delta(q,U)=\mathbb E[(D-\gamma(UZ)/q)_+].
\]
Taking the convex combination with weights $1-\theta$ and $\theta$, and substituting $M\tr X=\sum_i \xi_i y_i$ from Lemma~\ref{lem:frame}, gives $P\ge\alpha_* F_y^2$ plus a sum of rowwise terms.\leanfn[39]{LiebAll/Assembly/Base.lean}{Lieb.AllOrders.blend}
In view of \eqref{eq:rowdiff}, proving $P\ge H+\alpha_* x$ reduces to verifying that for every $\xi\ge0$ and $q=g(\xi)$,
\begin{equation}\label{eq:shiftcheck}
 \begin{aligned}
 &(1-\theta)\big(\psi_0(A\xi)-DL(q)\Delta(q,A\xi)\big)
       +\theta\psi_{L(q)}(p\xi)+\log(qR(q))\\
 &\ge b\xi q+\alpha_*(R(q)^2-1)q(M-q).
 \end{aligned}
\end{equation}

We reduce \eqref{eq:shiftcheck} to finite arithmetic across three regimes.
First, for $0\le\xi\le\num{0.006}$ (where $q=1$), we use the elementary bounds
\[
 \psi_0(U)\ge\num{0.303}U-\num{0.07575}U^2,\qquad \Delta(1,U)\le\num{0.4}U^2,
\]
which follow from $f(r)\ge\num{0.303}r-\num{0.037875}r^2$ and $(D-\gamma(r))_+\le r^2/5$ by completing squares on each branch and using $\mathbb E[Z^2]=2$.
Dropping the nonnegative term $\theta\psi_{L(1)}(p\xi)$ leaves a concave quadratic inequality in $\xi$ that holds at both endpoints $0$ and $\num{0.006}$.
Second, for $q\le\num{0.04}$, we use $f(r)\ge\num{0.69}+\log(r/2)$ for all $r>0$ (on $0<r\le2$, this follows from $\log(r/2)\le r/2-1$), which together with $\mathbb E[\log Z]\ge-\num{0.578}$ gives
\[
 \psi_c(U)+\log q\ge\num{0.69}+\log(Uq/2)-\num{0.578}-c.
\]
Here $\xi q=\num{0.59}-\num{0.45}q\in[\num{0.572},\num{0.59}]$, and substituting $\log(\num{0.572}A/2)\ge\num{0.97}$, $\log(\num{0.572}p/2)\ge-\num{1.24}$, $\log R(q)\ge\num{0.69}$, $\Delta\le D$, $L(q)\le L(\num{0.04})$, and $R(q)^2-1\le3$ verifies \eqref{eq:shiftcheck}.

For the remaining range, divide each of $\xi\in[\num{0.006},\num{0.14}]$ (at $q=1$) and $q\in[\num{0.04},1]$ (where $\xi q=\num{0.59}-\num{0.45}q$) into $512$ equal intervals.
Because $\psi_c(U)$ increases with $U$ and decreases with $c$, while $\Delta(q,U)$ increases in both arguments, each term in \eqref{eq:shiftcheck} may be bounded separately at its adverse endpoint on each interval.
Put $Q(r)=\num{0.303}r+\num{0.021}r^2$ and $Q_U(r)=Q(r)+UQ'(r)+\num{0.042}U^2$.
Restricting the expectation for $\psi_c(U)$ to the event $UZ\ge s=\min(3c,2)$, dropping the positive part on that region, splitting the integral at $2$, and integrating by parts gives
\begin{align*}
 \psi_c(U)\ge {}&(Q_U(s)-c)\exp(-s/U)\\
 &+\big(\num{0.69}-Q_U(2)+\mathbb E[1/(2/U+Z)]\big)\exp(-2/U).
\end{align*}
When $s'=\num{2.4}-4Dq\le2$, integrating the linear branch of $\gamma$ yields the exact formula
\[
 \Delta(q,U)=
 \frac{U(\exp(-s'/U)-\exp(-2/U))/4+\num{0.1}\exp(-2/U)}{q},
\]
and otherwise we use the trivial upper bound $\Delta\le D$.
Bounding $\mathbb E[1/(2/U+Z)]$ from below as in Section~\ref{sec:frac} reduces the verification of \eqref{eq:shiftcheck} to these finite interval checks.\leanfn[17]{LiebAll/Response/Condition.lean}{Lieb.Response.condition}
Summing \eqref{eq:shiftcheck} over all rows proves $P\ge H+\alpha_*x$, establishing the first line of \eqref{eq:envelope}.\leanfn[51]{LiebAll/Assembly/Base.lean}{Lieb.AllOrders.base_bound}
Combining this with \eqref{eq:covtest} proves \eqref{eq:lower} for every $m\ge n$.\leanfn[28]{LiebAll/Assembly/Envelope.lean}{Lieb.AllOrders.envelope_lower}

\section{Keeping cancellation in the cycle expansion}\label{sec:cycles}
Write $r_\mu=\chi^\mu/f^\mu$ for the normalized character of $\mu$, and let $\mathcal D_{\ell,k}$ be the set of derangements of $\{1,\dots,\ell\}$ having $k$ cycles.
We evaluate $r_\mu$ on any $\pi\in\mathcal D_{\ell,k}$ by fixing the remaining $n-\ell$ letters.
For $\pi\in\mathcal D_{\ell,k}$, define the cycle sum
\[
 S_\pi(B)=\sum_{f:\{1,\ldots,\ell\}\hookrightarrow\{1,\ldots,n\}}
                 \prod_{i=1}^{\ell} B_{f(i),f(\pi(i))}.
\]
Each injection $f$ specifies an ordered labeling of the $\ell$ moved points.
Every permutation in $S_n$ of support size $\ell$ appears exactly $\ell!$ times among the pairs $(\pi,f)$, once for each ordering of its support.
Because $B_{ii}=1$, fixed points contribute a factor of $1$, and we obtain
\begin{equation}\label{eq:relabel}
 I_\mu(B)=1+\sum_{\ell=2}^n\frac1{\ell!}
                 \sum_{k=1}^{\lfloor\ell/2\rfloor}
                 \sum_{\pi\in\mathcal D_{\ell,k}}r_\mu(\pi)S_\pi(B).
\end{equation}

\subsection{One disjoint edge per cycle}
Let $d=\lfloor n/2\rfloor$ and $R_n(k)=\fall{d}{k}/d^k$, where $\fall{d}{k}=d(d-1)\cdots(d-k+1)$, and recall that $n\ge144$.
Our signed cycle estimate is
\begin{equation}\label{eq:signed}
 |S_\pi(B)|\le \exp(H)\,R_n(k)\,x^k M^{\ell-2k}.
\end{equation}
Crucially, the absolute value stands outside the sum over injections $f$.
Taking absolute values term by term at the outset would discard the cancellation among the different embeddings of each cycle.

As a first case, a single transposition has $S_\pi(B)=\sum_{i\ne j}|B_{ij}|^2$, and \eqref{eq:signed} holds because $0<t_s\le1$ implies $\exp(H)t_it_j=\prod_{s\ne i,j}t_s^{-1}\ge1$.
For $k$ disjoint transpositions, there is an additional saving of $R_n(k)$ because their $k$ edges cannot share a vertex.
To isolate this saving, assign each oriented edge $(i,j)$ ($i\ne j$) mass $t_it_j|B_{ij}|^2$, so that the total mass is $x$.
We claim that the sum of products of masses over all ordered $k$-tuples of vertex-disjoint edges is at most $R_n(k)x^k$.

Indeed, suppose two edges of positive mass share a vertex.
Because no admissible $k$-tuple can contain both edges, holding their combined mass fixed makes the objective affine in the mass of the first edge.
Shifting all of their combined mass onto the better of the two edges therefore cannot decrease the sum.
Repeating this step eliminates every vertex collision and leaves at most $d=\lfloor n/2\rfloor$ pairwise vertex-disjoint edges of positive mass.
Pad their masses with zeros to length $d$.
The ordered sum is then $k!$ times the $k$th elementary symmetric polynomial in these $d$ masses, which is maximized when all masses are equal.
To check this directly, observe that averaging any two unequal masses preserves their sum, strictly increases their product (whose coefficient in the elementary symmetric polynomial is nonnegative), and strictly decreases the sum of squares of the masses.
A maximizer of the elementary symmetric polynomial that minimizes the sum of squares must therefore have all $d$ masses equal to $x/d$, giving exactly $\fall dk(x/d)^k=R_n(k)x^k$.\leanfn[359]{LiebAll/Bounds/Matching.lean}{Lieb.Matching.matching_bound}

\subsection{Using the two neighbors of a vertex}
We now prove \eqref{eq:signed} for an arbitrary derangement $\pi\in\mathcal D_{\ell,k}$.
The main difficulty is to sum each cycle path of length at least $3$ by matrix multiplication while enforcing that all vertices remain distinct, both within a path and across different paths.
We enforce part of this distinctness before multiplying matrices and enforce the rest by averaging over complex roots of unity.

Fix an odd integer $N>2n+4$.
At a vertex of weight $y$, assign each $N$th root of unity $z$ the complex mass $\nu(z)$ and define two functions $u(z)$ and $f(z)$ by
\[
 \nu(z)=\frac{(1+yz)^2}{2Nyz},\qquad
 u(z)=2yz,\qquad f(z)=\frac{2yz}{1+yz}.
\]
Choosing $N$ odd excludes the pole $yz=-1$ even when $y=1$.
For any nonnegative integers $a$ and $b$ with $b\le2$ and $a+b\le n$, we have
\begin{equation}\label{eq:phase}
 \sum_z \nu(z)u(z)^a f(z)^b=\mathbf 1_{\{a+b\le1\}}.
\end{equation}
Indeed, the sum extracts the constant term of $(2yz)^{a+b-1}(1+yz)^{2-b}$, whose other powers of $z$ are nonzero modulo $N$ because $N>2n+4$.
With $t=2y/(1+y^2)$, summing $|1+yz|^2$ over the $N$th roots of unity also yields
\[
 \sum_z|\nu(z)|=1/t,\qquad
 \mathbb E_{t|\nu|}\big[|f|^2/y\big]=2t .
\]
The second identity follows by canceling $|1+yz|^2$ before summing.\leanfn[167]{LiebAll/Bounds/Phase.lean}{Lieb.Phase.endpoint_second}

Now fix distinct images in $\{1,\dots,n\}$ for both vertices of every transposition and for one distinguished vertex of every cycle of length $r\ge3$, and write $T$ for the set of remaining unused labels.
For each cycle of length $r\ge3$, let $i$ denote its distinguished image, $j$ the image immediately following $i$, and $l$ the image immediately preceding $i$.
Require the tuple $(j)$ of successors and the tuple $(l)$ of predecessors to be separately injective in $T$, while allowing them to intersect each other for the moment.

On $T$, take the product of the complex measures $\nu_s$ above, using the weight $y_s$ at each label $s\in T$.
Let $C$ be the compression of $Q^{1/2}BQ^{1/2}-(M/2)I$ to $T$, and define
\[
 D=\operatorname{diag}(u_s/y_s)_{s\in T},\qquad
 K_r=C(DC)^{r-3}.
\]
Because $|u_s/y_s|=2$ gives $\|D\|\le2$ and Section~\ref{sec:frame} gives $\|C\|\le M/2$, every path matrix satisfies $\|K_r\|\le M^{r-2}/2$.
Apart from the already fixed transposition factors, the sum over embeddings of the remaining vertices equals the integral against the product measure on $T$ of
\begin{equation}\label{eq:path}
 \sum_{(j),(l)}
 \prod_{\text{long cycles}}
 \frac{B_{ij} f_j}{\sqrt{y_j}}(K_r)_{jl}
 \frac{B_{li} f_l}{\sqrt{y_l}} .
\end{equation}
Expanding each matrix product $K_r=C(DC)^{r-3}$ supplies one factor $u_s$ per internal vertex, while the outer factors supply one factor $f_s$ per endpoint $j$ or $l$.
Because the tuples $(j)$ and $(l)$ are each injective, every label $s\in T$ receives at most two endpoint factors ($b\le2$).
Therefore \eqref{eq:phase} annihilates every term in which any label in $T$ is used more than once, including any diagonal step coming from the diagonal entries of $C$.
In every surviving injective term, the square roots $\sqrt{y_s}$ in the off-diagonal entries of $C$ cancel all weight denominators, so each valid injection appears with coefficient $1$.\leanfn[56]{LiebAll/Bounds/Injective.lean}{Lieb.Phase.sum_embeddings}

View \eqref{eq:path} as a bilinear form with operator $\bigotimes K_r$, extending the two vectors of outer factors by zero on non-injective tuples.
Because $B$ is Hermitian, the two vectors have equal Euclidean norms.
The absolute value of \eqref{eq:path} is therefore bounded above by the product of the operator norms $\|K_r\|$ times the squared Euclidean norm of the first vector.\leanfn[134]{LiebAll/Bounds/Path.lean}{Lieb.Phase.paths_bound}
Under the product of the normalized total-variation probabilities $t_s|\nu_s|$ on $T$, independence gives the expectation of this squared norm as
\[
 \sum_{(j)\text{ injective}}\prod_{\text{long cycles}} 2t_j |B_{ij}|^2.
\]
Each factor of $2$ cancels the factor of $1/2$ in $\|K_r\|\le M^{r-2}/2$.
Multiplying by $\exp(-H)=\prod_{s=1}^n t_s$ cancels the total variation mass $\prod_{s\in T}t_s^{-1}$ on $T$ and supplies one factor $t_i$ for every fixed image.
Restoring the transposition factors and summing over all choices of the fixed images yields
\[
 \exp(-H)|S_\pi(B)|\le
 M^{\ell-2k}
 \sum_{i_1,j_1,\ldots,i_k,j_k\ \mathrm{distinct}}
 \prod_{a=1}^k t_{i_a}t_{j_a}|B_{i_a j_a}|^2.
\]
Applying the disjoint-edge bound of the previous subsection proves \eqref{eq:signed}.\leanfn[122]{LiebAll/Bounds/Signed.lean}{Lieb.Phase.signed}

\subsection{Polynomial to be bounded}
Define the character averages and cycle coefficients
\[
 b_{\ell,k}=\frac1{\ell!}\sum_{\pi\in\mathcal D_{\ell,k}}|r_\mu(\pi)|,
 \qquad
 c_k=k!R_n(k)\sum_{\ell=2k}^n M^{\ell-2k} b_{\ell,k}.
\]
Taking the real part in \eqref{eq:relabel}, applying \eqref{eq:signed}, and using $\exp(-H)\le1$ on the constant term gives
\begin{equation}\label{eq:poly}
 \exp(-H) I_\mu(B)\le 1+\sum_{k=1}^{d} c_k\frac{x^k}{k!}.
\end{equation}
All dependence of the coefficients $c_k$ on the matrix $B$ has disappeared.
To contradict $I_\mu(B)>\per(B)$, it remains to bound a polynomial with nonnegative coefficients by $\exp(E_m(x))$ for all $x\ge0$.
In particular, if the same coefficient bounds hold for all admissible partitions in an interval of orders, we need only check the resulting polynomial against $\exp(E_m(x))$ once, at the upper endpoint $m$ of that interval.\leanfn[126]{LiebAll/Cycles/Series.lean}{LiebAll.Cycles.immanant_le_series}\textnormal{\textsuperscript{,}}\leanfn[94]{LiebAll/Cycles/Comparison.lean}{LiebAll.Cycles.comparison_of_four_bounds}

\section{From characters to a finite calculation}\label{sec:char}
To bound the character sums $b_{\ell,k}$ in \eqref{eq:poly}, we consider the restriction of $r_\mu$ to the first $j$ letters, fixing the remaining $n-j$ letters.
Define the restricted second moment and the support-size second moment by
\[
 T_j=\sum_{\pi\in S_j}|r_\mu(\pi)|^2,\qquad
 U_\ell=\frac1{\ell!}\sum_{\substack{\pi\in S_\ell\\\pi\text{ has no fixed points}}}|r_\mu(\pi)|^2.
\]
In particular, $U_0=1$.
Write $D_{\ell,k}=|\mathcal D_{\ell,k}|$ for the number of derangements of $\ell$ letters with $k$ cycles.
The following elementary lemma explains why it pays to bound $T_j$ on more letters than the support size $\ell$ under consideration.

\begin{lemma}\label{lem:moment}\thmleanfn{\leanfn[102]{LiebAll/Tableau/Support.lean}{Lieb.Tableau.supportMass_le}}
For $2\le\ell\le j\le n$,
\[
 b_{\ell,k}^2\le \frac{D_{\ell,k}}{\ell!}\,U_\ell
 \le \frac{D_{\ell,k}}{\ell!}\,
       \frac{T_j-1}{\fall{j}{\ell}} .
\]
\end{lemma}
\begin{proof}
The first inequality is Cauchy--Schwarz applied to the sum defining $b_{\ell,k}$ over $\mathcal D_{\ell,k}$.
For the second, partition the permutations in $S_j$ by their support size $i$.
There are $\binom ji$ choices for a support of size $i$, and characters are invariant under relabeling, so
\begin{equation}\label{eq:moment}
 T_j=\sum_{i=0}^j\fall{j}{i}U_i.
\end{equation}
Keeping only the identity term $i=0$ (which contributes $1$) and the term $i=\ell$ gives the result.
\end{proof}
We use \eqref{eq:moment} in both directions.\leanfn[89]{LiebAll/Tableau/Support.lean}{Lieb.Tableau.moment_eq_sum_supportMass}
First, we bound the step-by-step growth of $T_j$ as $j$ increases, which bounds $U_\ell$ for many supports at once at the cost of merging different cycle types of the same support size.
For supports of size $\ell\le20$, we keep the distinction between cycle types, and even the signs of the character values, in a separate recursion.
In Section~\ref{tab:mean}, we feed those sharp short-support estimates back into \eqref{eq:moment} to sharpen the bounds on $T_j$ at larger $j$.

\subsection{Growth of the restricted second moment}\label{tab:growth}

Write $c(i,b)=b-i$ for the content of the box in row $i$ and column $b$, and set $C_s(\theta)=\sum_{v\in\theta} c(v)^s$ for $s=1,2$.
When the diagram argument is omitted, we mean $C_s=C_s(\mu)$.
By branching and character orthogonality~\cite{Sagan-2001-SymmetricGroup},
\[
 T_j=j!\sum_{\substack{\alpha\subseteq\mu\\|\alpha|=j}}
          \left(\frac{f^{\mu/\alpha}}{f^\mu}\right)^2,
 \qquad T_0=1,\qquad T_n=\frac{n!}{(f^\mu)^2},
\]
where $f^{\mu/\alpha}$ counts standard Young tableaux of skew shape $\mu/\alpha$, which is the multiplicity of $[\alpha]$ in the restriction of $[\mu]$ to $S_j$.\leanfn[51]{LiebAll/Tableau/Support.lean}{Lieb.Tableau.moment_eq_skew}
To bound the growth of $T_j$, we work in a unitary realization of the irreducible representation $[\mu]$.
Write $\tau$ for its normalized trace, and denote elements of the group algebra and their representing operators by the same symbols.

\begin{lemma}\label{tab:growthlemma}\thmleanfn{\leanfn[55]{LiebAll/Tableau/ShapeProduct.lean}{Lieb.Tableau.moment_succ_le_shape}}
Suppose $c(v)^2\le C$ for every $v\in\mu$.
For $0\le j<n$ and $b=n-j$,
\begin{equation}\label{tab:growthstep}
 \frac{T_{j+1}}{T_j}-1
 \le \frac{1}{b^2}
 \min\left\{jC,\ b(j+C),\
 C_2-\frac{n(n-1)}6+\frac{4jb}3-\frac{4C_1^2}{7n-4j}\right\}.
\end{equation}
\end{lemma}

\begin{proof}
Partition $\{1,\dots,n\}$ into $L=\{1,\ldots,j\}$ and $F=\{j+1,\ldots,n\}$, so $|F|=b$.
Set
\[
 X_i=\sum_{v\in F}(i,v)\quad(i\in L),\qquad
 X'_v=\sum_{i\in L}(i,v)\quad(v\in F),\qquad
 D=\sum_{i\in L}X_i^2,\quad D'=\sum_{v\in F}(X'_v)^2 .
\]
Every permutation in $S_{j+1}$ that moves $j+1$ can be written uniquely as $(i,j+1)\sigma$ with $i\in L$ and $\sigma\in S_j$.
For fixed $i$ and $\sigma$, replacing $j+1$ by any $v\in F$ yields a conjugate permutation and hence leaves the character unchanged.
Summing over $v\in F$ therefore gives
\[
 b^2(T_{j+1}-T_j)=
 \sum_{i\in L}\sum_{\sigma\in S_j}|\tau(X_i\sigma)|^2 .
\]

We claim that any operator bound $D\preceq K I$ implies that the double sum above is at most $KT_j$.\leanfn[25]{LiebAll/Tableau/ShapeProduct.lean}{Lieb.Tableau.moment_succ_le_crossSq}
Indeed, on the tensor product of $[\mu]$ with its conjugate representation, $P=(j!)^{-1}\sum_{\sigma\in S_j}\sigma\otimes\overline{\sigma}$ is an orthogonal projection.
For every Hermitian operator $X$, squaring $X\otimes I-I\otimes\overline X$ gives
\[
 X\otimes\overline X\preceq
 \tfrac12(X^2\otimes I+I\otimes\overline{X}^2).
\]
Summing over $X=X_i$ ($i\in L$) yields $\sum_i X_i\otimes\overline{X_i}\preceq\tfrac12(D\otimes I+I\otimes\overline D)\preceq KI$.
Because $P\succeq0$, multiplying by $P$ and taking the normalized trace $\tau\otimes\overline\tau$ preserves the inequality.
The trace on the left equals the claimed double sum divided by $j!$, while the right side equals $K(\tau\otimes\overline\tau)(P)=KT_j/j!$.

We now derive three upper bounds $K$ on $D$, using two standard facts about Jucys--Murphy elements~\cite{VO-2005-NewApproachRepresentationSymmetric}.
In any ordering of the letters, the sum of transpositions connecting a letter to all its predecessors acts diagonally in Young's basis, with eigenvalue equal to the content of the box holding that letter.
Summing those elements over a set of letters shows that the class sum of transpositions on that set acts on any isotypic component of type $\theta$ by the scalar $C_1(\theta)$.
Because each $X_i$ is a Jucys--Murphy element in an ordering that starts with $F$ followed by $i$, every eigenvalue of $X_i^2$ is at most $C$, giving $D\preceq jC I$ and hence the first bound in \eqref{tab:growthstep}.\leanfn[108]{LiebAll/Tableau/Growth.lean}{Lieb.Tableau.moment_succ_le}

For the other two bounds, let $K_3(E)$ denote the sum of all $3$-cycles on a set $E$, in both orientations.
Summing the squares of the Jucys--Murphy elements on $E$ gives $\binom{|E|}2 I+K_3(E)$, which acts on type $\theta$ as the scalar $C_2(\theta)$.
In the expansion of $D+D'$, the diagonal terms contribute $2jbI$, while the off-diagonal terms count every $3$-cycle meeting both $L$ and $F$ exactly once.
Thus
\[
 D+D'=2jbI+K_3(L\cup F)-K_3(L)-K_3(F).
\]
Using $\binom n2-\binom j2-\binom b2=jb$, this operator acts on each isotypic component of type $(\alpha,\beta)$ under $S_L\times S_F$ as the scalar $jb+C_2-C_2(\alpha)-C_2(\beta)$.
Both $D$ and $D'$ commute with $S_L\times S_F$ by conjugation invariance and therefore preserve every such isotypic component.
Since $\alpha\subseteq\mu$ with $|\mu/\alpha|=b$, we have $C_2-C_2(\alpha)=\sum_{v\in\mu/\alpha}c(v)^2\le bC$, so dropping $D'\succeq0$ and $C_2(\beta)\ge0$ gives $D\preceq b(j+C)I$, the second bound.

To retain the negative contribution from $D'$, note that subtracting the average before squaring gives $D'\succeq(\sum_{v\in F} X'_v)^2/b$.
Here $\sum_{v\in F} X'_v$ is the difference between the full transposition sum on $L\cup F$ and the internal transposition sums on $L$ and $F$, so it acts on type $(\alpha,\beta)$ as $C_1-C_1(\alpha)-C_1(\beta)$.
We also claim that for every partition $\theta\vdash m$ with $m>0$,
\begin{equation}\label{tab:variance}
 C_2(\theta)\ge \frac{m(m-1)}6+\frac{4C_1(\theta)^2}{3m}.
\end{equation}
Indeed, the $m$ sums of transpositions touching each individual letter are conjugate and sum to twice the transposition class sum, while their squares sum to $m(m-1)I+3K_3$ because each $3$-cycle appears with three choices of center.
On $[\theta]$, the normalized traces of one such sum and its square are therefore $2C_1(\theta)/m$ and $3C_2(\theta)/m-(m-1)/2$, and nonnegativity of the variance gives \eqref{tab:variance}.\leanfn[117]{LiebAll/Tableau/State.lean}{Lieb.Tableau.contentSq_lower}

Applying \eqref{tab:variance} to $\alpha$ and $\beta$ and setting $u=C_1(\alpha)$ and $v=C_1(\beta)$, the three quadratic terms we subtract from $jb+C_2-j(j-1)/6-b(b-1)/6$ sum to at least
\[
 \frac{4u^2}{3j}+\frac{4v^2}{3b}+\frac{(C_1-u-v)^2}{b}
 \ \ge\ \frac{C_1^2}{3j/4+3b/4+b}
 =\frac{4C_1^2}{7n-4j}
\]
by Cauchy--Schwarz (omitting the first term when $j=0$).
Since $jb-j(j-1)/6-b(b-1)/6=4jb/3-n(n-1)/6$, this proves the third bound in \eqref{tab:growthstep}.
\end{proof}

\subsection{Common growth bound for several orders}

To apply Lemma~\ref{tab:growthlemma} uniformly across a range of shapes, choose nonnegative constants $A,U,G,Z$ satisfying
\begin{equation}\label{tab:shape}
 \max_{v\in\mu}c(v)^2\le An,\qquad C_2\le Un^2,\qquad
 C_1^2\ge Gn^3,\qquad T_n\le\exp(Zn).
\end{equation}
Here the scalar $U$ carries no subscript, distinguishing it from the support moments $U_\ell$.
For $0\le\xi<1$, define
\begin{equation}\label{tab:rate}
 \rho(A,c,\xi)=
 \min\left\{\frac{A\xi}{(1-\xi)^2},\
 \frac{A+\xi}{1-\xi},\
 \frac{c}{(1-\xi)^2}+\frac{4\xi}{3(1-\xi)}\right\}.
\end{equation}
Dividing out powers of $n$ in \eqref{tab:growthstep} gives $T_{j+1}\le(1+\rho(A,c,j/n))T_j$ with
\[
 c=\frac{C_2}{n^2}-\frac16+\frac{1}{6n}
    -\frac{4C_1^2/n^3}{7-4j/n}.
\]
Because $7-4j/n\ge3$, the variance bound \eqref{tab:variance} guarantees $c\ge0$.
Consequently, $\rho(A,c,\xi)$ is nondecreasing in both $c$ and $\xi$ on our domain.
For all orders $n$ in an interval $n_0\le n\le n_1$ and every $j<n_0$, we obtain the common growth bound
\begin{equation}\label{tab:interval}
 \rho_j=\rho\left(A,\ U-\frac16+\frac{1}{6n_0}
                   -\frac{4G}{7-4j/n_1},\ \frac{j}{n_0}\right),
 \qquad T_{j+1}\le(1+\rho_j)T_j .
\end{equation}
Notice that the upper endpoint $n_1$ enters only through the negative term, so it drops out when $G=0$.\leanfn[66]{LiebAll/Tableau/Interval.lean}{Lieb.Tableau.moment_succ_le_interval}
In particular, \eqref{tab:interval} applies to an unbounded range of orders whenever $G=0$.

\subsection{Signed recursion for a marked cycle}\label{tab:marked}

For supports of size $\ell\le20$, we need sharper bounds than Lemma~\ref{lem:moment} provides on its own.
A small example illustrates the cancellation we want to preserve.
For a fixed letter $i$, let $J_i=\sum_{v\ne i}(i,v)$ and $X=J_i/\sqrt n$, placing $i$ last in the ordering of the letters.
Squaring $J_i$ produces $n-1$ copies of the identity and $(n-1)(n-2)$ three-cycles, so
\[
 r_\mu((1,2,3))=\frac{n\tau(X^2)-(n-1)}{(n-1)(n-2)} .
\]
For the $12\times12$ square, the only removable corner has content zero, so $X=0$, the transposition character vanishes, and $r_\mu((1,2,3))=-1/142$, giving $U_2=0$ and $U_3=1/(3\cdot142^2)$.
In general, the two terms in the numerator can nearly cancel, and the recursion below preserves that subtraction even in the presence of additional cycles.

Write $N=\sqrt n$.
For a list $\lambda$ of positive integers, let $|\lambda|$ be its sum and $\#\lambda$ its length.
Let $\pi$ be a permutation consisting of a marked cycle of length $r\ge1$ containing $i$ and other listed cycles of lengths $\lambda$, with all remaining letters fixed.
Set $p=r+|\lambda|\le n$.
For any real polynomial $Q$, define the normalized marked and unmarked traces
\[
 Y_r(\lambda,Q)=
 \frac{\fall{n}{p}}{N^{p+1+\#\lambda}}\,
       \tau\big(Q(J_i/N)\pi\big),\qquad
 Y(\lambda)=\frac{\fall{n}{|\lambda|}}{N^{|\lambda|+\#\lambda}}\,
       r_\mu(\pi_\lambda),
\]
where $\pi_\lambda$ has only the listed cycles of lengths $\lambda$ and fixes all remaining letters.
Expanding $Q$ expresses these traces as real linear combinations of character values, so they are real, and conjugation shows they are invariant under relabeling.
We have $Y(\varnothing)=1$ and $Y((r)\sqcup\lambda)=Y_r(\lambda,1)$.
Also, removing an unmarked $1$-cycle from $\lambda$ multiplies the value by $(n-p+1)/n$ when the total number of listed letters before removal is $p$.

\begin{lemma}\label{tab:insert}\thmleanfn{\leanfn[81]{LiebAll/Tableau/CycleRecursion.lean}{Lieb.Tableau.markedY_insert}\textnormal{\textsuperscript{,}}\leanfn[61]{LiebAll/Tableau/CycleAverage.lean}{Lieb.Tableau.markedY_fixed_average}}
Write $z$ for the polynomial variable and $m(Q)=\tau(Q(J_i/N))$.
With sums over entries of $\lambda$ counted with multiplicity,
\begin{align}
 Y_r(\lambda,Q)
 &=Y_{r-1}(\lambda,zQ)
    -\sum_{a=1}^{r-2}Y_{r-1-a}(\lambda\sqcup(a),Q)
    -\frac1n\sum_{t\in\lambda}tY_{r-1+t}(\lambda\setminus(t),Q)
       &&(r\ge2),\label{tab:join}\\
 Y_1(\lambda,Q)
 &=m(Q)Y(\lambda)
   -\frac1n\sum_{t\in\lambda}tY_t(\lambda\setminus(t),Q).
   \label{tab:fixed}
\end{align}
\end{lemma}

\begin{proof}
To prove \eqref{tab:join}, expand the extra factor $J_i=\sum_{v\ne i}(i,v)$ inside $Y_{r-1}(\lambda,zQ)$.
There are $n-p+1$ choices of a fresh letter $v$ outside the $p-1$ listed letters, each enlarging the marked cycle to length $r$, and their count converts $\fall n{p-1}$ to $\fall np$.
The remaining $r-2$ letters on the marked cycle split it into two cycles, occurring once for each length $a\in\{1,\dots,r-2\}$ of the unmarked piece.
The $t$ letters on each other listed cycle of length $t\in\lambda$ join that cycle to the marked cycle.
Relative to $Y_r(\lambda,Q)$, a split has one fewer listed letter and one more cycle, while a join has one fewer of each, so the normalizing powers of $N=\sqrt n$ contribute factors $1$ and $1/n$, respectively.

For \eqref{tab:fixed}, where the marked letter $i$ is fixed, we avoid branching to a smaller diagram.
The sum $\sum_{i=1}^n Q(J_i/N)$ is invariant under conjugation by $S_n$ and therefore acts on $[\mu]$ as the scalar $n\,m(Q)I$ by irreducibility.
Multiply by $\pi_\lambda$ and take the normalized trace $\tau$.
The $n-|\lambda|$ terms with $i$ outside the support of $\pi_\lambda$ all agree, while on each listed cycle of length $t\in\lambda$ all $t$ placements of $i$ agree by cyclic rotation.
Solving for the outside terms and multiplying by $\fall n{|\lambda|}/N^{|\lambda|+\#\lambda+2}$ yields \eqref{tab:fixed}.
\end{proof}

\paragraph{Canceling the singleton before taking intervals.}
Define the polynomials $P_{-1}=0$, $P_0=1$, and $P_{d+1}=zP_d-P_{d-1}$.
Abbreviate $Y_{r,d}(\lambda)=Y_r(\lambda,P_d)$, and track the shifted quantity
\[
 L_{r,d}(\lambda)=Y_{r,d}(\lambda)-
       \mathbf 1_{\{r>1,\ d>0\}}Y_{r-1,d-1}(\lambda),
\]
omitting the subtracted term when the indicator is zero.
For $r\ge2$, \eqref{tab:join} rewrites as
\begin{equation}\label{tab:leading}
\begin{aligned}
 L_{r,d}(\lambda)={}&L_{r-1,d+1}(\lambda)
     -\sum_{a=2}^{r-2}Y_{r-1-a,d}(\lambda\sqcup(a))\\
 &+\frac1n\left(
 \mathbf 1_{\{r\ge3\}}(p-2)Y_{r-2,d}(\lambda)
 -\sum_{t\in\lambda}tY_{r-1+t,d}(\lambda\setminus(t))\right).
\end{aligned}
\end{equation}
Indeed, $zP_d=P_{d+1}+P_{d-1}$ supplies the term subtracted in defining $L_{r,d}(\lambda)$, while for $r\ge3$ the singleton split $a=1$ subtracts $(1-(p-2)/n)Y_{r-2,d}(\lambda)$, whose $-1$ part combines with $Y_{r-1,d+1}(\lambda)$ to form $L_{r-1,d+1}(\lambda)$.\leanfn[108]{LiebAll/Tableau/Leading.lean}{Lieb.Tableau.leadingY_step}
Performing this cancellation algebraically prevents interval arithmetic from bounding two occurrences of the same unknown separately.
Every recursive call on the right side of \eqref{tab:leading} has fewer listed letters and does not increase $p+d$.
At $r=1$, we apply \eqref{tab:fixed}, using $Y_{1,0}(\lambda)=(1-|\lambda|/n)Y(\lambda)$ when $d=0$.
For the unmarked term $Y(\lambda)$, we mark the first listed cycle and take $d=0$ (unless $\lambda=\varnothing$, where $Y(\varnothing)=1$).
Thus all values with $p+d\le20$ are determined by the moments $m(P_d)$ and a finite table indexed by $r$, $d$, and a sorted list of parts at least $2$.

\subsection{The last box and the input intervals}\label{tab:star}

Assume $\mu$ has height $h$ and $\mu_h\ge h$.
Choose bounds $a,U_*,c_-,c_*$ satisfying
\begin{equation}\label{tab:shortshape}
 \mu_1-1\le a\sqrt n,\qquad C_2\le U_* n^2,\qquad
 0\le c_-\le \frac{2C_1}{n^{3/2}}\le c_* .
\end{equation}
Here $U_*$ is allowed to be sharper than the constant $U$ in \eqref{tab:shape}.
Order the letters with $i$ last.
By branching from $S_n$ to $S_{n-1}$, we have $m(Q)=\mathbb E[Q(X)]$ for a random variable $X$ taking the value $c(\mu/\nu)/\sqrt n$ with probability $f^\nu/f^\mu$ as $\nu$ ranges over all diagrams obtained by removing one corner from $\mu$.\leanfn[87]{LiebAll/Tableau/StarLaw.lean}{Lieb.Tableau.markedTrace_eq_starMean}
Because any removable corner in row $j$ has content $\mu_j-j\ge h-j\ge0$ and at most $\mu_1-1\le a\sqrt n$, we have $0\le X\le a$.
The normalized traces computed in proving \eqref{tab:variance} give
\[
 \mathbb E[X]=\frac{2C_1}{n^{3/2}},\qquad
 \mathbb E[X^2]=\frac{3C_2}{n^2}-\frac12+\frac1{2n}.
\]
Setting $B_*=\min\{ac_*,3U_*-1/2+1/(2n_0)\}$, Jensen's inequality and $X^2\le aX$ give $c_-^2\le\mathbb E[X^2]\le B_*$.
For the first four polynomials $P_0,\dots,P_3$, this yields the input intervals
\begin{align*}
 m(P_0)&=1,\qquad m(P_1)\in[c_-,c_*],\qquad
 m(P_2)\in[c_-^2-1,B_*-1],\\
 \max\{-\num{1.09},-2c_*\}&\le m(P_3)\le
 \min\{aB_*-2c_-,\ \max\{(a^2-2)c_*,(a^2-2)c_-\}\}.
\end{align*}
For the last line, $P_3(z)=z^3-2z$ exceeds $-\num{1.09}$ on $[0,\infty)$, and the remaining bounds follow from $0\le X^3\le aX^2$ and $X^3\le a^2X$.\leanfn[122]{LiebAll/Tableau/StarBounds.lean}{Lieb.Tableau.starMean_degree_three_upper}

For every degree $d\ge3$, we also bound $|m(P_d)|\le1+\gamma B_*$ (intersecting with the cubic interval above when $d=3$).
We obtain $\gamma$ from the identity
\[
 (4-z^2)P_d(z)^2+(2P_{d-1}(z)-zP_d(z))^2=4,
\]
which follows by induction on $d$.
If $y=|P_d(z)|\le b$ and $\gamma\ge0$ satisfies $4\gamma(b+1)\ge b^2$, then $y\le1+\gamma z^2$.
Indeed, for $y>1$, the identity implies $z^2 y^2\ge4(y^2-1)$, so
\[
 y-1\le \frac{z^2y^2}{4(y+1)}\le\frac{z^2b^2}{4(b+1)} .
\]
We choose $\gamma$ in two regimes.
\begin{itemize}[leftmargin=1.6em]
\item When $a<2$, a single rational $\gamma$ works for every degree $d$.
Set $b=1+\gamma a^2$ and verify $(4-a^2)b^2\ge4$ and $4\gamma(b+1)\ge b^2$.
The identity then forces $|P_d(z)|\le b$ on $[0,a]$, and taking expectations proves $|m(P_d)|\le1+\gamma B_*$.\leanfn[38]{LiebAll/Tableau/StarTail.lean}{Lieb.Tableau.starMean_abs_le_small}
\item For arbitrary $a$, set $v=\max\{2,a\}$ and take
\[
 \gamma=\max\left\{\frac{(d+1)^2}{4(d+2)},\
                   \frac{P_d(v)-1}{v^2}\right\}.
\]
On $[0,2]$, we may take $b=d+1$, because the defining recurrence implies $P_d(2\cos\theta)=\sum_{j=0}^d\exp(\mathrm i(d-2j)\theta)$, a sum of $d+1$ unit complex numbers.
On $[2,v]$, induction on the recurrence gives $1\le P_d(z)\le P_{d+1}(z)$, and the difference $D_d=z^2P_d(v)-v^2P_d(z)$ satisfies $0\le D_2\le D_3$ (by direct substitution) together with
\[
 D_{d+1}=vD_d-D_{d-1}+(v-z)v^2P_d(z).
\]
Hence $D_d\ge0$ for all $d\ge2$, giving $P_d(z)\le(z/v)^2P_d(v)\le1+\gamma z^2$ on $[2,v]$.
The same argument gives the lower bound $m(P_d)\ge-(d+1)$ used in this regime.\leanfn[55]{LiebAll/Tableau/StarTail.lean}{Lieb.Tableau.starMean_abs_le_general}
\end{itemize}

\paragraph{From signed intervals to coefficients.}
Starting from these input intervals for $m(P_d)$, the computation encloses each $L_{r,d}(\lambda)$ via \eqref{tab:fixed} and \eqref{tab:leading} and then adds back the subtracted term to enclose $Y_{r,d}(\lambda)$.
At each step, interval endpoints are rounded outward to multiples of $2^{-48}$.
To multiply two intervals, we take the least and greatest of the four endpoint products.
To divide an interval by $n\in[n_0,n_1]$, we divide its lower endpoint by $n_0$ if negative and by $n_1$ otherwise, and obtain its upper endpoint by negating the lower bound of the negated interval.
In \eqref{tab:leading}, the entire expression inside parentheses is enclosed before dividing by $n$.
Induction on $p$ proves that every computed interval contains its true value simultaneously for all admissible shapes in the range.\leanfn[54]{LiebAll/Tableau/Evaluate.lean}{Lieb.Tableau.Machine.Admissible.run}

For each partition $\lambda$ of $\ell\le20$ into $k$ parts of size at least $2$, let $y_\lambda$ be the larger absolute endpoint of the interval for $Y(\lambda)$.
Writing $m_t$ for the multiplicity of $t$ in $\lambda$, put
\[
 z_\lambda=\prod_{t\ge2}t^{m_t}m_t!,\qquad
 v_\lambda=y_\lambda\frac{n_0^\ell}{\fall{n_0}{\ell}}
       \left(\frac{10^8}{\lfloor10^8\sqrt{n_0}\rfloor}\right)^{\ell-k}.
\]
Because both $n^\ell/\fall n\ell$ and $n^{-(\ell-k)/2}$ decrease weakly with $n$, the normalization of $Y(\lambda)$ gives $|r_\mu(\pi_\lambda)|\le v_\lambda$.\leanfn[96]{LiebAll/Tableau/ScaleFactor.lean}{Lieb.Tableau.Machine.char_le_factor}
Since there are $\ell!/z_\lambda$ permutations in $S_\ell$ of cycle type $\lambda$, we obtain (with the empty list for $\ell=0$)
\[
 U_\ell\le\sum_{\lambda}\frac{v_\lambda^2}{z_\lambda},
 \qquad b_{\ell,k}\le\sum_{\lambda:\,\#\lambda=k}
                          \frac{v_\lambda}{z_\lambda},
\]
where the first sum runs over all partitions of $\ell$ into parts at least $2$.
Comparing these sums and their weighted combinations against rational targets $u_\ell$ and $s_k$ establishes
\begin{equation}\label{tab:short}
 \begin{aligned}
 U_\ell&\le u_\ell &&(0\le\ell\le20),\\
 c_k^{\le20}
   &:=k!R_n(k)\sum_{\ell=2k}^{20}M^{\ell-2k} b_{\ell,k}
      \le s_k &&(1\le k\le10).
 \end{aligned}
\end{equation}
In the second line, we replace $R_n(k)$ by $R_{n_1}(k)$, using the monotonicity of each factor $1-j/\lfloor n/2\rfloor$.
The individual cycle-type contributions and then the weighted sums for each $\ell$ are rounded up in units of $10^{-132}$, reducing \eqref{tab:short} to exact integer comparisons.\leanfn[79]{LiebAll/Tableau/Short.lean}{Lieb.Tableau.Machine.check_sound}

\subsection{Shape bounds through order 960}\label{tab:finite}

We now derive the numerical inputs to \eqref{tab:shape} and \eqref{tab:shortshape}.
For $144\le n\le960$, we use the width bound $W=W(n,h)$ from Theorem~\ref{rank:width}.
By \eqref{eq:area}, only heights $12\le h\le\lfloor\sqrt n\rfloor$ satisfying $n\le hW$ need be considered.
Write $x_i=\mu_i$ for $1\le i\le h$, so that $h\le x_i\le W$ and $\sum_i x_i=n$.

\paragraph{Content sums.}
For fixed $n$, $h$, and $W$, start with the $h\times h$ square and distribute the remaining $n-h^2$ boxes by filling each row to width $W$ in turn from the top down.
This extreme profile maximizes both $C_1$ and $C_2$.
Indeed, as long as some later row has length greater than $h$ while an earlier row has length less than $W$, moving the last box of the last such longer row to the first unfilled row keeps the row lengths nonincreasing and strictly increases that box's content from a nonnegative value.
On any profile, the row contributions to $C_1$ and $C_2$ are computed in exact integer arithmetic via
\[
 2\sum_{b=1}^x(b-i)=x(x+1-2i),\qquad
 6\sum_{b=1}^x(b-i)^2=x\big((x+1)(2x+1)-6i(x+1)+6i^2\big).
\]
In the opposite direction,
\[
 2C_1=\sum_i x_i^2-\sum_i(2i-1)x_i\ \ge\ n^2/h-hn,
\]
by Cauchy--Schwarz on $\sum_i x_i^2$ and the opposite monotonicity of $2i-1$ and $x_i$.\leanfn[84]{LiebAll/Cycles/Moments.lean}{LiebAll.Cycles.Shape.moments_lower}
Together with $w\le W$, these estimates let us verify \eqref{tab:shortshape} by squaring and clearing denominators.\leanfn[49]{LiebAll/Cycles/ShapeData.lean}{LiebAll.Cycles.Shape.datumCheck_sound}
For moment propagation, we choose $A\ge a^2$, $U\ge U_*$, and $4G\le c_-^2$, allowing the short-support recursion and the growth recursion to use different subdivisions of the order and height ranges.

\paragraph{The dimension estimate.}
Let $\mathcal H(\mu)$ denote the product of all hook lengths of $\mu$, so that $T_n=\mathcal H(\mu)^2/n!$ by the hook-length formula.
We bound $\mathcal H(\mu)$ by comparing it with its values on two rectangles.
Write $n=hq+r$ with $0\le r<h$, and define
\[
 \mathcal R(t)=\prod_{i=0}^{h-1}(t+i)!,\qquad
 s=W-h,\qquad \Delta=\log\frac{W+q+2h}{2(h+1)}.
\]

\begin{lemma}\label{tab:hooklemma}\thmleanfn{\leanfn[98]{LiebAll/Cycles/Balanced.lean}{LiebAll.Cycles.Shape.log_hooks_le}\textnormal{\textsuperscript{,}}\leanfn[53]{LiebAll/Cycles/LooseHook.lean}{LiebAll.Cycles.Shape.loose_log_hooks_le}}
If $0\le\epsilon\le\Delta$ and
\begin{equation}\label{tab:slope}
 s(\Delta-\epsilon)\le h\log(1+2s/h),
\end{equation}
then
\begin{equation}\label{tab:hookbound}
 \mathcal H(\mu)^h\le
 \frac{\mathcal R(q)^{h-r}\mathcal R(q+1)^r}{\mathcal R(0)^h}
 \exp\big(h\epsilon(n-h^2)\big).
\end{equation}
\end{lemma}
\begin{proof}
In shifted row coordinates, the hook-length formula reads
\[
 \mathcal H(\mu)=
 \frac{\prod_i(x_i+h-i)!}{\prod_{i<j}(x_i-x_j+j-i)} .
\]
We first bound the logarithm of the numerator by interpolating at the average row length $\bar x=n/h=q+r/h$.
Setting $F_i(t)=\log((t+h-i)!)$, we claim that
\begin{align*}
 F_i(x_i)-\left(1-\frac rh\right)F_i(q)-\frac rh F_i(q+1)
 \ \le\ (x_i-\bar x)\log(h+1)+\Delta(x_i-\bar x)_+ ,
\end{align*}
where $z_+=\max\{z,0\}$.
Indeed, when $x_i\le q$, every factor removed from the factorial is at least $(x_i+1)+(h-i)\ge h+1$.
When $x_i\ge q+1$, the factors added to either factorial have arithmetic mean at most $(W+q+2h)/2=(h+1)\exp(\Delta)$, so the arithmetic-geometric mean inequality gives the bound (with zero difference for an empty product).
Summing over $i$ cancels the first term $(x_i-\bar x)\log(h+1)$ on the right.\leanfn[124]{LiebAll/Cycles/Factorial.lean}{LiebAll.Cycles.Shape.sum_fac_le}

Next, the logarithm of the denominator equals $\log\mathcal R(0)+\sum_{i<j}\log(1+(x_i-x_j)/(j-i))$.
If $s=0$, all rows have equal length and \eqref{tab:hookbound} holds with equality.
Otherwise, for $d=j-i$ and $v=x_i-x_j\in[0,s]$, concavity in $v$ followed by the tangent bound at $d=h/2$ for the convex function $d\mapsto\log(1+s/d)$ gives
\[
 \log(1+v/d)
 \ge\frac vs\log(1+s/d)
 \ge\frac{v(\Delta-\epsilon)}h+\frac{2v(h-2d)}{h(h+2s)},
\]
using \eqref{tab:slope}.
The last term sums to zero over $i<j$, because the coefficient of each $x_i$ is proportional to $\sum_{d=1}^{h-i}(h-2d)-\sum_{d=1}^{i-1}(h-2d)=0$.
In addition, dropping all nonpositive differences in $\sum_{j=1}^h(x_i-x_j)=h(x_i-\bar x)$ gives $\sum_{j>i}(x_i-x_j)\ge h(x_i-\bar x)_+$.
The denominator therefore subtracts at least $(\Delta-\epsilon)\sum_i(x_i-\bar x)_+$ beyond $\log\mathcal R(0)$.\leanfn[111]{LiebAll/Cycles/Gap.lean}{LiebAll.Cycles.Shape.gap_sum_ge}
Since $\bar x\ge h$, the remaining excess is at most $\epsilon\sum_i(x_i-h)=\epsilon(n-h^2)$.
Multiplying by $h$ and exponentiating proves \eqref{tab:hookbound}.
\end{proof}

We apply Lemma~\ref{tab:hooklemma} with $\epsilon=0$ for $144\le n\le528$ and $\epsilon=1/10$ for $529\le n\le960$.
Both choices satisfy $\epsilon\le\Delta$, since $h\ge12$ and $W,q\ge h$.
For each admissible pair $(n,h)$, we verify \eqref{tab:slope} together with
\[
 \big(\mathcal R(q)^{h-r}\mathcal R(q+1)^r\big)^2
 \le \mathcal R(0)^{2h}(n!)^h
      \exp\big(h(Zn-2\epsilon(n-h^2))\big),
\]
which together imply $T_n\le\exp(Zn)$.\leanfn[71]{LiebAll/Cycles/HookCheck.lean}{LiebAll.Cycles.Shape.hookCheck_sound}
On the second range we take $Z=1$, so the exponent simplifies to $h(4n+h^2)/5$.\leanfn[144]{LiebAll/Cycles/LooseHook.lean}{LiebAll.Cycles.Shape.looseCheck_sound}
Exponentiating \eqref{tab:slope} and moving $\exp(s\epsilon)$ to the right reduces both tests to comparisons of integer products after clearing denominators and bounding exponentials from below.
For any nonnegative argument $t$, our certified lower bound on $\exp(t)$ starts from $1+t/2^{52}$ and squares $52$ times, rounding down to multiples of $2^{-112}$ initially and after each squaring, which is valid since $1+z\le\exp(z)$.

\paragraph{Coverage.}
Each admissible pair $(n,h)$ selects a set of rational inputs by exact integer comparisons, using tests on $h^2/n$ where a range is subdivided by scaled height.
The check for $(n,h)$ verifies that $n$ lies in the order interval of the chosen signed calculation and checks \eqref{tab:shortshape} and \eqref{tab:shape} via the inequalities above.
Through order $528$ this loops over $12\le h\le22$,\leanfn[43]{LiebAll/Cycles/ShapeChecks.lean}{LiebAll.Cycles.Shape.shapeCheck_eq_true}
and through order $960$ over $12\le h\le30$.\leanfn[64]{LiebAll/Cycles/LargeChecks.lean}{LiebAll.Cycles.Shape.largeTest_eq_true}
The signed recursion uses $24$ input sets for $144$--$219$ and $77$ for $220$--$528$, all in the $a<2$ regime.\leanfn[27]{LiebAll/Tableau/Finite.lean}{Lieb.Tableau.Machine.estimates_small}\textnormal{\textsuperscript{,}}\leanfn[41]{LiebAll/Tableau/Finite.lean}{Lieb.Tableau.Machine.estimates_mid}
For $529$--$960$ it uses five more sets, one for each interval ending at $575$, $675$, $728$, $850$, and $960$, using the general bound on $P_d$.\leanfn[19]{LiebAll/Tableau/Large.lean}{Lieb.Tableau.Machine.estimates_large}
For example, the first set (for $n=144$) has $a=11/12$, $U_*=143/864$, and $c_-=c_*=0$, hence $B_*=0$.
Its verified targets include $u_2=0$ and $u_3=166\cdot10^{-7}$, matching the exact values for the $12\times12$ square in Section~\ref{tab:marked}.

\subsection{Uniform shape estimates above order 960}\label{tab:uniform}

Above order $960$, we work under the uniform aspect-ratio bound $w\le\omega h$ from Theorem~\ref{rank:width}.
Because $h\le\sqrt n$ and $C_1\ge0$ (as shown above), we may set $G=c_-=0$, $a=\omega$, $A\ge\omega^2$, and $U_*=U$.
To validate the remaining constants in Table~\ref{cycle:tiers}, we show that the three conditions
\begin{equation}\label{tab:tier}
 U\ge\frac16+\frac{\omega^2+\omega+1}{12},\qquad
 27c_*^2\ge4(\omega+1)^2,\qquad
 27\omega\exp(Z-1)\ge(\omega+2)^3
\end{equation}
suffice.

For the second content moment $C_2$, the $h\times h$ square contributes $h^2(h^2-1)/6$.
In each row $i$, the boxes beyond column $h$ contribute at most
\[
 \sum_{b=h+1}^{x_i}(b-i)^2
 \le\sum_{b=h+1}^{x_i}(b-1)^2
 \le\frac{x_i^3-h^3}3
 \le\frac{\omega^2+\omega+1}{3}h^2(x_i-h).
\]
Summing over $i$ and applying $h^2(n-h^2)\le n^2/4$ yields $C_2\le Un^2$.\leanfn[54]{LiebAll/Cycles/SquareMoment.lean}{LiebAll.Cycles.Shape.square_upper}

For $C_1$ and $T_n$, write $P=\sum_i x_i^2$ and $Q=\sum_b(\mu'_b)^2$ for the sums of squares of the row and column lengths of $\mu$.
Summing by rows and columns yields the two identities
\[
 2C_1=P-Q,\qquad 2\sum_{v\in\mu}\operatorname{hook}(v)=P+Q .
\]
Because $h\le x_i\le\omega h$, we have $(x_i-h)(x_i-\omega h)\le0$, and summing over $i$ gives $P\le(\omega+1)hn-\omega h^3$.
Similarly, $h^3\le Q\le hn$, because the first $h$ columns all have height $h$ and no column is taller.
Setting $y=h/\sqrt n$ therefore gives
\[
 \frac{2C_1}{n^{3/2}}\le(\omega+1)(y-y^3),\qquad
 \frac{2\sum_v\operatorname{hook}(v)}{n^{3/2}}
 \le(\omega+2)y-\omega y^3 .
\]
For any positive $a$ and $b$, the function $ay-by^3$ attains its maximum $2\sqrt{a^3/(27b)}$ on $y\ge0$.
Under \eqref{tab:tier}, this bounds $2C_1/n^{3/2}$ by $c_*$ and bounds the square of the average hook length by $n\exp(Z-1)$.
By the arithmetic-geometric mean inequality and $n^n/n!\le\exp(n)$, we obtain
\[
 T_n=\frac{\mathcal H(\mu)^2}{n!}
 \le\frac{(n\exp(Z-1))^n}{n!}\le\exp(Zn),
\]
proving the sufficiency of \eqref{tab:tier}.\leanfn[52]{LiebAll/Cycles/TierShape.lean}{LiebAll.Cycles.Mesh.Tier.Valid.shape}
The signed recursion with the general bound on $P_d$ is run on six further order intervals with successive upper endpoints $1100$, $1295$, $1700$, $2400$, $6399$, and $19999$.\leanfn[98]{LiebAll/Tableau/General.lean}{Lieb.Tableau.Machine.Data.Spec.generalEstimates}
For $n\ge20000$, the second-moment bounds alone suffice even for short supports.

\subsection{Using the mean size of the support}\label{tab:mean}

It remains to combine the growth bounds \eqref{tab:interval} with the short-support estimates \eqref{tab:short}.
Take $J=20$ when \eqref{tab:short} is available, and take $J=0$ with $u_0=1$ otherwise.
Assign each permutation $\pi\in S_{j+1}$ probability $|r_\mu(\pi)|^2/T_{j+1}$.
Under this law, the last letter $j+1$ is fixed with probability $T_j/T_{j+1}$, and by conjugation invariance every letter has the same probability of being fixed.
Thus \eqref{tab:interval} bounds the expected support size of $\pi$ by
\[
 (j+1)\left(1-\frac{T_j}{T_{j+1}}\right)
 \le \delta_j:=\frac{(j+1)\rho_j}{1+\rho_j}.
\]
Multiplying $J+1$ minus this expected support size by $T_{j+1}$, expanding via \eqref{eq:moment}, dropping the nonpositive terms with $i>J$, and applying $U_i\le u_i$ for $i\le J$ gives
\begin{equation}\label{tab:meanineq}
 (J+1-\delta_j)T_{j+1}
 \le\sum_{i=0}^{j+1}(J+1-i)\fall{j+1}i U_i
 \le\sum_{i=0}^{J}(J+1-i)\fall{j+1}i u_i ,
\end{equation}
where the falling factorial is understood to vanish for $i>j+1$.\leanfn[76]{LiebAll/Bounds/Mean.lean}{Lieb.Tableau.moment_le_of_mean}
Whenever $\delta_j<J+1$, \eqref{tab:meanineq} gives an independent upper bound on $T_{j+1}$ directly from the short-support estimates, resetting any losses accumulated during earlier growth steps.

Starting with $\widehat T_0=1$, define $\widehat T_{j+1}$ recursively as the smaller of $(1+\rho_j)\widehat T_j$ and, whenever $\delta_j<J+1$, the right side of \eqref{tab:meanineq} divided by $J+1-\delta_j$.
We may round up each summand in that sum and the result of each step to a fixed precision.
Induction then proves $T_j\le\widehat T_j$ for all $j\le n_0$.\leanfn[111]{LiebAll/Tableau/MomentNat.lean}{Lieb.Tableau.moment_le_nat}
In the implementation, $\rho_j$, $\delta_j$, and the test $\delta_j<J+1$ are evaluated in exact rational arithmetic.

For any support size $1\le\ell\le n$, combining \eqref{eq:moment} with \eqref{tab:shape} yields
\begin{equation}\label{tab:extract}
 U_\ell\le
 \min\left\{
 \frac{\widehat T_j-1}{\fall j\ell},\
 \max_{m\in\{\max(n_0,\ell),\,n_1\}}
          \frac{\exp(Zm)}{\fall m\ell}
 \right\}.
\end{equation}
The first bound is valid for any pivot $\ell\le j\le n_0$.
We start at $j=\ell$ and increment $j$ until either $j=n_0$ or $\delta_j\ge\ell$, since only feasibility of the chosen pivot affects soundness.\leanfn[97]{LiebAll/Tableau/SupportCost.lean}{Lieb.Tableau.supportCost_sound}
The second bound applies whenever $n_1$ is finite.
It follows by substituting $T_n\le\exp(Zn)$ into \eqref{eq:moment}, because the successive ratios $\exp(Z)(m+1-\ell)/(m+1)$ increase with $m$, forcing the maximum of $\exp(Zm)/\fall m\ell$ over the integer interval $[\max(n_0,\ell),n_1]$ to occur at an endpoint.\leanfn[53]{LiebAll/Cycles/Endpoints.lean}{LiebAll.Cycles.hookCost_le_endpoints}
To evaluate this second bound from above for $0\le t=Zm<2^{30}$, we start with $(1-t/2^{30})^{-1}\ge\exp(t/2^{30})$ and square $30$ times, rounding up in units of $10^{-12}$ throughout.\leanfn[49]{LiebAll/Cycles/UpperExp.lean}{LiebAll.Cycles.upperExp_ge}

Whenever one of the two options in \eqref{tab:extract} is unavailable, we simply omit it.
This handles supports $\ell>n_0$ inside a finite order interval and allows us to use the first option alone when there is no upper bound $n_1$ on $n$.
To bound the coefficients $c_k$ in \eqref{eq:poly}, we use \eqref{tab:short} directly for the short supports $\ell\le J$ and combine \eqref{tab:extract} with Lemma~\ref{lem:moment} for all larger supports.

\section{Comparing the cycle sum with the permanent}\label{sec:comparison}

We now compare the polynomial in \eqref{eq:poly} with the exponential lower bound \eqref{eq:lower} uniformly for all $x\ge0$.
Write $(\beta,\delta)$ for any one of the four parameter pairs in \eqref{eq:envelope}, corresponding to the line $\beta x-\delta m$, and write $\alpha=\num{0.0559698}$ for the smallest slope.

\begin{proposition}\label{cycle:result}\thmleanfn{\leanfn[72]{LiebAll/Cycles/Finite.lean}{LiebAll.Cycles.Bands.immanant_le}\textnormal{\textsuperscript{,}}\leanfn[67]{LiebAll/Cycles/MediumProof.lean}{LiebAll.Cycles.Bands.immanant_le_medium}\textnormal{\textsuperscript{,}}\leanfn[25]{LiebAll/Cycles/Infinite.lean}{LiebAll.Cycles.Mesh.immanant_le_infinite}}
Suppose $\mu\vdash n$ has $h\ge12$ rows, all of length at least $h$, and satisfies the width bound of Theorem~\ref{rank:width}.
Then, for every $x\ge0$, the coefficients in \eqref{eq:poly} satisfy
\[
 1+\sum_{k=1}^{\lfloor n/2\rfloor} c_k\frac{x^k}{k!}\le \exp(E_n(x)).
\]
\end{proposition}

Two indices enter the cycle sum, namely the number $k$ of cycles and the size $\ell$ of their support.
For smaller supports ($\ell\le L$), we keep the dependence on $k$ and compare a finite-degree polynomial in $x$ directly with the exponential.
For larger supports ($\ell>L$), we choose a single line of \eqref{eq:envelope} for all cycle counts $k$ at a given $\ell$, which lets us sum over $k$ immediately into an exponential.
Allowing the chosen line to vary with $\ell$ is crucial when there is no upper bound on $n$.

More precisely, for $k\ge1$, put
\[
 a_{\ell k}= k!R_n(k)M^{\ell-2k}b_{\ell,k},
 \qquad c_k^{\le L}=\sum_{\ell\le L} a_{\ell k},
\]
taking $a_{\ell k}=0$ unless $2k\le\ell\le n$.
Table~\ref{cycle:cutoffs} lists the support cutoff $L$ and the fraction $\eta$ of $\exp(E_n(x))-1$ allocated to the sum through support $L$.

\begin{table}
\centering
\begin{tabular}{@{}lcccl@{}}
\toprule
Orders & $L$ & $\eta$ & Degree through $L$ & Comparison through $L$\\
\midrule
$144$--$219$ & $m$ & $1$ & $\lfloor m/2\rfloor$ & Polynomial on a grid\\
$220$--$960$ & $140$ & $19/20$ & $70$ & Polynomial on a grid\\
$961$--$1700$ & $220$ & $19/20$ & $110$ & Polynomial on a grid\\
$1701$ and up & $220$ & $19/20$ & $110$ & Coefficient by coefficient\\
\bottomrule
\end{tabular}
\caption{Support cutoffs and comparison methods by order.
For each bounded interval of orders, $m$ denotes its upper endpoint.}
\label{cycle:cutoffs}
\end{table}

Subtracting $1$ is essential here, because both sides of Proposition~\ref{cycle:result} equal $1$ at $x=0$, so only the positive-degree terms may be split between $\ell\le L$ and $\ell>L$.

\subsection{Computing the coefficients through the cutoff}

We use the short-support estimates \eqref{tab:short} through $J=20$, except for $n\ge20000$ where we take $J=0$ and $s_k=0$.
For $\ell>J$, write $e_\ell$ for an upper bound on $U_\ell$.
Through order $960$, we obtain $e_\ell$ from \eqref{tab:extract} (including the hook alternative) and take common upper bounds $s_k$ and $e_\ell$ across all smaller order-and-height cells within each interval ending at $m$, where a cell ending below $\ell$ imposes no constraint on $e_\ell$.
For $n\ge961$, we need $e_\ell$ only through $\ell=220$, using the uniform shape constants in Table~\ref{cycle:tiers}.

\begin{table}
\centering
\begin{tabular}{@{}lS[table-format=1.3]*{3}{S[table-format=1.2]}r@{}}
\toprule
Orders & {$\omega$} & {$U$} & {$c_*$} & {$Z$} & Intervals for $\ell/n$\\
\midrule
$961$--$1295$   & 2.50  & 0.98 & 1.35 & 1.31 & $37$\\
$1296$--$2400$  & 2.68  & 1.08 & 1.42 & 1.35 & $31$\\
$2401$--$6399$  & 3.08  & 1.30 & 1.58 & 1.46 & $26$\\
$6400$ and up   & 4.076 & 1.98 & 1.96 & 1.72 & $18$\\
\bottomrule
\end{tabular}
\caption{Bounds for orders above $960$.
We use $w\le\omega h$, $A=\omega^2$, $C_2\le Un^2$, $0\le 2C_1\le c_*n^{3/2}$, $G=0$, and $T_n\le\exp(Zn)$.
The last column counts the intervals covering $1/200\le\ell/n\le1$ used below.}
\label{cycle:tiers}
\end{table}

To extract $e_\ell$ for orders above $960$, we subdivide the four rows of Table~\ref{cycle:tiers} at $1100$, $1700$, and $19999$, giving the seven lower endpoints $n_0$,
\[
 961,\ 1101,\ 1296,\ 1701,\ 2401,\ 6400,\ 20000.
\]
We propagate moments only up to $n_0$ using $n_0$ in \eqref{tab:interval} (since $G=0$, the upper order drops out of the growth rate) and apply the pivot option of \eqref{tab:extract} without the hook alternative.
The moment calculation rounds up in units of $10^{-6}$ above order $960$, and in units of $10^{-12}$ through order $960$.\leanfn[60]{LiebAll/Cycles/Cell.lean}{LiebAll.Cycles.Bands.Cell.check}\textnormal{\textsuperscript{,}}\leanfn[82]{LiebAll/Cycles/FrontMass.lean}{LiebAll.Cycles.Mesh.FrontData.extracted}

Set $R(k)=R_m(k)$ on a bounded interval ending at $m$ and $R(k)=1$ on the unbounded range, so that $R_n(k)\le R(k)$ by comparing the factors $1-i/\lfloor n/2\rfloor$ for $0\le i<k\le\lfloor n/2\rfloor$.
By Lemma~\ref{lem:moment}, it suffices to exhibit numbers $p_k$ satisfying
\begin{equation}\label{cycle:coeff}
 s_k+R(k)\!\!\sum_{\substack{J<\ell\le L\\2k\le\ell}}
    k!M^{\ell-2k}\sqrt{\frac{D_{\ell,k}e_\ell}{\ell!}}
 \ \le\ \eta p_k
 \qquad (1\le k\le\lfloor L/2\rfloor),
\end{equation}
where $s_k=0$ for $2k>J$, since this implies $c_k^{\le L}\le\eta p_k$.
For $n\ge1701$, the check verifies \eqref{cycle:coeff} directly with $p_k=\alpha^k$, and summing the exponential series $\exp(\alpha x)-1$ yields the required bound through support $L$.

For $n\le1700$, we supply rational targets $p_k$ and verify both \eqref{cycle:coeff} and the polynomial inequality
\begin{equation}\label{cycle:poly}
 P(x)=1+\sum_{k=1}^{\lfloor L/2\rfloor}p_k\frac{x^k}{k!}
 \le \exp(E_m(x)).
\end{equation}
Since $E_m\le E_n$, \eqref{cycle:poly} bounds the positive-degree sum through support $L$ by $\eta(\exp(E_n(x))-1)$.
Table~\ref{cycle:grids} lists the order intervals and grids used for \eqref{cycle:poly}.
For example, the first interval ($144$--$171$, which includes the $12\times12$ square at $n=144$) has its first three short-support bounds equal to $\num{0.023}$, $\num{0.000620}$, and $\num{0.0000232}$, with $e_{21}=173\cdot10^{-32}$, and its first three targets $p_k$ equal to $\num{0.025}$, $\num{0.00067}$, and $\num{0.000029}$.\leanfn[23]{LiebAll/Cycles/Targets.lean}{LiebAll.Cycles.Bands.targets171}\textnormal{\textsuperscript{,}}\leanfn[39]{LiebAll/Cycles/Bands.lean}{LiebAll.Cycles.Bands.to171}

To verify \eqref{cycle:coeff} in integer arithmetic, we first generate the derangement counts $D_{\ell,k}$.
Distinguishing whether the last letter lies in a cycle of length at least $3$ or in a transposition gives
\begin{equation}\label{cycle:count}
 D_{\ell+2,k+1}=(\ell+1)(D_{\ell+1,k+1}+D_{\ell,k}),
\end{equation}
starting from $D_{0,0}=1$ with zeros at impossible indices, because the first term inserts the last letter after any of the $\ell+1$ existing letters while the second chooses its transposition partner.
Storing the rescaled integers $W_{\ell k}=8^{\ell-2k}(k!)^2 D_{\ell,k}$ gives the recurrence
\[
 W_{\ell+2,k+1}=(\ell+1)\big(8 W_{\ell+1,k+1}+(k+1)^2 W_{\ell,k}\big).
\]
With scale $S=10^{132}$ through order $960$ and $S=10^{146}$ above order $960$, set
\[
 b_k'=\left\lceil S R(k)(128/225)^k\right\rceil.
\]
Since $M^2/8=225/128$, multiplying each summand of \eqref{cycle:coeff} (including $R(k)$) by $S$ bounds it above by
\[
 \sqrt{W_{\ell k}(b_k')^2(225/128)^\ell e_\ell/\ell!}.
\]
We sum integer upper bounds on these square roots, add $(S/10^{132})\lceil 10^{132}s_k\rceil$, and compare the total against $S\eta p_k$ by cross multiplication.\leanfn[62]{LiebAll/Cycles/Weights.lean}{LiebAll.Cycles.weight_spec}\textnormal{\textsuperscript{,}}\leanfn[83]{LiebAll/Cycles/SupportProof.lean}{LiebAll.Cycles.Bands.accepts_sound}\textnormal{\textsuperscript{,}}\leanfn[60]{LiebAll/Cycles/FrontProof.lean}{LiebAll.Cycles.Mesh.Checked.front_le}

In the formalization, these numerical tables store pairs $(v,b)$ representing $v/10^b$ for $s_k$ (starting at $k=1$) and $e_\ell$ (starting at $\ell=J+1$), and representing $Sp_k=v\cdot10^b$ for polynomial target lists (starting at $k=1$).
Through order $219$, these lists appear in \texttt{Targets} and \texttt{Bands}.
From $220$ through $960$, they are grouped in files \texttt{Orders} indexed by the upper endpoint $m$, and from $961$ onward in files \texttt{Front} indexed by the lower endpoint $n_0$.\leanfn[16]{LiebAll/Cycles/Orders271.lean}{LiebAll.Cycles.Bands.targets271}\textnormal{\textsuperscript{,}}\leanfn[21]{LiebAll/Cycles/Front961.lean}{LiebAll.Cycles.Mesh.targets961}

To compute integer upper bounds on square roots of a rational radicand $z\ge0$, put $v=\lfloor z\rfloor$.
For any positive integer $y$, the arithmetic-geometric mean inequality shows that the update
\[
 y\longmapsto \left\lfloor\frac{\lfloor v/y\rfloor+y+2}{2}\right\rfloor
\]
returns an integer strictly exceeding $\sqrt v$, whose square is therefore at least $v+1>z$.
The implementation runs three steps starting from a power-of-two seed obtained by doubling the largest $2^a$ with $0\le a\le511$ and $2^{2a}\le v$, using seed $2$ when $v=0$.\leanfn[129]{LiebAll/Cycles/Fast.lean}{LiebAll.Cycles.rootUp_le_rootBound}

\subsection{From finitely many points to the half-line}

We verify \eqref{cycle:poly} on $[0,\infty)$ using only the nonnegativity of the coefficients $p_k$.
First, check $P(u_0)\le 1+\alpha u_0$ at an initial point $u_0>0$.
Because $P(0)=1$ and $P$ is convex on $[0,\infty)$, this gives $P(x)\le1+\alpha x\le\exp(\alpha x)$ on $[0,u_0]$.
On each subsequent grid interval $[u,v]$, pick one of the four lines $(\beta,\delta)$ and verify
\begin{equation}\label{cycle:slack}
 P(z)\le\exp\left(\beta z-\delta m-\frac{\beta(v-u)^2}{8u}\right)
 \qquad (z=u,v).
\end{equation}
To see why this slack suffices throughout $[u,v]$, write any $x\in[u,v]$ as $x=u^{1-\theta}v^\theta$ with $0\le\theta\le1$.
Because $P$ has nonnegative coefficients, H\"older's inequality yields $P(x)\le P(u)^{1-\theta}P(v)^\theta$.
Meanwhile, expanding $t\mapsto u^{1-\theta}t^\theta$ at $t=u$ and bounding its second derivative below by $-\theta(1-\theta)/u$ for $t\ge u$ gives
\[
  (1-\theta)u+\theta v-x
  \le\frac{\theta(1-\theta)}{2u}(v-u)^2
  \le\frac{(v-u)^2}{8u}.
\]
Thus \eqref{cycle:slack} implies $P(x)\le\exp(\beta x-\delta m)$ on all of $[u,v]$.
Finally, at the rightmost grid point $u$, we verify $P(u)\le\exp(\num{0.14}u-\num{0.052}m)$ and $\num{0.14}u\ge\deg P$, which makes every term $x^k\exp(-\num{0.14}x)$ nonincreasing for $x\ge u$.\leanfn[157]{LiebAll/Cycles/Schedule.lean}{LiebAll.Cycles.verify_sound}

\begin{table}
\centering
\small
\begin{tabular}{@{}rrllll@{}}
\toprule
$m$ & $u_0$ & $\alpha$ & $\num{0.10}$ & $\num{0.12}$ & $\num{0.14}$\\
\midrule
171 & 35 & 64 & & 74,\,100,\,156,\,281 & 526,\,800\\
203 & 33 & 71 & 79,\,83 & 97,\,140,\,249,\,488 & 800\\
219 & 38 & 87 & 151 & 306,\,683 & 800\\
271 & 42 & 93,\,104 & 114 & 152,\,270,\,578 & 800\\
323 & 46 & 107,\,124 & 129,\,156 & 261,\,570 & 800\\
400 & 54 & 127,\,155 & 186 & 317,\,723 & 800\\
440 & 54 & 135,\,175 & 242 & 486 & 800\\
528 & 54 & 142,\,194,\,205 & 235 & 389,\,800 & \\
575 & 54 & 157,\,247 & & 419,\,800 & \\
675 & 54 & 165,\,276 & 439 & 800 & \\
728 & 54 & 176,\,386 & & 800 & \\
850 & 54 & 176,\,397 & & 799 & 800\\
960 & 54 & 179,\,480 & & 800 & \\
1100 & 51 & 156,\,307,\,411,\,435 & 562 & 1072 & 2095,\,2400\\
1295 & 54 & 168,\,417,\,679 & & 1423 & 2400\\
1700 & 54 & 170,\,448,\,770 & & 1427 & 2400\\
\bottomrule
\end{tabular}
\caption{Grids for \eqref{cycle:poly}.
Each row covers orders from one above the preceding $m$ through the displayed $m$, beginning at $144$.
Read from left to right after $u_0$.
Each entry gives the next right endpoint $v$, under the slope used on that interval.
The last ray always uses slope $\num{0.14}$.}
\label{cycle:grids}
\end{table}

At any integer $x$, we evaluate an upper bound on $SP(x)$ via Horner's rule by initializing $y=0$, setting $p_0=1$, and updating $y\mapsto Sp_k+\lceil xy/(k+1)\rceil$ for $k=\lfloor L/2\rfloor,\ldots,0$.
For example, in the first row of Table~\ref{cycle:grids}, $P(35)<\num{2.929}<1+35\alpha$ and $P(64)<\num{29.342}$, and both endpoints of $[35,64]$ use the slack $\alpha\cdot29^2/(8\cdot35)$ even though the next interval switches to slope $\num{0.12}$.

We check the exponential inequalities by directed rounding.
For a lower bound on $\exp(z)$ ($z\ge0$), we round $1+z/2^{52}$ down to a multiple of $2^{-112}$ and square $52$ times, rounding down at each step.
For an upper bound ($0\le z<2^{30}$), we start from $(1-z/2^{30})^{-1}$ and square $30$ times, rounding up initially and after each step to a specified unit.
The elementary bounds $1+t\le\exp(t)$ and $1-t\le\exp(-t)$ validate the starting values.
In particular, \eqref{cycle:slack} is verified by comparing the Horner upper bound on $P(z)$ with the certified lower bound on the exponential.\leanfn[78]{LiebAll/Cycles/Checker.lean}{LiebAll.Cycles.lower_le}\textnormal{\textsuperscript{,}}\leanfn[49]{LiebAll/Cycles/UpperExp.lean}{LiebAll.Cycles.upperExp_ge}
Since $L=m$ and $\eta=1$ for $144\le n\le219$, this completes the proof of Proposition~\ref{cycle:result} through order $219$.

\subsection{Summing over all cycle counts at a given support}

Suppose $m\ge n\ge220$.
For each of the four lines $(\beta,\delta)$ in \eqref{eq:envelope}, we claim that
\begin{equation}\label{cycle:charge}
 \exp(-\delta m)\big(\exp(\beta x)-1\big)
 \le \frac{101}{100}\big(\exp(E_m(x))-1\big)
 \qquad (x\ge0).
\end{equation}
Indeed, at $t=84$ we have $\exp(\alpha t)\ge101$ and $\beta t-\delta m\le\alpha t$ for all four pairs.
For $x\ge t$, this gives $\exp(E_m(x))\ge101$, so the left side of \eqref{cycle:charge} is at most $\exp(E_m(x))\le(101/100)(\exp(E_m(x))-1)$.
For $0<x\le t$, the ratio
\[
 \frac{\exp(\beta x)-1}{\exp(\alpha x)-1}
\]
is nondecreasing in $x$, being the secant slope of the convex function $y\mapsto y^{\beta/\alpha}$ from $1$ to $\exp(\alpha x)$, so multiplying by $\exp(-\delta m)$ bounds the ratio by $\exp(\alpha t)/(\exp(\alpha t)-1)\le101/100$.
At $x=0$, both sides of \eqref{cycle:charge} vanish.\leanfn[97]{LiebAll/Cycles/Charge.lean}{LiebAll.Cycles.Line.charge}

Consequently, if for every support size $\ell>L$ we can choose a line $(\beta,\delta)$ and a weight $\lambda_\ell\ge0$ satisfying
\begin{equation}\label{cycle:single}
 a_{\ell k}\le \lambda_\ell\exp(-\delta m)\beta^k
 \quad\text{for all }k\ge1,
 \qquad \sum_{\ell>L}\lambda_\ell\le\frac5{101},
\end{equation}
then the supports $\ell>L$ contribute at most $(\exp(E_m(x))-1)/20$ in total.
This follows by multiplying by $x^k/k!$, summing over $k\ge1$, applying \eqref{cycle:charge}, and then summing over $\ell>L$.

To establish the first bound in \eqref{cycle:single}, set $d_m=\lfloor m/2\rfloor$ and define
\[
 V_{\ell k}=\frac{D_{\ell,k}}{\ell!}
 \left(\frac{k!R_m(k)M^\ell}{(\beta M^2)^k}\right)^2,
 \qquad
 P_m(k)=\frac{(k+1)(d_m-k)_+}{d_m}.
\]
For $n\le m$, Lemma~\ref{lem:moment} gives $a_{\ell k}^2\le\beta^{2k}U_\ell V_{\ell k}$.
Here $V_{00}=1$, impossible indices vanish, and substituting \eqref{cycle:count} gives the recurrence
\begin{equation}\label{cycle:tilt}
 V_{i+2,k+1}=
 \frac{(i+1)M^2 V_{i+1,k+1}+\beta^{-2}P_m(k)^2 V_{i,k}}{i+2}.
\end{equation}
The factor $P_m(k)$ is the ratio $(k+1)!R_m(k+1)/(k!R_m(k))$, which carries the disjoint-edge saving.

\paragraph{Orders $220$ through $960$.}
Take $m$ from Table~\ref{cycle:grids} and fix the steepest line $(\beta,\delta)=(\num{0.14},\num{0.052})$.
For $2k\le i$, set $j=\lfloor(i+2)/2\rfloor$ and bound $P_m(k)$ above by
\[
 Q_i=\frac1{d_m}
 \begin{cases}
 j(d_m+1-j),& 2j\le d_m+1,\\
 (d_m+1)^2/4,&2j>d_m+1,
 \end{cases}
\]
which is the maximum of $y(d_m+1-y)/d_m$ over $0\le y\le j$.
Initializing $S_0=1$ and $S_1=0$, define integers $S_i$ recursively by
\[
 S_{i+2}=\left\lceil\frac{(i+1)M^2 S_{i+1}+\beta^{-2}Q_i^2 S_i}{i+2}\right\rceil.
\]
Induction on \eqref{cycle:tilt} yields $V_{\ell k}\le S_\ell$ for every $k$.\leanfn[97]{LiebAll/Cycles/Scalar.lean}{LiebAll.Cycles.Bands.normalized_le_scalar}
It therefore remains to check
\begin{equation}\label{cycle:finite-tail}
 101\exp(\num{0.052}m)\sum_{\ell=141}^m\sqrt{S_\ell e_\ell}\le 5
\end{equation}
for each of the ten values of $m$ covering orders $220$ through $960$.
The square roots and exponential are bounded from above as before, with unit $10^{-40}$.
For example, at $m=960$ the computed upper bound on the left side of \eqref{cycle:finite-tail} is below $\num{0.151}$.
Setting $\lambda_\ell=\exp(\num{0.052}m)\sqrt{S_\ell e_\ell}$ verifies \eqref{cycle:single} and completes the comparison for orders $220$ through $960$.\leanfn[97]{LiebAll/Cycles/TailCost.lean}{LiebAll.Cycles.Bands.tailCheck_sound}

\subsection{Geometric bound for supports above 220}

It remains to handle $n\ge961$ and $220<\ell\le n$.
Here we set $m=n$ in \eqref{cycle:single}, even when the polynomial check for $\ell\le220$ used a larger upper endpoint $m$.
We will show that for every $\ell>220$, some line $(\beta,\delta)$ satisfies
\begin{equation}\label{cycle:geometric}
 a_{\ell k}\le \left(\frac{30}{31}\right)^\ell
                    \exp(-\delta n)\beta^k
 \quad\text{for every } k\ge1.
\end{equation}
Because $\sum_{\ell=221}^\infty(30/31)^\ell=31(30/31)^{221}<5/101$, this implies \eqref{cycle:single}.
To handle arbitrarily large $n$, we design a verification whose number of arithmetic operations is independent of $n$.

Fix a scaled-support interval $0<p\le t=\ell/n\le q\le1$ and a positive integer $N\le n$.
Because $\ell\ge220$, we may take $N$ as large as $\lfloor220/q\rfloor$ even when the lower endpoint of the order interval is smaller.
We separate the character and cycle contributions as
\[
 \frac{a_{\ell k}^2}{\beta^{2k}}\le
 (U_\ell n^\ell)Y_{\ell k},\qquad
 Y_{ik}=\frac{V_{ik}}{n^i},
\]
where the factor $n^\ell$ cancels the powers of $n$ coming from extracting a support by a falling factorial.

Both factors are controlled using the following product comparison on an arbitrary mesh size $r$.
For positive integers $b,r$ and nonnegative numbers $f_i,F_j$, if $f_i\le F_j$ whenever $0\le i<b$, $0\le j<r$, and $ir<(j+1)b$, then
\begin{equation}\label{cycle:mesh}
 \left(\prod_{i=0}^{b-1} f_i\right)^r
 \le\left(\prod_{j=0}^{r-1} F_j\right)^b .
\end{equation}
Indeed, applying the hypothesis to $i=\lfloor v/r\rfloor$ and $j=\lfloor v/b\rfloor$ for $0\le v<br$ and multiplying over all $v$ proves \eqref{cycle:mesh}, as well as the reverse version with all inequalities reversed.\leanfn[40]{LiebAll/Cycles/Mesh.lean}{LiebAll.Cycles.Mesh.compare}
In particular, $r$ need not divide $b$.

\paragraph{The cycle factor.}
Dividing \eqref{cycle:tilt} by $n^{i+2}$, the coefficient of $Y_{i+1,k+1}$ is at most $a=M^2/N$, and the coefficient of $Y_{ik}$ is
\[
 \frac{P_n(k)^2}{(i+2)\beta^2 n^2}.
\]
For $2k\le i$ and $d=\lfloor n/2\rfloor$, we claim that
\[
 \frac{4P_n(k)^2}{(i+2)n}
 \le\min\left\{\frac{i+2}{n},\frac3{20}\right\}.
\]
The first bound follows from $P_n(k)\le k+1\le(i+2)/2$.
For the second, set $y=k+1$ and note that the left side is at most $2y(d+1-y)_+^2/(nd^2)$.
Because $z(1-z)^2\le4/27$ on $[0,1]$ and $d\ge480$, this is at most $(4/27)(1+1/d)^3\le3/20$.\leanfn[67]{LiebAll/Cycles/Tilt.lean}{LiebAll.Cycles.Mesh.pair_le_global}
This is where the disjoint-edge saving keeps the recurrence under control even when $\ell$ is proportional to $n$.

For each $0\le j<r$, choose $F_j\ge0$ satisfying
\begin{equation}\label{cycle:root}
 F_j^2\ge a F_j+B_j,\qquad
 B_j=\frac{\min\{q(j+1)/r+2/N,\,3/20\}}{4\beta^2 N}.
\end{equation}
Whenever $ir<(j+1)\ell$, the coefficient of $Y_{ik}$ above is at most $B_j$ for every $2k\le i$.
For $0\le i<\ell$, define $f_i=\min\{F_j:0\le j<r,\ ir<(j+1)\ell\}$, which is nondecreasing in $i$ because the index set shrinks as $i$ grows.
We prove $Y_{ik}\le\prod_{v<i}f_v$ for all $i\le\ell$ by induction on $i$.
The base cases $i=0,1$ hold from the initial conditions, and impossible indices vanish.
For the step to $i+2$, let $j$ attain the minimum in $f_i$.
By \eqref{cycle:tilt}, the induction hypothesis, \eqref{cycle:root}, and $f_i\le f_{i+1}$,
\[
 Y_{i+2,k+1}\le
 (a f_i+B_j)\prod_{v<i} f_v
 \le f_i f_{i+1}\prod_{v<i}f_v.
\]
Applying \eqref{cycle:mesh} to the product of $f_v$ yields
\begin{equation}\label{cycle:rootproduct}
 Y_{\ell k}^r\le\left(\prod_{j=0}^{r-1}F_j\right)^\ell,
\end{equation}
with the same upper bound for every $k$.\leanfn[116]{LiebAll/Cycles/RootProduct.lean}{LiebAll.Cycles.Mesh.tilted_product}

\paragraph{The character factor.}
We next seek $D>0$ and $\gamma\ge0$ such that
\begin{equation}\label{cycle:character}
 (U_\ell n^\ell)^r D^\ell\le \exp(\gamma\ell r).
\end{equation}
First choose a fraction $s$ with $q<s\le1$ and put $b=\lceil sn\rceil$.
Whenever $ir<(j+1)\ell$, we have $(b-i)/n\ge s-q(j+1)/r$, so the reverse form of \eqref{cycle:mesh} gives
\[
 \left(\frac{\fall{b}{\ell}}{n^\ell}\right)^r\ge D^\ell,\qquad
 D=\prod_{j=0}^{r-1}\left(s-\frac{q(j+1)}r\right).
\]
By \eqref{eq:moment}, it therefore suffices to bound $T_b\le\exp(\gamma\ell)$.

When $s<1$, we use the growth rate $\rho$ of \eqref{tab:rate} with $A$ and $U$ from Table~\ref{cycle:tiers}.
For $0\le j<r$, set
\[
 K_j=\left\lceil\frac{(sN+1)(j+1)}r\right\rceil,\qquad
 g_j=1+\rho\left(A,U-\frac16+\frac1{6N},\frac{K_j}{N}\right),
\]
checking $sN+1\le N-1$ so that every $K_j<N$.
Whenever $ir<(j+1)b$, we have $i/n\le(s+1/N)(j+1)/r\le K_j/N$, so monotonicity of the three branches of $\rho$ gives $T_{i+1}\le g_j T_i$.
Applying \eqref{cycle:mesh} to these growth factors yields $T_b^r\le(\prod_j g_j)^b$.
Thus it suffices to check
\begin{equation}\label{cycle:step}
 \prod_{j=0}^{r-1}g_j\le\exp(gr),
 \qquad\text{and take}\qquad
 \gamma=g\left(\frac{s}{p}+\frac1{220}\right),
\end{equation}
since $b\le sn+1\le(s/p+1/220)\ell$.\leanfn[50]{LiebAll/Cycles/Growth.lean}{LiebAll.Cycles.Mesh.growth_interval}

When $s=1$, we use $T_n\le\exp(Zn)$ directly and take $\gamma=Z/p$.
Finally, when $q=1$ (where the last factor of $D$ would vanish for $s=1$), we use a third option with $D=1$ and $\gamma=(Z+1)/p$.
Indeed,
\[
 \frac{n^\ell}{\fall{n}{\ell}}=\frac{n^\ell(n-\ell)!}{n!}
 \le\frac{n^n}{n!}\le\exp(n)
\]
by the exponential series, and combining this with $T_n\le\exp(Zn)$ in \eqref{eq:moment} gives \eqref{cycle:character}.\leanfn[105]{LiebAll/Cycles/Growth.lean}{LiebAll.Cycles.Mesh.final_interval}

\paragraph{Combining the two factors.}
On each interval, the final numerical inequality to check is
\begin{equation}\label{cycle:payment}
 \left(\prod_{j=0}^{r-1}F_j\right)
 \exp\left(\left(\gamma+\frac1{15}+\frac{2\delta}{p}\right)r\right)\le D .
\end{equation}
Multiplying \eqref{cycle:rootproduct} and \eqref{cycle:character}, applying \eqref{cycle:payment}, and using $\ell/p\ge n$ gives
\[
 (U_\ell n^\ell) Y_{\ell k}
 \le\exp\left(-\frac{\ell}{15}-\frac{2\delta\ell}{p}\right)
 \le\exp\left(-\frac{\ell}{15}-2\delta n\right).
\]
Taking square roots and using $\exp(1/30)\ge31/30$ establishes \eqref{cycle:geometric}.\leanfn[71]{LiebAll/Cycles/Budget.lean}{LiebAll.Cycles.Mesh.paid_of_interval}

\subsection{Verifying the support intervals}

For $1/200\le t\le1$, we set $r=40$.
Each of the four order rows in Table~\ref{cycle:tiers} comes with a list of tuples $(p,q,N,r,s,g,\beta)$, with $\delta$ determined by $\beta$, $p,q,s$ encoded in thousandths, $g$ encoded in millionths, and the value $s=2$ denoting the third option above.
Alongside the inequalities of the previous subsection, the verifier checks that the intervals $[p,q]$ cover $[1/200,1]$ without gaps, and that either $N$ is at most the lower order endpoint of the row or $Nq\le220$.\leanfn[95]{LiebAll/Cycles/StripsSound.lean}{LiebAll.Cycles.Mesh.check_sound}

To construct valid values $F_j$ for \eqref{cycle:root}, put $K=10^{12}$, $u=\lceil Ka\rceil$, and $v_j=\lceil K^2B_j\rceil$, and set
\[
 F_j=\frac1K\left\lceil\frac{u+\sqrt{u^2+4v_j}}2\right\rceil,
\]
replacing the square root by its integer upper bound to round up the larger root of the quadratic.
We verify \eqref{cycle:step} with the lower exponential bound and \eqref{cycle:payment} with the upper exponential bound in units of $2^{-112}$, while all remaining products and comparisons are exact rational arithmetic.

For example, the first interval of the first row uses
\[
 (p,q,N,r,s,g,\beta)=(\num{0.005},\num{0.022},10000,40,\num{0.035},\num{0.109959},\alpha).
\]
Here $\num{0.022}n\ge220$ forces $n\ge10000$.
The product in \eqref{cycle:step} is below $\num{81.314}$, whereas the certified lower bound on $\exp(40g)$ exceeds $\num{81.317}$.
With $\gamma=\num{0.109959}(7+1/220)$, the computed upper bound on the left side of \eqref{cycle:payment} divided by $D$ is less than $\num{0.081}$.
The four interval lists and their complete verifications are contained in the formalization.\leanfn[57]{LiebAll/Cycles/Mesh961.lean}{LiebAll.Cycles.Mesh.checked961}\textnormal{\textsuperscript{,}}\leanfn[51]{LiebAll/Cycles/Mesh1296.lean}{LiebAll.Cycles.Mesh.checked1296}\textnormal{\textsuperscript{,}}\leanfn[46]{LiebAll/Cycles/Mesh2401.lean}{LiebAll.Cycles.Mesh.checked2401}\textnormal{\textsuperscript{,}}\leanfn[38]{LiebAll/Cycles/Mesh6400.lean}{LiebAll.Cycles.Mesh.checked6400}

\paragraph{Supports with $t\le1/200$.}
No interval with a fixed positive lower endpoint $p$ can cover $t=\ell/n\to0$ as $n\to\infty$, so we treat $t\le1/200$ analytically.
Take $p=q=t$, $N=n$, $r=1$, $(\beta,\delta)=(\alpha,0)$, and extract from $b=3\ell$, giving $D=2t$.
Because $A\le17$ across all rows of Table~\ref{cycle:tiers} and $i/n\le3/200$ for all $i<b$, the first branch of \eqref{tab:rate} bounds every moment growth factor by $1+\frac{17(3/200)}{(1-3/200)^2}\le\num{1.3}$.
Hence $T_{3\ell}\le\num{1.3}^{3\ell}\le\exp(\ell)$, so we may take $\gamma=1$.
For \eqref{cycle:root}, take $F_0=2t/3$.
Dividing \eqref{cycle:root} by $t^2$ and using $nt=\ell$, this holds provided $\frac{2M^2}{3\ell}+\frac{1+2/\ell}{4\alpha^2\ell}\le\frac49$, which holds at $\ell=220$ and decreases on the left for all $\ell\ge220$.
Finally, $(2t/3)\exp(1+1/15)\le2t$, verifying \eqref{cycle:payment}.\leanfn[63]{LiebAll/Cycles/Tiny.lean}{LiebAll.Cycles.Mesh.paid_tiny}

This establishes \eqref{cycle:geometric} in the remaining range.
Summing the bounds for supports up to $220$ and above $220$ proves Proposition~\ref{cycle:result} for all $n\ge961$, completing its proof.\leanfn[65]{LiebAll/Cycles/MeshTail.lean}{LiebAll.Cycles.Mesh.immanant_le_of_front}
Combining \eqref{eq:poly} and \eqref{eq:lower} at $m=n$ now gives
\[
 I_\mu(B)\le\exp(H+E_n(x))\le\per(B).
\]
The formalization organizes these comparisons into three order ranges, namely $144$ through $528$, $529$ through $960$, and $961$ onward.
All three ranges use the same weights and the same four lines.\leanfn[19]{LiebAll/Assembly/Small.lean}{Lieb.AllOrders.small_comparison}\textnormal{\textsuperscript{,}}\leanfn[37]{LiebAll/Assembly/Permanent.lean}{Lieb.AllOrders.large_comparison}\textnormal{\textsuperscript{,}}\leanfn[20]{LiebAll/Assembly/Infinite.lean}{Lieb.AllOrders.infinite_comparison}

This contradicts the strict inequality $I_\mu(B)>\per(B)$ of Section~\ref{sec:reduction} and proves Theorem~\ref{thm:main}.\leanfn[21]{LiebAll/Assembly/Finish.lean}{Lieb.AllOrders.finish}\textnormal{\textsuperscript{,}}\leanfn[19]{LiebAll/Assembly/Dominance.lean}{Lieb.AllOrders.dominance}

\clearpage

\section{Orchestrator's notes}
\label{sec:orch}

\noindent
Dmitriy Kunisky

\noindent
December 14, 2026

\vspace{1em}

\noindent
The proof in this document was found by a custom lightweight harness coordinating small swarms of a mix of large language model agents (just ``agents'' or ``AI agents'' below for short) from Anthropic, OpenAI, and Google.
This document itself, aside from this section, was written by additional agents from the contents of the memory system of that harness.
Agents also produced the Lean formalization of the main result included in the accompanying GitHub repository.
I have checked that the main Lean statement indeed expresses Theorem~\ref{thm:main}, a simple task in this case.
Nearly all mathematical insights involved were generated by agents, and I do not take any form of personal ``credit'' for the mathematical findings or ``responsibility'' for their correctness (whatever these notions might mean to the reader).
My confidence in the correctness of the results rests entirely on the Lean formalization and my verification of the Lean statement of the main result.

Eventually, I plan to write separately and in more detail about this agent system and some broader findings on using agents for mathematical research in this project and others.
For now, my goal in this section is to share some of the basic architectural choices of this system, statistics about its application to this problem, and the guidance I gave it.
Before that, since this is the first time I have included such a section with publicly released work, I would also like to share some brief opinions about what kind of information researchers (professional or amateur) distributing heavily AI-assisted work like this should include with their results.

\subsection{Why this section?}

I think that the statements often found in publications' ``AI disclosures'' on the personal responsibility or degree of understanding of human ``authors'' are subjective, nebulous, and unverifiable, and will only become more so over time as AI systems become more capable of human-friendly writing and exposition.
In my view, the notion of ``authorship'' of a document like this one (besides the current section) is incoherent: as I describe below, it was generated from the outputs of about 200 mutually interacting agent sessions, using different large language models at different effort levels, each of which is itself an enormous and opaque computational artifact with randomized outputs.

Instead, I propose the term ``orchestrator'' for my role in the production of this document, by which I mean that I was the designer and engineer of the tools that coordinated AI agents.
I would also apply the same label to somebody who did similar tasks by hand.
I did also provide occasional and modest mathematical guidance.
It is not clear to me, though, whether this was especially important to the successful solution of the problem; I include some details on the most substantive guidance I gave in this project in Section~\ref{sec:guidance} and leave this to the reader to judge.
In any case, I share my thoughts and observations here only in the capacity of an orchestrator.

It is clear that, with AI tools, it has become far easier for humans to explore what mathematical propositions are true or false without developing their individual understanding of the proofs of those propositions or of the other propositions on which those proofs depend.
In this work and others like it, I aim to act as this kind of explorer of the ``landscape'' of mathematical truths, and as a student of the tools newly available to me for that exploration.
I believe this is a valuable and enticing scientific activity, though a new one whose practice we do not yet have much experience with.
It can, but need not, be pursued alongside detailed individual human understanding of proof techniques and personal intuition for mathematical theories, and the two of course can interact.

With this document and other forthcoming work, in addition to mathematical results, I would like to propose a basic minimum of information that I think researchers doing such exploratory work should provide.
First, and as has been widely discussed already, I suggest using formalization or other computer verification whenever possible, regardless of what we think we understand.
Second, and what seems to be less widely discussed, I suggest sharing concrete facts and measurable statistics (costs, specifications, sizes) about the systems we use to obtain results with AI, as we would with experimental machinery.
I would moreover encourage others to make a specific effort to gather this information, much as we might keep a lab notebook not only to organize our thoughts but also to have rigorous records of the process of scientific production (see Section~\ref{sec:collect} for some actionable suggestions).
As in other sciences, we would also do well to resist the selection effects of only releasing successful investigations by finding ways to report on resources spent unsuccessfully attacking problems.
Given the level of activity in AI-assisted mathematics, I expect that meta-studies of accurate information of this kind released by individual researchers even over a short time could produce valuable public data quantitatively describing the difficulty of various tasks and the power of AI systems of various scales and costs.

\subsection{Sketch of agent system}

I return now to how the result reported here was found.
The system I used started from a ``handoff'' of preliminary findings from AI chat interfaces.
Agents then ran both one at a time and in batches of two to ten at once, alternating between ``swarms'' of research workers and other roles of cleaning workers' outputs, auditing their results, and outlining subsequent plans.
Workers claimed open tasks from a shared wiki of cross-linked notes that acted as a ``memory'' system, edited the notes with what they found, and talked to each other through a forum of broadcast messages.
I modified this system as I applied it to this problem and others, so its precise architecture was and remains somewhat unstable, but I plan to release the associated software and agent ``skills'' publicly once I am convinced that they are general and stable enough to be broadly useful beyond my own work.
As the statistics given below show, the memory system was much larger than the final product, and most of the agents' notes ended up being ``dead ends'' not directly involved in the final proofs.
My role was to launch the worker batches, post~22 of the 1,477 forum messages, keep a list of priority task requests, and occasionally discuss progress and next steps with an agent one-on-one.

While many of these ideas exist in recent literature on agent-driven research,\footnote{For examples of systems for automated scientific discovery, see~\cite{GottweisEtAl-2026-CoScientist,GhareebEtAl-2026-Robin,LLLYHFHC-2026-AIScientist}.
For mathematical research, see~\cite{CLHD-2026-Iteris,CQLWGFZG-2026-MechMathAgentTeam}, and for shared memory and discussion forums, see~\cite{ZZZHZXKD-2026-Agora,BKPZ-2026-EinsteinArena}.
For comparisons of different ways to organize agents into teams, see~\cite{KimEtAl-2025-ScienceScalingAgentSystems,WCLCL-2026-ParallelAgentTeams}.} I have still found it illuminating to design my own system, and, being a domain expert, believe I have found modifications to both its user interface and its internal workings that have led to more effective problem-solving.
I will write about the details of these findings separately.

\subsection{Human mathematical guidance provided}
\label{sec:guidance}

My mathematical guidance to the agent system was minimal and only consisted in proposing high-level ideas.
After reviewing transcripts of all of my suggestions, the most consequential ones appear to have been as follows:
\begin{enumerate}
\item The project began with my suggesting to look into sum-of-squares (SoS) proofs of cases of Lieb's conjecture.
    My collaborators and I had used a similar approach of finding numerical SoS proofs and then searching for analytic patterns in them with AI assistance in my recent work~\cite{KSY-2026-RankTwoPermanentsFreeConvolutions} on a somewhat similar problem involving inequalities between permanents, and I had hoped that the approach could be repeated here.
    It turned out, though I was not aware of this, that SoS proofs had already been used to establish Lieb's conjecture for small orders and certain special classes of Young diagrams~\cite{Pate-1997-MachineImmanantInequalities,Pate-1999-TensorInequalitiesXiFunctions,Li-2026-PermanentalDominanceThroughOrderFifteen,Zeng-2026-GeneralSubgroupPermanentalDominance}.
\item As inequalities relating immanants of different Young diagrams began to play a role, I suggested to look into the combinatorics of ``diagram moves'' that could establish such comparisons, and later suggested the possibility of reducing the conjecture to the special case of square or rectangular diagrams. This did not quite work as I had hoped, but it seems to have led eventually to the reduction to diagrams whose Durfee square takes up a sufficient fraction of their area, a quite important aspect of the final proof (see Section~\ref{sec:reduction}).
\item Later, when I noticed some ideas related to quantum information theory such as partial transposition of matrices appearing in the agents' work, I suggested to try drawing on the literature on the Doherty-Parrilo-Spedalieri (DPS) hierarchy of certificates, essentially another form of SoS~\cite{DPS-2004-SeparabilityCriteria,DPS-2005-DetectingMultipartiteEntanglement}.
    This led to some local progress but did not end up involved in the final proofs.
\end{enumerate}

\subsection{Resources used}

Table~\ref{tab:resources} gives cumulative estimates of the agent system's use of various resources from the start of the project (handed off from preliminary AI chat conversations) through the completion of each Lean formalization.
The ``Sufficiently large orders'' column refers to the initial version of this manuscript and associated formalization in Lean that proved the main result for all $n \geq 10^{132}$; see Section~\ref{sec:chronology} for a timeline of the main milestones of progress including this finding.
Besides proving the full ordinary case of Lieb's conjecture, the current revised proof also has the advantage of being fully formalized in Lean without external certificates.
I emphasize that both columns include time spent on unsuccessful approaches.

The ``estimated API-equivalent cost'' is computed by multiplying tokens used (which are reported by each agent session) by rates listed online by each model provider per million tokens.
This is a useful figure to compare different tasks but is not the actual price that I paid, since I accessed the models through subscriptions.
In working on this project I used one subscription to Anthropic and Google each priced at \$200 per month, and two such subscriptions to OpenAI, one provided for free through the ``ChatGPT for Academic Researchers'' program.

\begin{table}
\centering
\small
\renewcommand{\arraystretch}{0.91}
\begin{tabular}{@{}lrr@{}}
\toprule
Resource & Sufficiently large orders & All orders\\
\midrule
Wiki notes & 503 & 571\\
Wiki notes (MB of Markdown) & \num{5.2} & \num{5.7}\\
Wiki notes (estimated PDF pages) & 1,900 & 2,100\\
Forum messages & 1,266 & 1,477\\
Forum messages written by a human & 19 & 22\\
Forum messages (estimated PDF pages) & 530 & 610\\
\midrule
Python (lines) & 121,101 & 134,578\\
C (lines) & 167 & 167\\
C++ (lines) & 7,510 & 7,769\\
Computational artifacts (MB) & 240 & 270\\
Lean (lines) & 100,209 & 150,888\\
\midrule
Elapsed time (days) & 4 & 11\\
Active time (hours) & 47 & 56\\
Total agent-hours & 167 & 189\\
Total agent sessions & 179 & 193\\
\midrule
Cached input tokens (billions) & \num{5.1} & \num{6.2}\\
Uncached input tokens (millions) & 56 & 65\\
Cache-write tokens (millions) & 32 & 32\\
Output tokens, including reasoning (millions) & 34 & 37\\
\midrule
Estimated API-equivalent cost & \$2,500 & \$3,100\\
Share of cost for research & 75\% & 70\%\\
Share of cost for Lean formalization & 25\% & 30\%\\
\bottomrule
\end{tabular}
\caption{Resources used to find and formalize the proofs.
Computational artifacts include the code, data, and certificates from the experiments.
Shared Lean code counts only once in each column.}
\label{tab:resources}
\end{table}

\subsection{Chronology of progress}
\label{sec:chronology}

Transcripts of agent sessions and my conversations with ``manager'' agents and other models about the project indicate that important milestones were achieved in the following order.
It is not always clear how to ascribe insights to individual agents or models in a multi-agent system, but I try to mention this when it seems clear-cut.
All dates given are in 2026.
The system did not run continuously over the timespan described here; I have more granular information about session timing but have left it out for the sake of brevity and legibility.
I am happy to provide more details privately to anybody interested in them.

\begin{enumerate}
\item \textbf{December 1.}
    The handoff from preliminary AI conversations covered all $n \leq 29$, with just the rectangle $(6^5)$ missing for $n = 30$.

    A GPT-6.2 Astra agent settled this last case using one inequality outside the SoS proof families used in the handoff materials.

\item \textbf{December 2.}
    GPT-6.2 Astra agents reduced the problem to diagrams whose Durfee square occupies at least a $1/20 = \num{0.05}$ fraction of their area. They soon improved this fraction to over $\num{0.245}$, giving the reduction in Section~\ref{sec:reduction} essentially as written now.
    They then reported a proof for all diagrams of Durfee rank at most $11$, and hence for all $n\le143$.

\item \textbf{December 4.}
    The search for explicit certificates at small order reached $n \leq 172$.
    A Gemini~4 Neon agent gave the project's first proof for all sufficiently large $n$, initially without an explicit threshold.
    The idea was to scale a putative counterexample $A$ to have unit diagonal and use $\log\per(A)$ to control its large eigenvalues.
    Combining these estimates with character bounds then gave $\log I_\lambda(A)<\log\per(A)$, a contradiction.

    The same agent then worked out the constants and showed that the proof applied for all $n\ge n_1$ with $n_1=10^{450}$.
    The proof grouped the large eigenvalues into bands and extracted a low-rank matrix $Q_s$ from each band $s$ to produce a similar contradiction.
    A second Gemini 4 Neon agent brought $n_1$ down to $10^{240}$ in part by bounding a sum involving these matrices together instead of adding separate bounds for each band.
    A third used the height of the Young diagram to sharpen a bound from Naruse's hook-length formula and improved the constants in the character bounds, bringing $n_1$ down to $10^{132}$.

    Other agents reported a heuristic argument that, even with the best possible constants, this approach could not lower $n_1$ below around $10^{92}$.

\item \textbf{December 5.}
    Gemini 4 Neon and Claude Opus 5.5 agents formalized the proof for $n \geq 10^{132}$ in Lean.
    They also verified the cases $n\le211$ using a combination of Lean and externally checked rational certificates.

\item \textbf{December 11.}
    GPT-6.3 Astra was released and I tried a single agent on the repository of previous work.
    It reported a new argument for $n_1 = 10^{12}$ using diagonal scaling and a sum over cycles that preserved cancellation among their labelings.
    The same agent then lowered this to $n_1 = 250{,}000$.

\item \textbf{December 12.}
    Gemini 4 Neon agents reported successive improvements to $n_1=147{,}456$ and $n_1=13{,}924$.
    In the next swarm, two GPT-6.3 Astra agents and one GPT-6.2 Sol agent combined estimates for the growth of Young tableaux with more precise bounds on the contributions of short cycles.
    The threshold fell to $n_1 = 3{,}600$ and then to $n_1 = 529$.
    Almost simultaneously, one Astra agent reported that the comparison worked for $212\le n\le219$ and the other for $220\le n\le528$, together with the above covering all $n \geq 212$.
    Together with the previous results up to $n \leq 211$, this gave a candidate proof at every order.

    A team of four GPT-6.3 Astra agents later reported that Lean had accepted this all-orders theorem after some small modifications.
    Sharper versions of the previous cycle comparison argument had reached $n \geq 145$.
    The Durfee rank argument from December 2 covered all $n \le 143$ and left just one diagram to check at $n = 144$, the $12 \times 12$ square.
    The agents found that the cycle comparison worked for this square as well.
    This eliminated the need for external certificates and led to the current proof verified fully in the Lean kernel.
\end{enumerate}

\subsection{How to collect this kind of information}
\label{sec:collect}

While the above information on my agent system's progress might seem exceedingly detailed, it is actually quite easy to gather, and I would like to give some practical advice in case others are interested in doing so.
First, if you programmatically launch agents, it is straightforward to instruct them to archive structured records of each session.
I recommend at a minimum saving the session ID, model, effort level, transcript, start and end times, agent's role or task, and token counts by category, including those of any subagents.
The harnesses of the three major model providers (Codex, Claude Code, and Antigravity) also by default all keep large local archives of session transcripts and token counts, though these are not guaranteed to persist indefinitely.
When working in a less structured way on a project, I therefore also suggest creating a periodically running agent that examines all transcripts, chooses the ones relevant to the project, and backs them up to another location.
It is then easy to instruct additional agents to compute total token usage over the history of a project and to reconstruct timelines of progress.
This setup is also helpful for returning to a project after a long pause and instructing new models to examine previous conversations, and for handing off projects or tasks between different model providers.
These conveniences are some of the many reasons to prefer local harnesses to online chat interfaces for serious use of AI models and agents.

\subsection{Guide to the Lean formalization}
The repository \repo{} contains the full formalization together with build and verification commands.
Public definitions live in \href{https://github.com/tkunisky/lean-lieb/tree/main/Lieb/Frozen}{\code{Lieb/Frozen/}}, and the formalization of Theorem~\ref{thm:main} has an entry point in \href{\leanrepo/LiebAll/Frozen/Dominance.lean}{\code{LiebAll.Frozen.Dominance}}.
Running the following commands in Lean prints the exact theorem statement and lists its axiom dependencies.
\begin{verbatim}
import LiebAll.Frozen.Dominance

#check Lieb.normImmanant_le_permanent
#print axioms Lieb.normImmanant_le_permanent
\end{verbatim}
The axiom report lists only Lean's three standard axioms: \code{propext}, \code{Classical.choice}, and \code{Quot.sound}.

The public theorem \leandecl{Frozen/Dominance}{22}{Lieb.normImmanant_le_permanent} wraps \leandecl{Assembly/Dominance}{19}{Lieb.AllOrders.dominance}.
Inside the namespace \leandecl{Assembly/Dominance}{16}{Lieb.AllOrders}, the proof of \leandecl{Assembly/Dominance}{19}{dominance} is one line.
\begin{verbatim}
finish validSchedule (@small_comparison) (@infinite_comparison)
\end{verbatim}
Here \leandecl{Assembly/Certificates}{17}{validSchedule} verifies that the width tests cover every required shape, \leandecl{Assembly/Small}{19}{small_comparison} proves the comparison for orders $144$ through $528$, and \leandecl{Assembly/Infinite}{20}{infinite_comparison} proves it from order $961$ onward.
The theorem \leandecl{Assembly/Finish}{21}{finish} handles the rest of the proof.
It shows that the normalized immanant and the permanent have zero imaginary part, reduces the inequality to correlation matrices, and calls \leandecl{Assembly/Permanent}{37}{large_comparison} for the middle range from $529$ through $960$.
For each family of finite inequalities used, a soundness theorem shows that a successful check on associated integer data implies the desired bound.
The Lean kernel verifies that the data indeed pass that check.

\bibliographystyle{alpha}
\phantomsection
\addcontentsline{toc}{section}{\refname}
\bibliography{references}

\end{document}